\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\DeclareFieldFormat{doi}{\href{https://doi.org/#1}{\mkbibacro{DOI}}}
\DeclareFieldFormat{url}{\href{#1}{\mkbibacro{URL}}}
\DeclareFieldFormat{eprint:hexagon}{Hexagon\addcolon\space\href{https://hexagonmath.org/#1}{\nolinkurl{#1}}}

\newcommand{\rev}{1396342ca3ac68fd14b48bd8289a7733d0120c5bbbfe5033bebf91ed84e5d161}
\newcommand{\revB}{8bd111bfecded73846f6180de88dea4d150896230dedb8d6370b0bb6b66ad4b8}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\finrank}{finrank}

\DeclareMathOperator{\pa}{par}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rad}{Rad}

\newcommand{\g}{\mathfrak g}
\newcommand{\lay}[1]{V_{#1}}
\newcommand{\bmul}{\ast}
\newcommand{\dcc}{d_{\sigma}}
\newcommand{\dil}[1]{\delta_{#1}}
\newcommand{\Hs}[1]{H_{#1}}
\newcommand{\Gs}[1]{\Gamma_{#1}}
\newcommand{\dH}[1]{d_{#1}}
\newcommand{\dW}[1]{d^{W}_{#1}}
\newcommand{\Bw}[2]{B_{#1}(#2)}
\newcommand{\Hz}{H_{\mathbb Z}}
\newcommand{\dZ}{d_{\mathbb Z}}
\newcommand{\hthree}{\mathfrak h}
\newcommand{\shthree}{\sigma_{\mathfrak h}}

\newcommand{\Up}{\mathsf U}
\newcommand{\Ep}{\mathsf E}
\newcommand{\Tp}{\mathsf T}
\newcommand{\Cp}{\mathsf C}
\newcommand{\Lp}{\mathsf L}
\newcommand{\Gp}{\mathsf G}
\newcommand{\Vp}{\mathsf V}
\newcommand{\Dp}{\mathsf D}
\newcommand{\Rp}{\mathsf R}
\newcommand{\Mt}{\mathsf M}
\newcommand{\Ot}{\mathsf O}
\newcommand{\SQ}{\mathsf{SQ}}
\newcommand{\hyp}[1]{\textsf{#1}}

\newcommand{\Wc}[1]{W^{\circ}_{#1}}
\newcommand{\Ws}[1]{W^{*}_{#1}}
\newcommand{\inn}[2]{[#1]_{#2}}
\newcommand{\kap}[1]{\kappa_{#1}}
\newcommand{\cst}[2]{C^{#1}_{#2}}

\newcommand{\Hil}{\mathcal H}
\newcommand{\Fc}{\mathcal F}
\newcommand{\Tb}{\mathcal B}
\newcommand{\Pair}{\mathcal P}
\newcommand{\En}[1]{E_{#1}}
\newcommand{\Enp}[1]{E'_{#1}}

\title{Strict Heisenberg embedding classes and nearly Hilbertian common targets for Carnot groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Strict Heisenberg classes and nearly Hilbertian Carnot targets}

\hypersetup{
  pdftitle={Strict Heisenberg embedding classes and nearly Hilbertian common targets for Carnot groups},
  pdfauthor={Yifeng Li},
  pdfsubject={We prove that the classes of Banach spaces excluding bi-Lipschitz embeddings of the integral Heisenberg groups form a strictly increasing sequence. For each rank k >= 1, one separable Banach space admits the real and integral groups of rank k, while the distortion of word balls of every higher rank tends to infinity uniformly in the rank. No nonempty open subset of a higher-rank real group embeds in this space. We also construct a single real Banach space containing bi-Lipschitz copies of all nontrivial finite-dimensional Carnot groups. Its subspaces of dimension at most n have Euclidean distortion O(log(n+1)) for n >= 1, of optimal order, and it has every Rademacher type below two and every cotype above two. Separate common targets attain either endpoint with arbitrarily small loss at the other. The construction uses real interpolation on rooted forests, for which we establish critical mixed-norm inequalities and logarithmic Euclidean estimates for subquotients. We obtain corresponding separable reflexive targets for countable families of locally finite metric spaces that embed bi-Lipschitzly in Carnot groups. The optimality of the order and the reflexive targets use the nonembedding theorem of Austin, Naor and Tessera and the finite determination theorem of Ostrovskii, respectively. The results are formalised in Lean 4.},
  pdfkeywords={Carnot groups, Heisenberg group, bi-Lipschitz embeddings, Banach-Mazur distance, Rademacher type and cotype, real interpolation, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We prove that the classes of Banach spaces excluding bi-Lipschitz embeddings of the integral
Heisenberg groups form a strictly increasing sequence. For each rank $k\ge1$, one separable Banach
space admits the real and integral groups of rank $k$, while the distortion of word balls of every
higher rank tends to infinity uniformly in the rank. No nonempty open subset of a higher-rank real
group embeds in this space.

We also construct a single real Banach space containing bi-Lipschitz copies of all nontrivial
finite-dimensional Carnot groups. Its subspaces of dimension at most $n$ have Euclidean distortion
$O(\log(n+1))$ for $n\ge1$, of optimal order, and it has every Rademacher type below two and every
cotype above two. Separate common targets attain either endpoint with arbitrarily small loss at the
other. The construction uses real interpolation on rooted forests, for which we establish critical
mixed-norm inequalities and logarithmic Euclidean estimates for subquotients. We obtain
corresponding separable reflexive targets for countable families of locally finite metric spaces
that embed bi-Lipschitzly in Carnot groups. The optimality of the order and the reflexive targets
use the nonembedding theorem of Austin, Naor and Tessera and the finite determination theorem of
Ostrovskii, respectively.

The results are formalised in Lean~4.
\end{abstract}


\section{Introduction and main results}\label{sec:intro}


How finely can one Banach space distinguish Heisenberg groups of successive dimensions? What is
the smallest possible order of the maximal Euclidean distortion $d_n(X)$ for a Banach space $X$
containing bi-Lipschitz copies of all finite-dimensional Carnot groups? This paper proves that the
classes of Banach spaces excluding the successive Heisenberg groups increase strictly, and,
under \hyp{OptimalityHypotheses} (\cref{par:optimality}), whose third field is the nonembedding
theorem of Austin, Naor and Tessera, it answers the second question at the logarithmic order
(\cref{thm:universal} and \cref{prop:obstruction}(c)).

We use the notation of \cref{sec:defs}. For $k\ge1$ let $\Hs k$ be the real Heisenberg group of
dimension $2k+1$ with its sub-Riemannian distance $\dH k$, $\Gs k$ its integral subgroup generated
by the $2k$ horizontal unit vectors with the word distance $\dW k$, and $\Bw kR$ the closed word
ball of radius $R\in\N$ about $1$. For a normed abelian group $Y$, $\Lp_k(Y)$ and $\Gp_k(Y)$
assert that $\Gs k$, respectively $\Hs k$, embeds bi-Lipschitzly in $Y$; $\Dp_k(Y,R,C)$ asserts
that some map $\Gs k\to Y$ has distortion at most $C$ on $\Bw kR$, and $\Vp_k(Y)$ that
$\Dp_k(Y,R,C)$ holds for one real $C$ and all $R\in\N$ (\cref{def:heis}).

\begin{theorem}\label{thm:strict}
Let $k\ge1$ be an integer.
\begin{enumerate}[label=(\arabic*)]
\item For every normed abelian group $Y$, $\Lp_{k+1}(Y)\Rightarrow\Lp_k(Y)$,
$\Gp_{k+1}(Y)\Rightarrow\Gp_k(Y)$ and $\Vp_{k+1}(Y)\Rightarrow\Vp_k(Y)$.
\item There is a separable Banach space $X$ with $\Lp_k(X)$, $\Gp_k(X)$ and $\Vp_k(X)$ such that
there is no $c\in\R$ for which every $N\in\N$ admits a linear $T\colon\R^N\to X$ with
$\nrm v_\infty\le\nrm{Tv}\le c\nrm v_\infty$; for every $C\in\R$ there is $R\in\N$ such that
$\Dp_l(X,R,C)$ fails for every integer $l>k$; and for every integer $l>k$ and real $r>0$ no map
$\{g\in\Hs l:\dH l(1,g)<r\}\to X$ is bi-Lipschitz for $\dH l$.
\end{enumerate}
\end{theorem}

The three exclusion classes therefore form strictly increasing chains with a common witness at each step
(\cref{cor:chains}).

Naor and Young \cite[Question~13, p.~184]{naor2018} ask whether the class of Banach spaces into
which the integral three-dimensional Heisenberg group does not embed bi-Lipschitzly can be
described by intrinsic geometric properties; footnote~1 there expects the analogous classes for the
integral groups of dimension $2k+1$ not to depend on $k$, and the paragraph after the question
calls the class of spaces of finite cotype a natural guess. Earlier comparisons between dimensions
concern rates and inclusions. Word balls of radius $n\ge2$ have $\ell_1$ distortion of order
$(\log n)^{1/4}$ in dimension three \cite[Theorem~1.6]{naor2022} and $\sqrt{\log n}$ in dimension
five \cite[Theorem~6, p.~178]{naor2018}, and the two coordinate copies of the three-dimensional
integral group in the five-dimensional one carry, for suitable generating sets, the restriction of
the word metric of the five-dimensional group \cite[Theorem~1.16(4) and its proof, p.~16 of the
arXiv version]{naor2022}. Naor and Young \cite[proof of Proposition~65, p.~242]{naor2018} use that,
in the $(2k+1)$-dimensional Heisenberg group, the preimage of each complex line under the
abelianisation is a subgroup isometrically isomorphic to the three-dimensional Heisenberg group. We
resolve the dimension-independence expectation in the negative, with a single witness at each
successive pair of ranks.

A Carnot group is a finite-dimensional real Lie algebra $\g$ with a stratification $\sigma$, the
truncated Baker--Campbell--Hausdorff product and the polygonal Carnot--Carath\'eodory distance
$\dcc$ (\cref{def:strat}). For a normed space $X$, $\Up(X)$ asserts that for every such
$(\g,\sigma)$ there are $f\colon\g\to X$ and $c>0$ with
$c\,\dcc(x,y)\le\nrm{f(x)-f(y)}\le4\,\dcc(x,y)$. The embedding distortion may depend on the group
and its horizontal inner product. The common upper Lipschitz constant is a normalisation.
$\Ep_X(n,D)$ asserts that every subspace $F$ with $1\le\dim F\le n$ admits a linear
$T\colon F\to\ell_2^{\dim F}$ with $\nrm x\le\nrm{Tx}\le D\nrm x$; $\Tp_a(X)$ and $\Cp_b(X)$
assert Rademacher type $a$ and cotype $b$ (\cref{def:linear,def:carnot-targets}).

\needspace{9\baselineskip}
\begin{theorem}\label{thm:universal}
There is a Banach space $X$ such that
\begin{enumerate}[label=(\arabic*)]
\item $\Up(X)$;
\item $\Ep_X(n,10^8\log(n+1))$ for every integer $n\ge1$;
\item $\Tp_a(X)$ and $\Cp_b(X)$ for all real $a,b$ with $1\le a<2<b$;
\item if \hyp{OptimalityHypotheses} holds (\cref{par:optimality}), then $\Ep_X(n,D)$ fails for
every integer $n\ge1$ and every real $D<\log(n+1)/5$.
\end{enumerate}
\end{theorem}

\Cref{thm:universal} holds with $6.67\cdot10^7\log(n+1)$ in place of $10^8\log(n+1)$ in (2)
(\cref{thm:sum}(b)).

In terms of the Banach--Mazur quantity $d_n(X)$ explained after \cref{def:linear}, some nonzero
Banach space $X$ with (1) and (3) of \cref{thm:universal} has $d_n(X)\le10^8\log(n+1)$ and, if
\hyp{OptimalityHypotheses} holds, $\log(n+1)/5\le\max(1,(\log n-1)/\pi)\le d_n(X)$, for every
integer $n\ge1$.
The order is classical for a single space: Pisier and Xu \cite[p.~185]{pisier1987} and Pisier
\cite[Remark~7.21, p.~160]{pisier2011} describe a nonreflexive space whose $n$-dimensional
subspaces, $n>1$, have distance at most $C\log n$ to $\ell_2^n$, and record that a bound
$o(\log n)$ forces reflexivity. \Cref{thm:universal} places all Carnot groups in one space with
the logarithmic bound and all types $a<2$ and cotypes $b>2$. The lower bound comes from
\cref{prop:obstruction}: in a Banach space that is not superreflexive, a triangular array of
vectors and functionals and the Hilbert form $\sum_{k\ne l}\ip{a_k}{b_l}/(k-l)$ show that
$\Ep_X(n,D)$ fails for $D<\max(1,(\log n-1)/\pi)$. The three fields of \hyp{OptimalityHypotheses} serve
only to show that the three-dimensional Heisenberg group forces the failure of superreflexivity.

The two endpoint pairs of exponents have separate common targets.

\begin{theorem}\label{thm:endpoints}
For every real $\varepsilon>0$ there is a Banach space $X$ with $\Up(X)$, $\Tp_2(X)$ and
$\Cp_{2+\varepsilon}(X)$, and for every real $\varepsilon$ with $0<\varepsilon<1$ there is a Banach
space $X$ with $\Up(X)$, $\Tp_{2-\varepsilon}(X)$ and $\Cp_2(X)$.
\end{theorem}

For sequence spaces without prescribed embeddings, Pisier and Xu \cite[p.~185]{pisier1987} announce
nonreflexive spaces of type $2$ and any cotype $q>2$, and Pisier \cite[Corollaries~7.19 and 7.20,
p.~160]{pisier2011} proves that the interpolation space $W_p$ has type $\min(r,2)$ and cotype
$\max(s,2)$ for $1<r<p<s<\infty$ and that for every $\varepsilon>0$ some nonreflexive space has
type $2$ and cotype $2+\varepsilon$. \Cref{thm:endpoints} gives one target for all Carnot groups
at each pair of exponents, with the companion type $2-\varepsilon$.

The finite-cotype guess also fails. Our endpoint construction gives a common counterexample of
type $3/2$ and cotype two for all ranks: it is the space of \cref{thm:endpoints} for
$\varepsilon=1/2$, to which \cref{cor:lattices}(c) applies.

\begin{corollary}\label{cor:cotype-guess}
There is a Banach space $X$ with $\Tp_{3/2}(X)$ and $\Cp_2(X)$ such that $\Gp_j(X)$, $\Lp_j(X)$ and
$\Vp_j(X)$ hold for every integer $j\ge1$.
\end{corollary}

Zhang and Yang \cite[Theorem~A, p.~1]{zhang2027} obtain, for each Carnot group, a separable target
of cotype $2$, with constants depending on the group \cite[p.~3]{zhang2027}, and a separable
reflexive target of cotype $2$ for the discrete three-dimensional Heisenberg group, the latter an
$\ell_2$-sum of finite-dimensional models of word balls combined with Ostrovskii's theorem
\cite[\S12]{zhang2027}. Their proof uses finite coefficient spaces, evaluation and trees
\cite[\S\S2--11]{zhang2027}. Their Theorem~B \cite[p.~13]{zhang2027} characterises the exclusion
of $\Hz$ by integer shifts of curves. \Cref{thm:universal,thm:endpoints} give one target for all
Carnot groups at once, with the Euclidean, type and cotype estimates stated there.

Under \hyp{FiniteDeterminationHypothesis} (\cref{par:finite-determination}), countable families
of locally finite spaces that embed in Carnot groups have common separable reflexive targets. For sets
$A_i$ with functions $\delta_i$ ($i\in I$), $\Rp(A,\delta)$ asserts that there are separable
reflexive $\ell_2$-sums $R$ of countably many finite-dimensional normed spaces receiving every
$(A_i,\delta_i)$ bi-Lipschitzly, one with $\Ep_R(n,10^8\log(n+1))$ for all $n\ge1$, one with
$\Tp_2(R)$ and $\Cp_{2+\varepsilon}(R)$ for each $\varepsilon>0$, and one with
$\Tp_{2-\varepsilon}(R)$ and $\Cp_2(R)$ for each $0<\varepsilon<1$ (\cref{def:carnot-targets}).

\begin{theorem}\label{thm:reflexive}
\begin{enumerate}[label=(\arabic*)]
\item Assume \hyp{FiniteDeterminationHypothesis} (\cref{par:finite-determination}). If $I$ is
countable and, for each $i\in I$, $\delta_i$ is a metric function with finite closed balls on a set
$A_i$ that embeds in a Carnot group, then $\Rp(A,\delta)$ holds. Moreover $\Rp$ holds for the
family $(\Gs{k+1},\dW{k+1})_{k\in\N}$.
\item Assume \hyp{LatticeHypotheses} (\cref{par:finite-determination}). Let $I$ be countable and,
for each $i\in I$, let $\Gamma_i$ be a group, $S_i$ a finite subset of $\Gamma_i$ with
$S_i^{-1}\subseteq S_i$ that generates $\Gamma_i$, $\sigma_i$ a stratification of a
finite-dimensional real Lie algebra $\g_i$, and $\iota_i\colon\Gamma_i\to\g_i$ an injective map
with $\iota_i(gh)=\iota_i(g)\bmul\iota_i(h)$ for $g,h\in\Gamma_i$, such that for some $R_i\in\R$
every $x\in\g_i$ has $g\in\Gamma_i$ with $d_{\sigma_i}(x,\iota_ig)\le R_i$, and for some
$c_i>0$, $d_{\sigma_i}(0,\iota_ig)\ge c_i$ for all $g\ne1$. Then $\Rp$ holds for the family
$(\Gamma_i,\abs{g^{-1}h}_{S_i})_{i\in I}$.
\end{enumerate}
\end{theorem}

Baudier and Lancien \cite[Theorem~2.1]{baudier2008} embed every locally finite metric space with a
universal distortion in every Banach space containing the spaces $\ell_\infty^n$ uniformly, and
Naor and Young \cite[Remark~15, p.~191]{naor2018} use the reflexive space
$(\bigoplus_n\ell_\infty^n)_2$ to show that the class of spaces excluding $\Hz$ is strictly smaller
than the class excluding the real three-dimensional group. \Cref{thm:reflexive} serves whole
countable families, all integral Heisenberg groups $\Gs j$ included, with the logarithmic bound or
either endpoint pair.

Both halves of the paper use evaluation, in opposite roles. For \cref{thm:strict} the target is
itself the closed span of the evaluations $e(x)\colon a\mapsto F_a(x)-F_a(1)$ of synthesised functions whose test
norm has a Hilbert part and a uniform gradient part (\cref{sec:tests}); rank $k$ embeds at once,
and the difficulty lies in the rank $l>k$. A map of a word ball lifts to a representation of
horizontal derivatives that is far from unique, and two rectangles with the same central endpoint
give lifts differing by an element of the kernel of the pairing. The proof multiplies this
difference by a polynomial weight chosen after passage to a limit, which requires a second square
energy, the extraction of profiles and a shell estimate (\cref{sec:profiles,sec:insert}), and it
uses the inequality $2k<2l$ only at one common point of differentiation, where directions are
selected (\cref{sec:rank}).

The linear estimate behind \cref{thm:universal,thm:endpoints,thm:reflexive} is \cref{thm:forest},
a theorem on real interpolation on finite rooted forests that is independent of Carnot groups. We
represent the horizontal gradients of linear combinations of localised bumps by Taylor data on a
forest of nets. Point evaluation on the resulting normed coefficient space gives the embedding. A
single bump separates a prescribed pair; the interpolation estimates control arbitrary coefficient
combinations. For finite-dimensional normed nodes and linear transfers whose downward composites
have norm at most $2$, \cref{thm:forest} gives critical mixed-norm estimates at the exponent $2$
with a factor $\sqrt{\log_2(n+1)}$ and, for Euclidean nodes, matrix estimates and logarithmic Euclidean
bounds for subquotients of the interpolation space, its dual and its reversed dual couple, all with
explicit constants; it is proved in \cref{sec:forest,sec:critical}, and the finite models are built
in \cref{sec:jets}. Pisier \cite[Theorem~7.15, p.~158]{pisier2011} proves, for the real
interpolation spaces $W_p$ between $v_1$ and $\ell_\infty$, the bounded inclusions
$L_r(W_p(B))\subseteq W_p(L_r(B))$ and $W_p(L_s(B))\subseteq L_s(W_p(B))$ for $1<p<\infty$,
$r<p<s$ and every Banach space $B$, and \cite[Corollary~7.18, p.~160]{pisier2011} extends bounded operators
$L_r\to L_s$ to the $W_p$-valued spaces. For \cref{thm:universal,thm:endpoints} we take Hilbertian
sums of ultraproducts of finite models. For \cref{thm:reflexive} we take Hilbertian sums of finite
models. In both cases the uniformity in the group is obtained before the sum (\cref{sec:targets}).

\Cref{app:lean} gives, for every numbered statement, the principal declarations of its proof in Lean~4.

\section{Carnot metrics and linear invariants}\label{sec:defs}


\subsection{Conventions and Carnot groups}

Throughout, vector spaces and Banach spaces are real, $\N=\{0,1,\dots\}$, and $\log$ is the natural
logarithm. A normed abelian group is an abelian group with a norm, with no scalar multiplication
required. Definitions with unrestricted real parameters use total operations. An infimum of a set
of reals that is empty or unbounded below is $0$, a supremum of a set of reals that is empty or
unbounded above is $0$, the infimum of an empty set of natural numbers is $0$, and a nonsummable
series of reals has sum $0$. Subtraction of natural numbers is truncated at $0$, $a/0=0$, $0^0=1$,
$0^t=0$ for $t\ne0$, and for $x<0$ and real $y$, $x^y=\abs x^y\cos(\pi y)$, the real part of the
principal complex power. The integral of a function that is not integrable, in particular an
interval integral of such a function, is $0$. Differences of indices in Fourier kernels are taken
in $\Z$. For $p>1$ put $p'=p/(p-1)$.

\begin{definition}\label{def:strat}
A \emph{stratification} $\sigma$ of a real Lie algebra $\g$ consists of a \emph{step} $s\in\N$,
subspaces $\lay j$ of $\g$ for $j\in\N$ and a symmetric bilinear form $\ip{\cdot}{\cdot}_\sigma$ on
$\lay1$ such that $\g$ is the internal direct sum of $\lay1,\dots,\lay s$, the span of
$\{[x,y]:x\in\lay1,\ y\in\lay j\}$ is $\lay{j+1}$ for $1\le j<s$, $[x,y]=0$ for $x\in\lay1$ and
$y\in\lay s$, $\lay s\ne0$, and $\ip vv_\sigma>0$ for $0\ne v\in\lay1$. Its \emph{homogeneous
dimension} is $Q=\sum_{j=1}^{s}j\dim\lay j$. Its group law is the Baker--Campbell--Hausdorff
product $x\bmul y$ truncated at degree $s$, written in right-normed brackets.\footnote{For a list
$w=(w_1,\dots,w_m)$ put $[w]=0$ if $m=0$, $[w]=w_1$ if $m=1$ and $[w]=[w_1,[(w_2,\dots,w_m)]]$ if
$m\ge2$. Then $x\bmul y=\sum_{m=1}^{s}\sum_{e}\frac{(-1)^{m-1}}{m\,\abs e\,\prod_{l=1}^{m}i_l!\,j_l!}
[x^{i_1}y^{j_1}\cdots x^{i_m}y^{j_m}]$, where $e=((i_1,j_1),\dots,(i_m,j_m))$ runs over the sequences
in $\{0,\dots,s\}^2$ with $i_l+j_l>0$ for every $l$ and $\abs e=\sum_l(i_l+j_l)\le s$, and
$x^{i_1}y^{j_1}\cdots$ is the list of $i_1$ copies of $x$, then $j_1$ copies of $y$, and so on.} For
finite-dimensional $\g$ and $x,y\in\g$, $\dcc(x,y)$ is the infimum of
$\sum_{i=1}^{N}\ip{v_i}{v_i}_\sigma^{1/2}$ over $N\in\N$ and $v_1,\dots,v_N\in\lay1$ with
$(\cdots((x\bmul v_1)\bmul v_2)\cdots)\bmul v_N=y$.
\end{definition}

The axioms force $s\ge1$: for $s=0$ the internal direct sum gives $\g=0$, which has no subspace
$\lay0\ne0$. Only
the layers $\lay1,\dots,\lay s$ enter the constructions; in grading identities the layers $\lay j$
with $j>s$ are replaced by $0$, and $Q$ is used only for finite-dimensional $\g$. By
\cref{prop:stratified}, $\bmul$ is a group law with identity $0$ and $\dcc$ is left invariant; for
$s\ge2$ it is a metric, and for $s=1$ it equals $\nrm{f(x)-f(y)}$ for a map $f$ into a Euclidean
space. \enquote{Every Carnot group} means every finite-dimensional real Lie algebra $\g$ (nonzero,
as $\lay s\ne0$) with every stratification $\sigma$.

\subsection{Linear invariants and Heisenberg groups}

\begin{definition}\label{def:linear}
Let $X$ be a normed space. For $n\in\N$ and $x\in X^n$ put
$\rad(x)=\bigl(2^{-n}\sum_{\epsilon\in\{-1,1\}^n}\nrm{\sum_i\epsilon_ix_i}^2\bigr)^{1/2}$. A real
$T$ is a \emph{type-$a$ constant} of $X$ if $\rad(x)\le T(\sum_i\nrm{x_i}^a)^{1/a}$, and a real
$C$ is a \emph{cotype-$b$ constant} if $(\sum_i\nrm{x_i}^b)^{1/b}\le C\rad(x)$, for all $n$ and
$x\in X^n$; $\Tp_a(X)$ and $\Cp_b(X)$ assert that such constants exist. For $n\in\N$ and $D\in\R$,
$\Ep_X(n,D)$ asserts that every linear subspace $F$ of $X$ with $1\le\finrank F\le n$ admits a
linear map $T\colon F\to\ell_2^{\finrank F}$ with $\nrm x\le\nrm{Tx}\le D\nrm x$ for $x\in F$
(an infinite-dimensional subspace has $\finrank F=0$). A normed space $Z$ is \emph{finitely
representable} in $X$ if for every finite-dimensional subspace $E$ of $Z$ and every $\eta>0$ there
is a linear $T\colon E\to X$ with $\nrm x\le\nrm{Tx}\le(1+\eta)\nrm x$. $X$ is \emph{reflexive} if
the canonical map $X\to X^{**}$ is surjective, and \emph{superreflexive} if every Banach space
finitely representable in $X$ is reflexive. For $p,K\in\R$, $X$ satisfies $P_{p,K}$ if
$\nrm{(x+y)/2}^p\le(\nrm x^p+\nrm y^p)/2-(K^{-1}\nrm{(x-y)/2})^p$ for all $x,y\in X$.
\end{definition}

For nonzero $X$ and $n\ge1$, the Banach--Mazur distance of a subspace $F$ with
$1\le d=\finrank F\le n$ to $\ell_2^d$ is the infimum of the reals $D$ for which some linear
$T\colon F\to\ell_2^d$ has $\nrm x\le\nrm{Tx}\le D\nrm x$ on $F$, and $d_n(X)$ is the supremum of
these distances (a line gives such an $F$). If $\Ep_X(n,U)$ holds for some $U$, the supremum is
at most $U$; if moreover $\Ep_X(n,D)$ fails for every $D<L$, then $d_n(X)\ge L$, since for
$d_n(X)<D<L$ every such $F$ would admit a map with factor below $D$. The space of
\cref{thm:universal} is nonzero, as it receives $\hthree$ (\cref{def:heis}), and its clause (2)
gives such a $U$.

\begin{definition}\label{def:metric}
A function $\delta\colon A\times A\to\R$ is a \emph{metric function} if $\delta(x,x)=0$,
$\delta(x,y)=\delta(y,x)$, $\delta(x,z)\le\delta(x,y)+\delta(y,z)$ and $\delta(x,y)>0$ for
$x\ne y$; it has \emph{finite closed balls} if $\{y:\delta(x,y)\le r\}$ is finite for every
$x\in A$ and $r\in\R$. A map $f\colon A\to Y$ into a normed abelian group is
\emph{bi-Lipschitz} for $\delta$ if there are reals $c>0$ and $C$ with
$c\,\delta(x,y)\le\nrm{f(x)-f(y)}\le C\,\delta(x,y)$ for all $x,y$. For $E\subseteq A$, a function
$N$ on $Y$ and $D\in\R$, a map $f\colon A\to Y$ has \emph{distortion at most $D$ on $E$} if there
is $c>0$ with $c\,\delta(x,y)\le N(f(x)-f(y))\le Dc\,\delta(x,y)$ for all $x,y\in E$; unless said
otherwise $N$ is the norm.
\end{definition}

\begin{definition}\label{def:carnot-targets}
For a normed space $X$, $\Up(X)$ asserts that for every finite-dimensional real Lie algebra $\g$
and every stratification $\sigma$ of $\g$ there are $f\colon\g\to X$ and $c>0$ with
$c\,\dcc(x,y)\le\nrm{f(x)-f(y)}\le4\,\dcc(x,y)$ for all $x,y\in\g$. A function
$\delta\colon A\times A\to\R$ \emph{embeds in a Carnot group} if for some such $(\g,\sigma)$ there
are $f\colon A\to\g$ and reals $c>0$, $C$ with
$c\,\delta(x,y)\le\dcc(f(x),f(y))\le C\,\delta(x,y)$. For a finite subset $S$ of a group $\Gamma$
let $\abs{g^{-1}h}_S$ be the infimum of the lengths $n$ of lists $(s_1,\dots,s_n)$ in $S$ with
$gs_1\cdots s_n=h$, with value $0$ if there is none; when $S$ is symmetric and generates $\Gamma$
this is the usual word distance. For sets $A_i$ with functions $\delta_i$ on $A_i\times A_i$
($i\in I$), $\Rp(A,\delta)$ is the conjunction of three assertions, each providing a countable set
$J$, finite-dimensional normed spaces $E_j$ ($j\in J$) with $R=(\bigoplus_{j\in J}E_j)_2$ separable
and reflexive, and maps $A_i\to R$ bi-Lipschitz for $\delta_i$ for every $i$: the first with
$\Ep_R(n,10^8\log(n+1))$ for all $n\ge1$, the second for each real $\varepsilon>0$ with
$\Tp_2(R)$ and $\Cp_{2+\varepsilon}(R)$, the third for each real $0<\varepsilon<1$ with
$\Tp_{2-\varepsilon}(R)$ and $\Cp_2(R)$.
\end{definition}

\begin{definition}\label{def:heis}
For $k\in\N$ let $\Hs k=\R^k\times\R^k\times\R$ with the product
$(x,y,t)(x',y',t')=(x+x',y+y',t+t'+\omega/2)$, $\omega=\sum_i(x_iy'_i-y_ix'_i)$, identity
$1=(0,0,0)$ and inverse $-g$. For $p=(u,v)\in\R^k\times\R^k$ write $\hat p=(u,v,0)$ and
$\abs p=(\sum_i(u_i^2+v_i^2))^{1/2}$. Let $\dH k(g,h)$ be the infimum of $\sum_i\abs{p_i}$ over
lists $(p_1,\dots,p_N)$ with $g\hat p_1\cdots\hat p_N=h$. Let $\Gs k$ be the subgroup generated by
the $2k$ elements $(e_i,0,0)$ and $(0,e_i,0)$, and for $g,h\in\Gs k$ let $\dW k(g,h)$ be the least
length of a list $(s_1,\dots,s_n)$ with $s_1\cdots s_n=g^{-1}h$ in which each $s_l$ or $s_l^{-1}$ is
one of these generators; $\Bw kR=\{g\in\Gs k:\dW k(1,g)\le R\}$. For a normed abelian group $Y$,
$\Lp_k(Y)$ and $\Gp_k(Y)$ assert that some map $\Gs k\to Y$, respectively $\Hs k\to Y$, is
bi-Lipschitz for $\dW k$, respectively $\dH k$. For $R\in\N$ and $C\in\R$, $\Dp_k(Y,R,C)$ asserts
that there are $f\colon\Gs k\to Y$ and $s>0$ with
$s\,\dW k(g,h)\le\nrm{f(g)-f(h)}\le Cs\,\dW k(g,h)$ for $g,h\in\Bw kR$, and $\Vp_k(Y)$ asserts
that $\Dp_k(Y,R,C)$ holds for one $C\in\R$ and every $R\in\N$. In rank one with integer
coordinates, let $\Hz=\Z^3$ with $(p,q,r)(p',q',r')=(p+p',q+q',r+r'+pq')$, letters $a=(1,0,0)$,
$b=(0,1,0)$, and let $\dZ(g,h)$ be the least length of a word $w$ in $a,a^{-1},b,b^{-1}$ with
$gw=h$. Let $\hthree=\R^3$ with $[v,w]=(0,0,v_1w_2-v_2w_1)$ and $\shthree$ its stratification of
step $2$ with $\lay1=\{v_3=0\}$, $\lay2=\{v_1=v_2=0\}$ and $\ip vw=v_1w_1+v_2w_2$. For a normed
space $X$ and $C\in\R$, the group $\hthree$ \emph{embeds} in $X$ if some $f\colon\hthree\to X$ is
bi-Lipschitz for $d_{\shthree}$, and \emph{the balls of $\Hz$ embed with distortion at most $C$} if
for every $N\in\N$ some $f\colon\Hz\to X$ has distortion at most $C$ on $\{g:\dZ(1,g)\le N\}$ for
$\dZ$.
\end{definition}

For $k=0$ one has $\Gs0=\{1\}$ and $\dH0\equiv0$, since every letter $\hat p$ is then $1$; the
metric assertions on $\Hs k$ below concern $k\ge1$. The two coordinate conventions are compared in
\cref{cor:lattices}.

\begin{lemma}\label{lem:heis}
Let $k,m\in\N$, let $Y$ be a normed abelian group, and let $\iota\colon\Hs k\to\Hs{k+m}$ extend the
first two coordinates by zeros, so that $\iota(\Gs k)\subseteq\Gs{k+m}$. For $g,h\in\Gs k$,
$\dH k(g,h)\le\dW k(g,h)$ and $\dW{k+m}(\iota g,\iota h)\le\dW k(g,h)$. If $Y$ is moreover a real
vector space, $c\in\R$, and for every $N\in\N$ some linear $T\colon\R^N\to Y$ satisfies
$\nrm v_\infty\le\nrm{Tv}\le c\nrm v_\infty$, then $\Dp_k(Y,R,c)$ for every $R\in\N$. If $k\ge1$,
then moreover:
\begin{enumerate}[label=(\alph*)]
\item $\max(\abs{(x,y)},2\abs t^{1/2})\le\dH k(1,g)\le\abs{(x,y)}+4\abs t^{1/2}$ for
$g=(x,y,t)\in\Hs k$;
\item $\dW k(g,h)\le(2k+10)\dH k(g,h)$ for $g,h\in\Gs k$, and $\dH k(g,h)\ge1$ if $g\ne h$;
\item every $g\in\Hs k$ has $p\in\Gs k$ with $\dH k(p,g)\le\sqrt{2k}+4$;
\item $\dH{k+m}(\iota g,\iota h)\le\dH k(g,h)\le3\dH{k+m}(\iota g,\iota h)$ for $g,h\in\Hs k$, and
$\dW k(g,h)\le3(2k+10)\dW{k+m}(\iota g,\iota h)$ for $g,h\in\Gs k$;
\item $\Dp_{k+m}(Y,R,C)$ implies $\Dp_k(Y,R,\max(C,0)\,3(2k+10))$ for $R\in\N$ and $C\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Generators are horizontal letters of length one and padding preserves lengths and words; this gives
the inequalities without factors. For linear copies compose $T$ with
$g\mapsto(\dW k(g,h))_{h\in\Bw kR}\in\ell_\infty^{\Bw kR}$, isometric on $\Bw kR$. Let $k\ge1$. The
central coordinate of $\hat p_1\cdots\hat p_N$ is half the sum of the symplectic products of
$p_i,p_j$, $i<j$, of modulus at most $(\sum\abs{p_i})^2/4$; with a straight letter followed by a
square of side $\abs t^{1/2}$ in one coordinate pair this gives (a).

(b) The elements of $\Gs k$ are exactly the $g=(a,b,s-a\cdot b/2)$ with $a,b\in\Z^k$ and $s\in\Z$.
After the at most $2k\abs{(a,b)}$ letters of $a$ and $b$ the central element $(0,0,m)$,
$m=s-a\cdot b$, remains, and an integer square with a rectangle of width one spells it with at most
$8\abs m^{1/2}+2$ letters. As $\abs{a\cdot b}\le\abs{(a,b)}^2/2$, the central coordinate
$t=s-a\cdot b/2$ of $g$ gives $\abs m\le\abs t+\abs{(a,b)}^2/4$, so
$\abs m^{1/2}\le\abs t^{1/2}+\abs{(a,b)}/2\le\dH k(1,g)$ by (a). If $g\ne1$, then $(a,b)\ne0$ or
$s\ne0$, and (a) gives $\dH k(1,g)\ge1$; hence the word has length at most
$(2k+8)\dH k(1,g)+2\le(2k+10)\dH k(1,g)$, and left invariance gives (b).

(c) Write $g=(x,y,t)$, let $a,b\in\Z^k$ be the coordinatewise floors of $x,y$, and let $s$ be the
floor of $q=t+a\cdot b/2-\omega/2$, $\omega=\sum_i(a_iy_i-b_ix_i)$. Then $p=(a,b,s-a\cdot b/2)$ lies
in $\Gs k$ by the description of $\Gs k$ in the proof of (b), and $p^{-1}g=(x-a,y-b,q-s)$ has horizontal norm at most $\sqrt{2k}$ and central
coordinate in $[0,1)$, so (a) gives $\dH k(p,g)\le\sqrt{2k}+4$. Finally (a) and (b) give (d), and
restriction along $\iota$ with the scale divided by $3(2k+10)$ gives (e).
\end{proof}

\begin{corollary}\label{cor:lattices}
\begin{enumerate}[label=(\alph*)]
\item Let $k\ge1$ and let $\sigma_k$ be the stratification of step $2$ of
$\R^k\times\R^k\times\R$ with bracket $[(x,y,t),(x',y',t')]=(0,0,\omega)$, $\lay1=\{t=0\}$,
$\lay2=\{x=y=0\}$ and the Euclidean inner product on $\lay1$. Then $d_{\sigma_k}(g,h)=\dH k(g,h)$
for all $g,h\in\Hs k$.
\item For $g=(p,q,r)\in\Hz$ put $\phi(g)=(p,q,r-pq/2)\in\hthree$. Then
$\phi(gh)=\phi(g)\bmul\phi(h)$ for $\shthree$, and for all $g,h\in\Hz$
\[
d_{\shthree}(\phi g,\phi h)\le\dZ(g,h)\le14\,d_{\shthree}(\phi g,\phi h)+6,\qquad
\dZ(g,h)\le20\,d_{\shthree}(\phi g,\phi h);
\]
every $x\in\hthree$ has $g\in\Hz$ with $d_{\shthree}(\phi g,x)\le6$.
\item If a normed space $X$ satisfies $\Up(X)$, then for every $k\ge1$ some map $\Hs k\to X$ is
bi-Lipschitz for $\dH k$ with upper constant $4$, and $\Gp_k(X)$, $\Lp_k(X)$ and $\Vp_k(X)$ hold.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Horizontal lists correspond. (b) The product formula is a computation in step two, and each letter is a horizontal vector of
length one, which gives the lower bound. For the upper bound let $(p,q,r)=g^{-1}h$; by left
invariance it suffices to bound $\dZ(1,g^{-1}h)$ by a horizontal polygon of length $L$ from $0$ to
$\phi(g^{-1}h)$. Its endpoint has $\abs p,\abs q\le L$ and $\abs{r-pq/2}\le L^2$, hence
$\abs{r-pq}\le b^2$ with $b=\lceil2L\rceil$, and the letters of $p$ and $q$ followed by two
rectangles give a word of length at most $\abs p+\abs q+6b\le14L+6$; take the infimum over
polygons. Distinct lattice points have $d_{\shthree}(\phi g,\phi h)\ge1$, which turns $14d+6$ into
$20d$. For the covering let $m,n$ be the floors of $x_1,x_2$, let $r$ be the
floor of $x_3+mn/2+(nx_1-mx_2)/2-(x_1-m)(x_2-n)/2$ and $g=(m,n,r)$. Then $q=\phi(g)^{-1}x$ has
$0\le q_1,q_2<1$ and $0\le q_3-q_1q_2/2\le1$, and the polygon bound
$d_{\shthree}(y,z)\le\abs{q_1}+\abs{q_2}+4\abs{q_3-q_1q_2/2}^{1/2}$ for $q=y^{-1}z$ gives
$d_{\shthree}(\phi g,x)\le6$. For (c) compose the map of $\Up(X)$ for $\sigma_k$ with (a) and restrict it to $\Gs k$ and its balls by
\cref{lem:heis}(b).
\end{proof}

\section{Evaluation spaces and central differences}\label{sec:tests}


For $r\in\R$ let $\dil r(x,y,t)=(rx,ry,r^2t)$, a homomorphism of $\Hs k$ with
$\dH k(\dil rg,\dil rh)=r\,\dH k(g,h)$ for $r>0$, and equip $\Hs k$ with Lebesgue measure in the
coordinates; it is invariant under left and right translations and, for $r>0$, $\dil r$
multiplies it by $r^{2k+2}$. For $f\colon\Hs k\to E$ with values in a normed space, $g=(u,t)$ and a horizontal
vector $p$, put $\partial_pf(g)=Df(g)(p,\omega(u,p)/2)$, where $Df(g)$ is the derivative of $f$ in
the coordinates at $g$ if it exists and $0$ otherwise and $\omega$ is the symplectic form of
\cref{def:heis}; where $f$ is differentiable, $\partial_pf(g)$ is the derivative of
$s\mapsto f(g\widehat{sp})$ at $s=0$.

\begin{proposition}\label{prop:evaluation}
Let $k\ge1$, $Q_k=2k+2$, $r_j=2^{-j}$ for $j\in\Z$, let $U$ be $\R^k\times\R^k$ with the norm
$\abs p$, $\Hil=\ell_2(\Z;L_2(\Hs k))$ and $\Fc=C_0(\Hs k;U)$ with the supremum norm. Let
$b\colon\Hs k\to[0,1]$ be the smooth bump function of the coordinates given by Mathlib's
\texttt{ContDiffBump} centred at $0$ with radii $b_*/2$ and $b_*=(2^{12}(k+1)^2)^{-1}$ for the
maximum norm of the coordinates; it equals $1$ on the closed ball of radius $b_*/2$, its nonzero
set is the open coordinate ball of radius $b_*$, and its topological support is the corresponding
closed ball. For $j\in\Z$ and $x\in\Hs k$ put
$b_{jx}(z)=r_j^{-Q_k/2}b(\dil{1/r_j}(z^{-1}x))$. A \emph{test} is a finitely supported
$a\colon\Z\to L_2(\Hs k)$, regarded as an element of $\Hil$; put
$F_a(x)=\sum_jr_j\ip{b_{jx}}{a_j}$.
\begin{enumerate}[label=(\alph*)]
\item For every test $a$ and $x\in\Hs k$ there is $G_a(x)\in U$ such that for every horizontal
$p$ the derivative of $s\mapsto F_a(x\widehat{sp})$ at $s=0$ is
\[
\ip{G_a(x)}p=\sum_jr_j\int\! D_{jx}p(z)\,a_j(z)\,dz,\qquad
D_{jx}p(z)=r_j^{-Q_k/2-1}(\partial_pb)(\dil{1/r_j}(z^{-1}x)),
\]
and $G_a\in\Fc$.
\item For $M\ge0$, $\abs{F_a(g\hat p)-F_a(g)}\le M\abs p$ for all $g,p$ if and only if
$\abs{\ip{G_a(g)}p}\le M\abs p$ for all $g,p$, if and only if $\nrm{G_a}_\infty\le M$. The
\emph{test ball} $\Tb$ is the set of tests $a$ for which some $M\ge0$ has $\nrm a+M\le1$ and
$\abs{F_a(g\hat p)-F_a(g)}\le M\abs p$ for all $g,p$; thus $a\in\Tb$ if and only if
$\nrm a+\nrm{G_a}_\infty\le1$.
\item Let $e(x)\in\ell_\infty(\Tb)$, $e(x)(a)=F_a(x)-F_a(1)$. Then
$\nrm{e(x)-e(y)}\le\dH k(x,y)$, and some $c>0$ has $c\,\dH k(x,y)\le\nrm{e(x)-e(y)}$ for all
$x,y\in\Hs k$.
\item The closed linear span $X_k$ of $e(\Hs k)$ in $\ell_\infty(\Tb)$ is a separable Banach space,
and $\Gp_k(X_k)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
If $b(g)\ne0$, the coordinates of $g=(u,t)$ are at most $b_*$, so $\abs u\le2^{-11}$,
$4\abs t^{1/2}\le2^{-4}$ and $\dH k(1,g)<1/8$ by \cref{lem:heis}(a); as
$\dH k(1,\dil{1/r}(z^{-1}x))=\dH k(z,x)/r$, $b_{jx}$ vanishes where $\dH k(z,x)\ge r_j/8$. The
substitution $v=\dil{1/r}(z^{-1}x)$ gives $dz=r^{Q_k}\,dv$, so $\nrm{b_{jx}}_2=\nrm b_2=:\beta>0$.

(a) As $\dil{1/r}(z^{-1}x\widehat{sp})=\dil{1/r}(z^{-1}x)\widehat{(s/r)p}$, the $s$-derivative of
$b_{j,x\widehat{sp}}(z)$ at $0$ is $D_{jx}p(z)$. The frame vector $(p,\omega(u,p)/2)$ has maximum
norm at most $\abs p$ on the support of $b$, so $\abs{\partial_pb}\le L_b\abs p$; for $\abs s<1$
the integrand vanishes outside the ball of radius $r_j/8+\abs p$ about $x$, where $a_j$ is
integrable, and differentiation under the integral gives the formula, linear in $p$. Dominated
convergence on compact neighbourhoods gives continuity. By Cauchy--Schwarz,
$\abs{\int D_{jx}p\,a_j}$ is at most $\nrm{D_{jx}p}_2$, independent of $x$, times the norm of $a_j$
on $\{\dH k(z,x)<r_j/8\}$, which tends to $0$ as $x$ leaves compact sets; summing over coordinate
vectors, $G_a\in\Fc$.

(b) As $g\widehat{sp}\,\widehat{s'p}=g\widehat{(s+s')p}$, derivative bounds integrate to step
bounds and difference quotients of step bounds give derivative bounds.

(c) For $a\in\Tb$ with its $M\le1$, the step bounds added along a horizontal list from $x$ to $y$
give $\abs{F_a(y)-F_a(x)}\le M\sum_i\abs{p_i}$, hence the upper bound. For the lower bound, changing variables gives
$\nrm{b_{j,xh}-b_{jx}}_2=\nrm{b(\cdot\,u)-b}_2$ with $u=\dil{1/r_j}h$, $\dH k(1,u)=\delta:=
\dH k(1,h)/r_j$. The step bound of $b$ makes $b$ Lipschitz for $\dH k$ with some constant $L'$; if
$\delta\le1$, the difference $b(wu)-b(w)$ vanishes unless $\dH k(1,w)\le9/8$, a set whose
measure $V$ is finite, and is at most $L'\delta$, and if $\delta>1$ the norm is at most $2\beta\le2\beta\delta$.
With $K=\max(L'V^{1/2},2\beta)$ this gives
\begin{equation}\label{eq:tests-bumpdiff}
\nrm{b_{j,xh}-b_{jx}}_2\le K\,r_j^{-1}\dH k(1,h)\qquad(j\in\Z,\ x,h\in\Hs k).
\end{equation}
Let $x\ne y$ and choose $j$ with $r_j\le\dH k(x,y)<2r_j$. Let $a$ be the test with the single layer
$a_j=\gamma b_{jx}$, $\gamma=(\beta(1+K))^{-1}$. Then $\nrm a=\gamma\beta$, and by
\eqref{eq:tests-bumpdiff} and $\dH k(1,\hat p)\le\abs p$,
$\abs{F_a(g\hat p)-F_a(g)}=r_j\gamma\abs{\ip{b_{j,g\hat p}-b_{jg}}{b_{jx}}}\le\gamma\beta K\abs p$;
as $\gamma\beta(1+K)=1$, $a\in\Tb$. The supports of $b_{jx}$ and $b_{jy}$ are disjoint because
$r_j\le\dH k(x,y)$, so
\[
\nrm{e(x)-e(y)}\ge F_a(x)-F_a(y)=r_j\gamma\beta^2=\frac{r_j\beta}{1+K}
>\frac{\beta}{2(1+K)}\,\dH k(x,y).
\]

(d) By (c), $e$ is continuous, so $e(\Hs k)$, its span and the closure $X_k$ are separable; $X_k$
is closed in $\ell_\infty(\Tb)$, and $e$ has the bounds $c$ and $1$.
\end{proof}

\begin{proposition}\label{prop:displacement}
Let $0<k<l$ and $C\in\R$. There is $R\in\N$ for which $\Dp_l(X_k,R,C)$ fails.
\end{proposition}

Suppose that $\Dp_l(X_k,R,C)$ holds for every $R\in\N$. \Cref{lem:approx} with $\rho=4$, $m=n+1$
gives functions $f_n\colon\Hs l\to X_k$ with lifted derivatives, \cref{lem:sides} averages them over
rectangles with product $z=(0,0,1)$, and \cref{sec:rank} contradicts \eqref{eq:tests-lower} by
\eqref{eq:tests-endpoint}.

\begin{lemma}\label{lem:lifts}
Let $k\ge1$. Give $\Hil\times\Fc^*$ the norm $\max(\nrm h,\nrm\Lambda)$ and let
$\Pair(h,\Lambda)\in\ell_\infty(\Tb)$, $\Pair(h,\Lambda)(a)=\ip ha+\Lambda(G_a)$; then
$\Pair$ is linear and $\abs{\Pair(y)(a)}\le\nrm y$ for $a\in\Tb$.
\begin{enumerate}[label=(\alph*)]
\item Every $x\in X_k$ equals $\Pair(h,\Lambda)$ for some $h\in\Hil$ and $\Lambda\in\Fc^*$ with
$\nrm h\le\nrm x$ and $\nrm\Lambda\le\nrm x$.
\item Let $Y$ be a locally compact Hausdorff normal space with its Borel sets, $E$ a
finite-dimensional real inner product space and $\Lambda\in C_0(Y;E)^*$. The \emph{variation
measure} $m_\Lambda$ is the regular Borel measure given by the Riesz--Markov theorem with
$\int f\,dm_\Lambda=\sup\{\Lambda(G):\abs{G}\le f\}$ for continuous compactly supported $f\ge0$.
Then $m_\Lambda(Y)\le\nrm\Lambda$, and some strongly measurable $\varrho\colon Y\to E$ with
$\abs{\varrho}\le1$ everywhere has $\Lambda(G)=\int\ip{\varrho}{G}\,dm_\Lambda$ for all
$G\in C_0(Y;E)$.
\item Every $x\in X_k$ has $h\in\Hil$, a finite Borel measure $m$ on $\Hs k$ and a strongly
measurable $\sigma\colon\Hs k\to U$ with $\nrm h\le\nrm x$, $m(\Hs k)\le\nrm x$, $\abs\sigma\le1$
everywhere and $x(a)=\ip ha+\int\ip{\sigma}{G_a}\,dm$ for $a\in\Tb$.
\item Let $E\subseteq X_k$ be a finite-dimensional subspace, $\alpha$ a measurable space and
$\varphi\colon\alpha\to\ell_\infty(\Tb)$ strongly measurable with values in $E$. Some strongly
measurable $\psi\colon\alpha\to\Hil\times\Fc^*$ has $\Pair(\psi(s))=\varphi(s)$ and
$\nrm{\psi(s)}\le3\nrm{\varphi(s)}$ for every $s\in\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bound on $\Pair$ follows from \cref{prop:evaluation}(b). (a) The relations $x(c)=s\,x(a)+t\,x(b)$
for $a,b,c\in\Tb$ with $c=sa+tb$ hold for each $e(x)$ and define a closed subspace, so $x$ extends
by rescaling to a linear $u$ on all tests with $\abs{u(a)}\le\nrm x(\nrm a+\nrm{G_a}_\infty)$.
A Hahn--Banach extension from the graph $\{(a,G_a)\}$ in $\Hil\oplus_1\Fc$ and the Riesz
representation on $\Hil$ give $(h,\Lambda)$.

(b) For continuous compactly supported $f\ge0$ let $V(f)=\sup\{\Lambda(G):\abs G\le f\}\le\nrm\Lambda\sup f$.
$V$ is additive, since a field $G$ with $\abs G\le f_1+f_2$ splits into $G_i=f_iG/(f_1+f_2)$, set
to zero where $f_1+f_2=0$ and continuous there as $\abs{G_i}\le\abs G$; the Riesz--Markov theorem
gives $m_\Lambda$. Testing $V$ at Urysohn functions, with values in $[0,1]$ and equal to $1$ on a
compact set, and inner regularity give $m_\Lambda(Y)\le\nrm\Lambda$. For compactly supported $G$,
$V(\abs G)$ with $\pm G$ gives $\abs{\Lambda(G)}\le\int\abs G\,dm_\Lambda\le
m_\Lambda(Y)^{1/2}\nrm G_{L_2(m_\Lambda;E)}$, so a Hahn--Banach extension and the Riesz
representation in $L_2(m_\Lambda;E)$ give $\varrho_0$ with $\Lambda(G)=\int\ip{\varrho_0}G\,dm_\Lambda$
for these $G$. The same inequality, tested on compactly supported approximations of
$\varrho_0/\abs{\varrho_0}$ on $\{\abs{\varrho_0}>1\}$, gives $\abs{\varrho_0}\le1$ almost everywhere;
put $\varrho=\varrho_0$ there and $\varrho=0$ elsewhere, and pass to all $G\in C_0(Y;E)$ by uniform
approximation, as $m_\Lambda$ is finite and $\abs\varrho\le1$.

(c) Apply (b) to the $\Lambda$ of (a).

(d) Take unit vectors $v_1,\dots,v_N\in E$, none if $E=\{0\}$, such that every $v\ne0$ in $E$ has
$\nrm{v-\nrm vv_i}\le\nrm v/2$ for some $i$ (compactness of the unit sphere of $E$), lifts $y_i$ of
norm at most $1$ by (a), and a continuous linear right inverse $S$ of $\Pair$ on $E$, built from
lifts of a basis. For $v\in E$ let $c(v)=v_i$ and $\ell(v)=y_i$ for the least $i$ with
$\nrm{v-\nrm vv_i}\le\nrm v/2$, and $c(v)=\ell(v)=0$ if there is none. With $u_0=\varphi(s)$ and
$u_{q+1}=u_q-\nrm{u_q}c(u_q)$, the $u_q$ lie in $E$, are strongly measurable, since the sets on
which a given $i$ is the least admissible index are measurable, and satisfy
$\nrm{u_q}\le2^{-q}\nrm{\varphi(s)}$. For $P$ with $\nrm S2^{-P}\le1$ put
$\psi(s)=\sum_{q<P}\nrm{u_q}\ell(u_q)+S(u_P)$. Then $\Pair(\psi(s))=\sum_{q<P}(u_q-u_{q+1})+u_P=
\varphi(s)$, and $\nrm{\psi(s)}\le\sum_{q<P}2^{-q}\nrm{\varphi(s)}+\nrm{\varphi(s)}\le
3\nrm{\varphi(s)}$.
\end{proof}

\begin{lemma}\label{lem:approx}
Let $l\ge1$, let $X$ be a real normed space and $C\in\R$ with $\Dp_l(X,R,C)$ for every $R\in\N$.
There are $L,A\ge0$ such that for every $\rho\in\R$ and real $m>0$ there are a finite
$S\subseteq\Hs l$, functions $\psi_\gamma\colon\Hs l\to\R$ and vectors $v_\gamma\in X$
($\gamma\in\Hs l$) with the following properties for $f=\sum_{\gamma\in S}\psi_\gamma v_\gamma$ and all $g,h$ with
$\dH l(1,g),\dH l(1,h)\le\rho$: each $\psi_\gamma$ is differentiable in the coordinates at $g$,
$\nrm{\sum_{\gamma\in S}\partial_p\psi_\gamma(g)\,v_\gamma}\le L\abs p$ for horizontal $p$, and
\[
\dH l(g,h)-A/m\le\nrm{f(g)-f(h)}\le L\,\dH l(g,h)+A/m .
\]
Moreover, let $k\ge1$, let $S\subseteq\Hs l$ be finite, $\psi_\gamma\colon\Hs l\to\R$ and
$v_\gamma\in X_k$ for $\gamma\in\Hs l$, let $\Omega\subseteq\Hs l$ be measurable and $L\in\R$ with
$\nrm{\sum_{\gamma\in S}\partial_p\psi_\gamma(g)v_\gamma}\le L\abs p$ for $g\in\Omega$ and all $p$. For
each of the $2l$ coordinate vectors $e_i$ of $\R^l\times\R^l$ there is a strongly measurable
$y_i\colon\Hs l\to\Hil\times\Fc^*$ with $\nrm{y_i(g)}\le3\max(L,0)$ for all $g$ and
$\Pair(y_i(g))=\sum_{\gamma\in S}\partial_{e_i}\psi_\gamma(g)v_\gamma$ for $g\in\Omega$.
\end{lemma}

\begin{proof}
Let $A_0=\max(C,0)(2l+10)$, $c_\star=\sqrt{2l}+4$, $a=\min(b_*/2,1)/c_\star$ with the radius $b_*$
of \cref{prop:evaluation} for the rank $l$, $s_\star=1/(8a)$ and $\rho'=\rho+c_\star/m$; for
$\rho<0$ the assertions on $g,h$ are empty. Dividing the map of
$\Dp_l(X,\lceil(2l+10)m\rho'\rceil_+,C)$, with $\lceil\cdot\rceil_+$ the natural-number ceiling ($0$
for negative arguments), by $m$ times its scale and recentring gives, by \cref{lem:heis}(b), a map
$F$ and, on the finite set $S$ of $\gamma\in\Gs l$ with $\dH l(1,\gamma)\le m\rho'$, values
$v_\gamma=F(\dil{1/m}\gamma)$ with $d\le\nrm{v_\gamma-v_{\gamma'}}\le A_0d$,
$d=\dH l(\dil{1/m}\gamma,\dil{1/m}\gamma')$. Let
$\theta_\gamma(g)=b\bigl(\dil{am}((\dil{1/m}\gamma)^{-1}g)\bigr)$, with the bump $b$ of
\cref{prop:evaluation} for the rank $l$, and $\psi_\gamma=\theta_\gamma/\sum_{\gamma'\in S}\theta_{\gamma'}$,
the quotient being $0$ where the denominator vanishes. Then $\theta_\gamma=1$ where
$\dH l(\dil{1/m}\gamma,g)\le c_\star/m$ and $\theta_\gamma=0$ where
$\dH l(\dil{1/m}\gamma,g)\ge s_\star/m$. By \cref{lem:heis}(c) every $g$ with $\dH l(1,g)\le\rho$
has some $\gamma\in S$ with $\dH l(\dil{1/m}\gamma,g)\le c_\star/m$, so the denominator is at least
$1$ on this ball, and at each point of the ball the $\psi_\gamma$ are differentiable in the
coordinates, as quotients of smooth functions with nonzero denominator. Disjoint balls of
radius $1/(3m)$ about the points $\dil{1/m}\gamma$ show that at most $N_0=(3s_\star+1)^{2l+2}$ terms are
active at each point, and $\abs{\partial_p\psi_\gamma}\le(1+N_0)L_\theta m\abs p$ with the
derivative bound $L_\theta$ of the $\theta_\gamma$.
As $\sum_\gamma\partial_p\psi_\gamma=0$, subtracting the value $v_{\gamma_0}$ at a centre within
$c_\star/m$ of $g$ leaves active differences at most $B_0/m$, $B_0=A_0(s_\star+c_\star)$, which gives
$L=\max(A_0,N_0(1+N_0)L_\theta B_0)$ and, moving endpoints to the centres,
$A=2(B_0+(A_0+1)c_\star)$; neither depends on $m$ or $\rho$.

The coordinate derivative of any real function on a finite-dimensional space, set to $0$ off its
set of differentiability, is Borel measurable (Mathlib's \texttt{measurable\_fderiv\_apply\_const});
hence \cref{lem:lifts}(d) applies, in the span of the $v_\gamma$, to
$g\mapsto\one_\Omega(g)\sum_{\gamma\in S}\partial_{e_i}\psi_\gamma(g)v_\gamma$.
\end{proof}

\begin{lemma}\label{lem:sides}
Let $l\ge1$, $\zeta\colon\Hs l\to\R$, $g_0\in\Hs l$ and $t>0$. For $c\in\Hs l$ and horizontal $q$
put $s_{c,q}(g)=t^{-Q_l}\int_0^1\zeta\big(\dil{1/t}(g_0^{-1}g)(c\,\widehat{sq})^{-1}\big)\,ds$, the
interval integral being $0$ if the integrand is not integrable (\cref{sec:defs}). For
horizontal $p_0,p_1,\dots$ let $c_0=1$, $c_{j+1}=c_j\hat p_j$, let $N\in\N$,
$S_N=\sum_{j<N}\abs{p_j}$ and $w_i=\sum_{j<N}(p_j)_is_{c_j,p_j}$ for each of the $2l$ coordinates
$i$ of $\R^l\times\R^l$.
\begin{enumerate}[label=(\alph*)]
\item Side weights. If $\zeta\ge0$, then $s_{c,q}\ge0$; if $\zeta$ is continuous, so are $s_{c,q}$
and $w_i$; if $\abs\zeta\le B$, then $\abs{s_{c,q}}\le t^{-Q_l}B$; if $\zeta$ is continuous with
compact support, then $\int s_{c,q}=\int\zeta$.
\item Supports. Let $\zeta(u)\ne0$ imply $\dH l(1,u)\le\rho$ and put $\rho'=\rho+2S_N$. Then
$s_{c,q}(g)=0$ if $\dH l(g_0,g)>t(\rho+\dH l(1,c)+\abs q)$, $w_i(g)=0$ if $\dH l(g_0,g)>t\rho'$,
$w_i$ has compact support, and if $\abs\zeta\le B$ and $\rho'>0$, then
$\abs{w_i}\le S_NB\rho'^{Q_l}(t\rho')^{-Q_l}\one_{\{\dH l(g_0,\cdot)\le t\rho'\}}$. If moreover
$\zeta$ is continuous with compact support, then $\int w_i=(\sum_{j<N}p_j)_i\int\zeta$, and if also
$\zeta\ge0$, then $\int\abs{w_i}\le S_N\int\zeta$.
\item Averaging kernel. For $\rho>0$ the function $\zeta_\rho=(\rho-\dH l(1,\cdot))_+/\int(\rho-\dH l(1,\cdot))_+$ is
continuous, nonnegative, of integral $1$, bounded by $\rho/\int(\rho-\dH l(1,\cdot))_+$, and
vanishes outside the closed ball of radius $\rho$ about $1$.
\item Endpoint identity. Let $k\ge1$, let $S\subseteq\Hs l$ be finite, $\psi_\gamma\colon\Hs l\to\R$ and
$v_\gamma\in\ell_\infty(\Tb)$ for $\gamma\in\Hs l$, $f=\sum_{\gamma\in S}\psi_\gamma v_\gamma$, let
$\Omega\subseteq\Hs l$ be compact and $L,M\in\R$ such that for $g\in\Omega$ and $\gamma\in S$ the
function $\psi_\gamma$ is differentiable in the coordinates at $g$ and
$\nrm{\sum_{\gamma\in S}\partial_q\psi_\gamma(g)v_\gamma}\le L\abs q$ for all $q$. Let
$y_i=(h_i,\Lambda_i)\colon\Hs l\to\Hil\times\Fc^*$ be strongly measurable with $\nrm{y_i}\le M$
and $\Pair(y_i(g))=\sum_{\gamma\in S}\partial_{e_i}\psi_\gamma(g)v_\gamma$ for $g\in\Omega$. Let $\zeta$
be continuous with compact support, $g_0\dil t(uc_j\widehat{sp_j})\in\Omega$ for
$u\in\supp\zeta$, $j<N$, $s\in[0,1]$, and $s_{c_j,p_j}(g)\ne0$ imply $g\in\Omega$ for $j<N$. Then
there is $Z=(h,\Lambda)\in\Hil\times\Fc^*$ with $h=\sum_i\int w_ih_i$,
$\Lambda(G)=\sum_i\int w_i(g)\Lambda_i(g)(G)\,dg$ for $G\in\Fc$, and
\begin{equation}\label{eq:tests-endpoint}
\Pair(Z)=t^{-1}\int\zeta(u)\big(f(g_0\dil t(uc_N))-f(g_0\dil tu)\big)\,du .
\end{equation}
\item Lower estimate. Let $k\ge1$, $z=(0,0,1)\in\Hs l$, $f\colon\Hs l\to\ell_\infty(\Tb)$, $\Omega\subseteq\Hs l$, $L\ge0$ and
$A\in\R$ with $\dH l(g,h)-A\le\nrm{f(g)-f(h)}\le L\dH l(g,h)+A$ for $g,h\in\Omega$. Let $\zeta\ge0$
be continuous with compact support and integral $1$, $\dH l(1,u)\le\rho$ for $u\in\supp\zeta$,
and $g_0,g'\in\Hs l$ with $\dH l(g_0,g')\le t\rho$, such that $g_0\dil tu,g_0\dil t(uz)\in\Omega$ for
$u\in\supp\zeta$, $g',g'\dil tz\in\Omega$, and $u\mapsto f(g_0\dil t(uz))-f(g_0\dil tu)$ is
continuous at the points of $\supp\zeta$. If $a\in\Tb$ and $\eta\in\R$ satisfy
$\nrm{x'}-\eta\le\abs{x'(a)}$ for $x'=t^{-1}(f(g'\dil tz)-f(g'))$, then
\begin{equation}\label{eq:tests-lower}
\dH l(1,z)-\eta-\frac At-\frac{2(2Lt\rho+A)}t
\le\Big|\Big(t^{-1}\!\int\zeta(u)\big(f(g_0\dil t(uz))-f(g_0\dil tu)\big)\,du\Big)(a)\Big| .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $w\in\Hs l$ the map $u\mapsto g_0\dil t(uw)$ is a homeomorphism with inverse
$g\mapsto\dil{1/t}(g_0^{-1}g)w^{-1}$, and the substitution $g=g_0\dil t(uw)$ gives
$dg=t^{Q_l}\,du$. Applied with $w=c\,\widehat{sq}$ and Fubini, it gives for bounded strongly
measurable $D$ and $\zeta$ continuous with compact support
\begin{equation}\label{eq:tests-swap}
\int\zeta(u)\int_0^1D\big(g_0\dil t(uc\,\widehat{sq})\big)\,ds\,du=\int s_{c,q}(g)D(g)\,dg ;
\end{equation}
$D=1$ gives $\int s_{c,q}=\int\zeta$. Positivity, continuity and the bound are read off the
definition.

(b) If $s_{c,q}(g)\ne0$, some $s\in[0,1]$ has $\zeta(u)\ne0$ for
$u=\dil{1/t}(g_0^{-1}g)(c\,\widehat{sq})^{-1}$, so $\dH l(g_0,g)=t\,\dH l(1,uc\,\widehat{sq})\le
t(\rho+\dH l(1,c)+\abs q)$. As $\dH l(1,c_j)\le\sum_{i<j}\abs{p_i}$, the terms of $w_i$ vanish
where $\dH l(g_0,g)>t\rho'$, and (a) with $\abs{(p_j)_i}\le\abs{p_j}$ gives the pointwise bound
$\abs{w_i}\le S_Nt^{-Q_l}B$ there. Linearity and (a) give the integrals of $w_i$ and $\abs{w_i}$.

(c) The numerator is continuous, vanishes outside the ball and is positive on the open ball, which
has positive measure.

(d) Write $f'_q(g)=\sum_{\gamma\in S}\partial_q\psi_\gamma(g)v_\gamma$. For $u\in\supp\zeta$ and $j<N$ the
curve $s\mapsto g_0\dil t(uc_j\widehat{sp_j})$ stays in $\Omega$ and moves by right multiplication
with $\widehat{ts'p_j}$, so $f$ along it has at every $s\in[0,1]$ the derivative $t f'_{p_j}$, which
is strongly measurable in $s$ and of norm at most $tL\abs{p_j}$. The fundamental theorem of
calculus for a function with a derivative at every point of $[0,1]$ and an integrable derivative,
applied on each side, and telescoping over $j<N$ give
$\zeta(u)(f(g_0\dil t(uc_N))-f(g_0\dil tu))=t\sum_{j<N}\int_0^1\zeta(u)f'_{p_j}(g_0\dil t(uc_j
\widehat{sp_j}))\,ds$. Integrating in $u$ and applying \eqref{eq:tests-swap} to
$\one_\Omega f'_{p_j}$, then $f'_{p_j}=\sum_i(p_j)_if'_{e_i}$ and $f'_{e_i}=\Pair(y_i)$ on $\Omega$,
which contains the support of $s_{c_j,p_j}$, the right side of \eqref{eq:tests-endpoint} equals
$\sum_i\int w_i(g)\Pair(y_i(g))\,dg$. Since $w_i$ is integrable and $y_i$ is bounded and strongly
measurable, $h$ is a Bochner integral and $\Lambda$ is a bounded functional with
$\nrm\Lambda\le M\sum_i\int\abs{w_i}$; evaluation at $a\in\Tb$ commutes with the integrals, so
$\Pair(Z)(a)=\sum_i\int w_i(g)\Pair(y_i(g))(a)\,dg$.

(e) Since $z$ is central and
$\dil t(uz)=\dil tu\,\dil tz$, one has $\dH l(g_0\dil t(uz),g'\dil tz)=\dH l(g_0\dil tu,g')\le
t\rho+\dH l(g_0,g')\le2t\rho$ for $u\in\supp\zeta$. The upper estimate twice bounds the distance of
$f(g_0\dil t(uz))-f(g_0\dil tu)$ from $f(g'\dil tz)-f(g')$ by $2(2Lt\rho+A)$; as $\zeta\ge0$ has
integral $1$, the averaged vector in \eqref{eq:tests-lower} is within $2(2Lt\rho+A)/t$ of $x'$. By
the lower estimate and $\dH l(g',g'\dil tz)=t\,\dH l(1,z)$, $\nrm{x'}\ge\dH l(1,z)-A/t$, and
$\abs{x'(a)}\ge\nrm{x'}-\eta$ gives \eqref{eq:tests-lower}.
\end{proof}

\section{Concentration of the two square energies}\label{sec:profiles}

If two lifts $(h,\Lambda)$, $(h',\Lambda')$ of \cref{lem:lifts} represent the same element, their
difference pairs to zero with every test, and \cref{lem:energies}(1) bounds the square energy of
$\Lambda-\Lambda'$ by $\nrm{h-h'}^2$. Multiplication by polynomials in \cref{sec:insert} needs a second
kernel built from coordinate ramps; its energy differs from the first by a bound independent of the
finite set $J$ of layers, and after extraction of the large profiles by a small amount for all $J$ at
once.

We keep the notation of \cref{prop:evaluation}, with $k\ge1$ and $U=\R^k\times\R^k$. A
\emph{representation} of $\Lambda\in\Fc^*$ is a pair $(\sigma,m)$ of a finite Borel measure $m$ and a
map $\sigma\colon\Hs k\to U$ with $\nrm{\sigma(x)}\le1$ for every $x$ and
$\Lambda(G)=\int\ip{\sigma}{G}\,dm$ on $\Fc$, the integral being the totalised integral of the
conventions of \cref{sec:defs}, so that no measurability of $\sigma$ is required; by
\cref{lem:lifts} there is one with $\sigma$ strongly measurable and $m=m_\Lambda$, the variation measure,
and $m_\Lambda(\Hs k)\le\nrm\Lambda$. Let $(\partial_eb)(g)=\frac{d}{dt}b(g\,\widehat{te})|_{t=0}$ and let
$D_j(x)e\in L_2(\Hs k)$ be $z\mapsto r_j^{-Q_k/2}(\partial_eb)(\dil{1/r_j}(z^{-1}x))$, so that
$D_j(x)e=r_jD_{jx}e$ with $D_{jx}$ as in \cref{sec:tests}. For
$\phi\in L_2(\Hs k)$ let $S_j\phi=G_{\phi^{(j)}}$, where $\phi^{(j)}\in\Hil$ carries $\phi$ at the
index $j$ and zero elsewhere; then $\ip{S_j\phi(x)}{e}=\ip{D_j(x)e}{\phi}$.

\begin{lemma}\label{lem:energies}
Let $k\ge1$. For $\Lambda\in\Fc^*$ let $T_j\Lambda\in L_2(\Hs k)$ be given by
$\ip{T_j\Lambda}{\phi}=\Lambda(S_j\phi)$ and put $\En J(\Lambda)=\sum_{j\in J}\nrm{T_j\Lambda}^2$ for
finite $J\subset\Z$. Let $W$ be the closed unit ball of $\R^{2k+1}$ for the maximum norm, write
$u_1,\dots,u_{2k+1}$ for the coordinates of $u\in\Hs k$, and put
$b'(u,w)=b(u)\prod_{i=1}^{2k+1}\min(\max(u_i-w_i,0),2)$ and $M_b=\iint_{\Hs k\times W}b'^2>0$, for
Haar measure times Lebesgue measure. Let $D'_j(x)e\in L_2(\Hs k\times W;L_2(\Hs k))$ be
$(z,w)\mapsto r_j^{-Q_k/2}M_b^{-1/2}b'(\dil{1/r_j}(z^{-1}x),w)\,D_0(1)e$, let $S'_ja(x)=D'_j(x)^*a$,
define $T'_j\Lambda$ by $\ip{T'_j\Lambda}{a}=\Lambda(S'_ja)$, and
$\Enp J(\Lambda)=\sum_{j\in J}\nrm{T'_j\Lambda}^2$. Put
$K_J(x,y;e,e')=\sum_{j\in J}\bigl(\ip{D'_j(x)e}{D'_j(y)e'}-\ip{D_j(x)e}{D_j(y)e'}\bigr)$ and
$C_{x,m}(y)=\dil{2^{-m}}(x^{-1}y)$ for $x\in\Hs k$, $m\in\Z$, and let $\tau_*\Lambda=\Lambda(\,\cdot\circ\tau)$
for a homeomorphism $\tau$ of $\Hs k$.
\begin{enumerate}[label=(\arabic*)]
\item If $(h,\Lambda)\in\Hil\times\Fc^*$ and $\Pair(h,\Lambda)=0$, then $T_j\Lambda=-h_j$ for every $j$
and $\En J(\Lambda)\le\nrm h^2$ for every finite $J$.
\item There are $C_E,C_S,C_0\ge0$ such that for all finite $J$, all $x,y,y'\in\Hs k$ and
$e,e'\in U$ we have $\abs{K_J(x,y;e,e')}\le C_E\nrm e\nrm{e'}$ and, whenever
$0<r\le\min(\dH k(x,y),\dH k(x,y'))$,
\[
 \abs{K_J(x,y;e,e')-K_J(x,y';e,e')}\le C_S\nrm e\nrm{e'}\,\dH k(y,y')/r,
\]
and $\abs{\Enp J(\Lambda)-\En J(\Lambda)}\le C_0\,m(\Hs k)^2$ for every $\Lambda$ and every
representation $(\sigma,m)$ of $\Lambda$.
\item $\En J((C_{x,m})_*\Lambda)=\En{J-m}(\Lambda)$ and $\Enp J((C_{x,m})_*\Lambda)=\Enp{J-m}(\Lambda)$,
where $J-m=\{j-m:j\in J\}$.
\item Call a sequence $c=(x_n,m_n)$ in $\Hs k\times\Z$ a \emph{frame}, and $L\in\Fc^*$ a
\emph{profile} of $(\Lambda_n)$ in $c$ if $(C_{x_n,m_n})_*\Lambda_n(G)\to L(G)$ for every $G\in\Fc$. Say
that the energies of $(\Lambda_n)$ \emph{vanish uniformly} if for every $\varepsilon>0$ there is $N$ with
$\En J(\Lambda_n)\le\varepsilon$ for all $n\ge N$ and all finite $J$. There is $C_P\ge0$ such that
whenever the energies of $(\Lambda_n)$ vanish uniformly and $L$ is a profile of $(\Lambda_n)$ in some
frame, $T_jL=0$ for every $j$ and $\Enp J(L)\le C_P\nrm L^2$ for every finite $J$.
\item If $T_j\Lambda=0$ for every $j$, then $m_\Lambda(\{y\})=0$ for every $y\in\Hs k$, and
$\int\ip{\sigma}{v}\,dm_\Lambda=0$ for every $v\in U$ and every strongly measurable $\sigma$ such that
$(\sigma,m_\Lambda)$ is a representation of $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Scaling finitely supported tests into $\Tb$ gives $\ip{h}{a}+\Lambda(G_a)=0$ for all of them. For
$a=\phi^{(j)}$ this reads $\ip{h_j+T_j\Lambda}{\phi}=0$. Hence $T_j\Lambda=-h_j$ and $\En J(\Lambda)=\sum_{j\in J}\nrm{h_j}^2\le\nrm h^2$.

(2) The change of variables $v=\dil{1/r_j}(z^{-1}x)$ gives $dz=r_j^{Q_k}\,dv$, and hence
\[
 \ip{D_j(x)e}{D_j(y)e'}=K(\dil{1/r_j}(x^{-1}y))(e,e'),\qquad
 \ip{D'_j(x)e}{D'_j(y)e'}=A(\dil{1/r_j}(x^{-1}y))\,B(e,e'),
\]
with $K(u)(e,e')=\int\partial_eb(v)\,\partial_{e'}b(vu)\,dv$,
$A(u)=M_b^{-1}\iint b'(v,w)b'(vu,w)\,dv\,dw$ and $B(e,e')=\ip{D_0(1)e}{D_0(1)e'}=K(1)(e,e')$; here
$M_b>0$ as $b'$ is continuous and positive at $(1,w)$ when all $w_i<0$. Since $b,b'$ vanish at distance
$1/8$ from $1$, $D'_j(x)e$ is orthogonal to $D'_j(y)e'$ when $\dH k(x,y)\ge r_j/4$; with
$\nrm{D'_j(x)e}=\nrm{D_0(1)e}$ and continuity in $x$, $S'_ja$ has compact support for $a$ in the span of
the $D'_j(y)e$, vanishes for $a$ orthogonal to it, and $\nrm{S'_ja}\le\nrm{D_0(1)}\nrm a$ passes to the
closure; so $S'_j$ maps into $\Fc$.

For the standard basis $(e_s)_{s<2k}$ of $U$ let $\beta_{ss'}(u)=A(u)B(e_s,e_{s'})-K(u)(e_s,e_{s'})$. Then
$\beta_{ss'}(1)=0$ as $A(1)=1$, $\beta_{ss'}=0$ when $\dH k(1,u)\ge1/4$, and $\beta_{ss'}$ is
$L_{ss'}$-Lipschitz, since $b,b',\partial b$ are Lipschitz with compact support; and
$K_J(x,y;e_s,e_{s'})=\sum_{j\in J}\beta_{ss'}(\dil{1/r_j}(x^{-1}y))$. With $d=\dH k(x,y)>0$ we have
$\dH k(1,\dil{1/r_j}(x^{-1}y))=d/r_j$, so the term $j$ vanishes unless $r_j>4d$ and is then at most
$L_{ss'}d/r_j$; as $\sum_{r_j>4d}r_j^{-1}\le2/(4d)$, the sum is at most $L_{ss'}/2$ (for $d=0$ it
vanishes). Likewise each term
of $K_J(x,y;e_s,e_{s'})-K_J(x,y';e_s,e_{s'})$ is at most $L_{ss'}\dH k(y,y')/r_j$ and vanishes unless
$r_j>4r$. Expanding $e,e'$ gives both bounds with $C_E=C_S=\sum_{s,s'}L_{ss'}/2$.

As $\nrm{T_j\Lambda}^2=\Lambda(S_jT_j\Lambda)$ and $\nrm{T'_j\Lambda}^2=\Lambda(S'_jT'_j\Lambda)$,
$\Enp J(\Lambda)-\En J(\Lambda)=\Lambda(\Psi)$ with $\Psi=\sum_{j\in J}(S'_jT'_j\Lambda-S_jT_j\Lambda)$,
and $\ip{\Psi(x)}{e}=\Lambda(\Phi)$ for $\Phi=\sum_{j\in J}(S'_jD'_j(x)e-S_jD_j(x)e)$, where
$\ip{\Phi(y)}{e'}=K_J(y,x;e',e)$. By the first bound $\nrm{\Phi(y)}\le C_E\nrm e$ for every $y$. For a
representation $(\sigma,m)$ and a field $F\in\Fc$ with $\nrm{F(y)}\le c$ for all $y$ one has
$\abs{\Lambda(F)}\le c\,m(\Hs k)$, since $\nrm{\sigma(y)}\le1$ (and the totalised integral of a
non-integrable function is $0$). Hence $\abs{\ip{\Psi(x)}{e}}=\abs{\Lambda(\Phi)}\le C_E\nrm e\,m(\Hs k)$,
so $\nrm{\Psi(x)}\le C_Em(\Hs k)$ for every $x$, and
$\abs{\Enp J(\Lambda)-\En J(\Lambda)}=\abs{\Lambda(\Psi)}\le C_Em(\Hs k)^2$; thus $C_0=C_E$ serves.

(3) Inserting a representation $(\sigma,\mu)$ twice in $\nrm{T_j\Lambda}^2=\Lambda(S_jT_j\Lambda)$ gives $\nrm{T_j\Lambda}^2=\int\!\!\int K(\dil{1/r_j}(y^{-1}x))(\sigma(y),\sigma(x))\,d\mu(y)\,d\mu(x)$, and
$\tau_*\Lambda$ has the representation $(\sigma\circ\tau^{-1},\tau_*\mu)$. For $\tau=C_{x,m}$,
$\dil{1/r_j}(\tau(y)^{-1}\tau(y'))=\dil{1/r_{j-m}}(y^{-1}y')$, so
$\nrm{T_j\tau_*\Lambda}=\nrm{T_{j-m}\Lambda}$, and likewise for $T'_j$.

(4) By (3), $\abs{(C_{x_n,m_n})_*\Lambda_n(S_j\phi)}\le\nrm{T_{j-m_n}\Lambda_n}\nrm{\phi}\le
\En{\{j-m_n\}}(\Lambda_n)^{1/2}\nrm{\phi}\to0$, so $L(S_j\phi)=0$ and $T_jL=0$. Then $\En J(L)=0$, and (2)
with the representation $(\sigma,m_L)$ gives $\Enp J(L)\le C_0\nrm L^2$.

(5) Fix $y,e$. As $T_j\Lambda=0$, $0=\Lambda(S_jD_j(y)e)=\int K(\dil{1/r_j}(x^{-1}y))(\sigma(x),e)\,dm_\Lambda(x)$
for every $j$, with integrands bounded uniformly in $j$. As $j\to\infty$ the integrand tends to $0$ for
$x\ne y$ and equals $B(\sigma(y),e)$ at $x=y$; dominated convergence gives $m_\Lambda(\{y\})B(\sigma(y),e)=0$. The form $B$ is positive
definite: $B(p,p)=\nrm{\partial_pb}_2^2$, and $\partial_pb$ is continuous, so $B(p,p)=0$ forces
$\partial_pb=0$ everywhere; if $\partial_pb=0$ with $p\ne0$, then $t\mapsto b(\widehat{tp})$ is constant, but it is
$b(1)=1$ at $t=0$ and $0$ at $t=1/\abs p$, at distance at least one from $1$. Let $\Gamma$ be given by
$B(e,e')=\ip{e}{\Gamma e'}$; taking $e=\Gamma^{-1}\sigma(y)$ gives
$m_\Lambda(\{y\})\nrm{\sigma(y)}^2=0$, and $\nrm\sigma=1$ holds $m_\Lambda$-almost everywhere since $\nrm\Lambda\le\int\nrm\sigma\,dm_\Lambda\le m_\Lambda(\Hs k)\le\nrm\Lambda$, so
$m_\Lambda(\{y\})=0$. As $j\to-\infty$ the integrand tends to $K(1)(\sigma(x),e)=\ip{\sigma(x)}{\Gamma e}$
by the Lipschitz continuity of $K$, because $\dH k(1,\dil{1/r_j}(x^{-1}y))=\dH k(x,y)/r_j\to0$; hence
$\int\ip{\sigma}{\Gamma e}\,dm_\Lambda=0$, and $e=\Gamma^{-1}v$ gives the claim.
\end{proof}

For frames $c=(x_n,m_n)$ and $c'=(x'_n,m'_n)$ put $a_n=m_n-m'_n$ and
$q_n=\dil{2^{-m_n}}(x_n'^{-1}x_n)$, so that $C_{x'_n,m'_n}(y)=\dil{2^{a_n}}(q_nC_{x_n,m_n}(y))$. The
frames are \emph{orthogonal} if $a_n\to-\infty$, or $a_n\to\infty$, or $a_n$ is constant and
$\dH k(1,q_n)\to\infty$; they are \emph{comparable} if $a_n$ is constant and $q_n$ converges.

\begin{proposition}\label{prop:extraction}
Let $k\ge1$, let $(\Lambda_n)$ be a sequence in $\Fc^*$, and for frames $c^1,\dots,c^P$ and
$L_1,\dots,L_P\in\Fc^*$ put $\rho_n=\Lambda_n-\sum_p((C_{c^p_n})^{-1})_*L_p$.
\begin{enumerate}[label=(\arabic*)]
\item If $\nrm{\Lambda_n}\le M$ for all $n$, each $L_p$ is a profile of $(\Lambda_n)$ in $c^p$, the
frames are pairwise orthogonal and $m_{L_p}(\{y\})=0$ for all $p$ and $y$, then $\sum_p\nrm{L_p}\le M$.
\item $\nrm{\rho_n}\le\nrm{\Lambda_n}+\sum_p\nrm{L_p}$; if the energies of $(\Lambda_n)$ vanish
uniformly and $T_jL_p=0$ for all $p,j$, then the energies of $(\rho_n)$ vanish uniformly.
\item Let $\nrm{\Lambda_n}\le M$ for all $n$, let the energies of $(\Lambda_n)$ vanish uniformly and
$\eta>0$. Let $\mathsf H$ be a property of pairs $(\varphi,c)$ of a strictly increasing
$\varphi\colon\N\to\N$ and a frame $c$ such that $\mathsf H(\varphi,c)$ implies
$\mathsf H(\varphi\circ\psi,c\circ\psi)$ for strictly increasing $\psi$, and such that for every strictly
increasing $\varphi$ and every nonzero profile $L$ of $(\Lambda_{\varphi(n)})$ in a frame $c$ some
strictly increasing $\psi$ has $\mathsf H(\varphi\circ\psi,c\circ\psi)$. Then there are $P\in\N$, a
strictly increasing $\varphi$, frames $c^1,\dots,c^P$ and $L_1,\dots,L_P$ such that each $L_p$ is a
profile of $(\Lambda_{\varphi(n)})$ in $c^p$ with $\nrm{L_p}>\eta$ and $\mathsf H(\varphi,c^p)$, the
frames are pairwise orthogonal, and with $\rho'_n=\Lambda_{\varphi(n)}-\sum_p((C_{c^p_n})^{-1})_*L_p$
we have $(C_{c^p_n})_*\rho'_n(G)\to0$ for all $p$ and $G\in\Fc$, and every profile of every
subsequence of $(\rho'_n)$ has norm at most $\eta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The case $P=0$ is immediate, as $M\ge\nrm{\Lambda_0}\ge0$. For $P\ge1$ let $\theta>0$. On a
subsequence, which keeps the profiles, for all $p\ne p'$ the relative centres $q_n$ of $(c^p,c^{p'})$
satisfy $q_n^{-1}\to y_{pp'}$ or $\dH k(1,q_n)\to\infty$, since closed balls are compact; put
$y_{pp'}=1$ in the second case, and $y_{pp}=1$. Choose $G_p$ with $\nrm{G_p}\le1$, vanishing beyond radius
$R_p$ about $1$, with $L_p(G_p)\ge\nrm{L_p}-\theta$; let $R=\sum_pR_p$. As the $m_{L_p}$ have no atoms,
some $\delta>0$ has $m_{L_p}(B(y_{pp'},\delta))<\theta/P$ for all $p,p'$. Let
$\tilde G_p=\vartheta_pG_p$ with $\vartheta_p(z)=\min(1,\max(0,2\operatorname{dist}(z,\{y_{pp'}\}_{p'})/\delta-1))$;
then $L_p(G_p)-L_p(\tilde G_p)\le\int\abs{G_p-\tilde G_p}\,dm_{L_p}\le\theta$, and $\tilde G_p(z)\ne0$
implies $\dH k(1,z)\le R$ and $\dH k(z,y_{pp'})>\delta/2$ for all $p'$. Fix $p\ne p'$; exchanging them
if necessary, $a_n\to\infty$, or $a_n$ is constant and $\dH k(1,q_n)\to\infty$. For $z$ as above,
$\dH k(1,\dil{2^{a_n}}(q_nz))=2^{a_n}\dH k(q_n^{-1},z)>R$ for all large $n$ uniformly in $z$: if
$q_n^{-1}\to y_{pp'}$, since $\dH k(q_n^{-1},z)>\delta/4$ eventually and $2^{-a_n}R\to0$; if
$\dH k(1,q_n)\to\infty$ and $2^{-a_n}\le K$, since $\dH k(q_n^{-1},z)\ge\dH k(1,q_n)-R>KR$ eventually.
Hence eventually at most one of the values $\tilde G_p(C_{c^p_n}y)$ is nonzero at each $y$, so
$\nrm{\sum_p\tilde G_p\circ C_{c^p_n}}\le1$ and $\Lambda_n$ of this field is at most $M$. It tends to
$\sum_pL_p(\tilde G_p)\ge\sum_p\nrm{L_p}-2P\theta$; let $\theta\to0$.

(2) The bound holds as $\nrm{\tau_*L}\le\nrm L$. Since $(C_{x,m})^{-1}=C_{x',-m}$ with
$x'=\dil{2^{-m}}(x)^{-1}$, \cref{lem:energies}(3) gives $T_j\rho_n=T_j\Lambda_n$.

(3) If $T_jL=0$ for all $j$ and $c,c'$ are orthogonal, then $(C_{c'_n})_*((C_{c_n})^{-1})_*L=\tau_{n*}L$,
$\tau_n(y)=\dil{2^{a_n}}(q_ny)$, tends weak-star to zero. Let $(\sigma,m_L)$ be a representation with
$\sigma$ strongly measurable. For $a_n\to-\infty$, $\tau_n(y)=p_n\dil{2^{a_n}}(y)$ with
$p_n=\dil{2^{a_n}}(q_n)$; every subsequence has a further subsequence on which $p_n$ converges to some
$p_0$ or $\dH k(1,p_n)\to\infty$, since closed balls are compact. The test fields $G\circ\tau_n$ then
converge pointwise to the constant $G(p_0)$ or to zero, and by dominated convergence
$L(G\circ\tau_n)$ tends to $\int\ip{\sigma}{G(p_0)}\,dm_L=0$ (\cref{lem:energies}(5)) or to $0$; as
this holds along a further subsequence of every subsequence, it holds along the sequence. For
$a_n\to\infty$, given $\varepsilon>0$ choose $R$ with $\nrm{G(z)}\le\varepsilon$ for
$\dH k(1,z)\ge R$, and, as $m_L$ is a finite measure without atoms (\cref{lem:energies}(5)) on a
proper space, $\delta>0$ with $m_L(\overline B(y,\delta))\le\varepsilon$ for every $y$. Once
$2^{-a_n}R<\delta$, $G\circ\tau_n$ is bounded by $\varepsilon$ off $\overline B(q_n^{-1},\delta)$ and by
$\nrm G$ on it, so $\abs{L(G\circ\tau_n)}\le\varepsilon\,m_L(\Hs k)+\varepsilon\nrm G$. For constant
$a_n$ and $\dH k(1,q_n)\to\infty$ the test fields tend to zero pointwise, and dominated convergence
concludes. If $c,c'$ are comparable and
$(C_{c_n})_*\rho_n\to0$ weak-star for a bounded $(\rho_n)$, every profile of $(\rho_n)$ in $c'$ vanishes,
since the tests $G\circ\dil{2^a}(q_n\,\cdot)$ converge in norm. Starting from $P=0$, let a subsequence of
$(\rho'_n)$ have a profile $L_0$ in $c^0$ with $\nrm{L_0}>\eta$. On a subsequence $c^0$ and each $c^p$
are comparable or orthogonal (bounded $a_n$ becomes constant, then $q_n$ converges or escapes), and
comparability would give $L_0=0$. By (2) and \cref{lem:energies}(4), $T_jL_0=0$, so $L_0$ is a profile
of $(\Lambda_{\varphi(n)})$ along the subsequence; after a further subsequence for $\mathsf H$ we append
$(c^0,L_0)$, and the new remainder still vanishes in every listed frame. By (1) and \cref{lem:energies}(4), (5), $P\eta\le M$ for every list so obtained, so the extraction
stops after at most $\lfloor M/\eta\rfloor$ steps.
\end{proof}

\begin{lemma}\label{lem:shell}
Let $k\ge1$. There are $C_1,C_2\ge0$ such that for every sequence $(\Lambda_n)$ in $\Fc^*$, every $M$
with $\nrm{\Lambda_n}\le M$ for all $n$, every $\alpha\ge0$ such that every profile of every subsequence
of $(\Lambda_n)$ has norm at most $\alpha$, and all $\varepsilon,\delta>0$, there is $N$ with
\[
 \abs{\Enp J(\Lambda_n)-\En J(\Lambda_n)}\le C_1M^2\alpha/\varepsilon+C_2M\varepsilon+\delta
 \qquad(n\ge N,\ J\subset\Z\text{ finite}).
\]
\end{lemma}

\begin{proof}
Let $C_E,C_S$ be as in \cref{lem:energies}(2). First, for $A,K\ge0$ and $\delta'>0$
there is $N$ with $\abs{\Lambda_n(G)}\le A\alpha+\delta'$ for $n\ge N$ whenever, for some $x$ and
$l\in\Z$, $\abs G\le A$, $G$ is $K2^{-l}$-Lipschitz and $G=0$ outside the ball of radius $4\cdot2^l$
about $x$. Otherwise some $n_i\to\infty$ and $G_i,x_i,l_i$ violate this. The fields
$G_i(x_i\dil{2^{l_i}}(\cdot))$ are bounded by $A$, $K$-Lipschitz and supported in the ball of
radius $4$ about $1$, so a subsequence converges uniformly to some $H_0$ with $\nrm{H_0}\le A$; as $\Fc$
is separable, a further subsequence of $(C_{x_i,l_i})_*\Lambda_{n_i}$ converges weak-star to a profile
$L$ with $\nrm L\le\alpha$, and $\Lambda_{n_i}(G_i)\to L(H_0)$, a contradiction.

Let $N_0$ be such that a set $A'$ inside a ball of radius $4r$ has measure at most
$N_0c$ whenever every ball of radius $r/16$ centred in $A'$ has measure at most $c$ (by compactness and
dilation). Put
$\delta'=\delta\varepsilon/(20(M^2+1))$ and take $N$ from the uniform bound with $A=C_E$ and
$K=(2+32M/\varepsilon)C_E+C_S$; this $N$ does not depend on $J$. Fix $n\ge N$, $J$ and a representation
$(\sigma,m)$ of $\Lambda_n$ with $\sigma$ strongly measurable and $m=m_{\Lambda_n}$, so $m(\Hs k)\le M$, and put
$f(x,y)=K_J(y,x;\sigma(y),\sigma(x))$, so that, inserting the representation twice in the identities for $\Lambda(\Psi)$ and $\Lambda(\Phi)$ in the proof of \cref{lem:energies}(2), $\Enp J-\En J=\int\!\!\int f(x,y)\,dm(y)\,dm(x)$ and
$\abs f\le C_E$. By the proof of \cref{lem:energies}(2), $\abs{K_J(x,y;e,e')}\le C_d\dH k(x,y)S_J\nrm e\nrm{e'}$ for a constant $C_d$, with $S_J=\sum_{j\in J}r_j^{-1}$. Let $t>0$, choose $a\in\Z$ with $2^{a+1}C_dS_JM^2\le t$ and $N'$ with
$r_j\le4\cdot2^{a+N'}$ for $j\in J$, and put $\rho_i=2^{a+i}$. With $\beta(s)=\min(1,\max(0,2-s))$ let
$w_i(x,y)=\beta(\dH k(x,y)/(2\rho_i))-\beta(\dH k(x,y)/\rho_i)$, supported in $\rho_i\le\dH k\le4\rho_i$,
and
\[
 \gamma_i(y)=\min\Bigl(1,\max\Bigl(0,\tfrac2\varepsilon\int\beta(16\dH k(y,u)/\rho_i)\,dm(u)-1\Bigr)\Bigr).
\]
Sums over $i$ run over $0\le i<N'$. As $w_i=\beta(\dH k/\rho_{i+1})-\beta(\dH k/\rho_i)$ telescopes
and $\beta$ is decreasing with values in $[0,1]$,
\[
 \sum_{i<N'}w_i=\beta(\dH k/\rho_{N'})-\beta(\dH k/\rho_0)\in[0,1].
\]
Since $w_i\gamma_i(y)+w_i\gamma_i(x)(1-\gamma_i(y))+(1-\gamma_i(x))w_i(1-\gamma_i(y))=w_i$, for fixed $x$
we have $\int f(x,y)\,dm(y)=\sum_{l=1}^4P_l(x)$ with
\begin{align*}
 P_1(x)&=\int\sum_iw_i(x,y)\gamma_i(y)f(x,y)\,dm(y),\\
 P_2(x)&=\int\sum_iw_i(x,y)\gamma_i(x)(1-\gamma_i(y))f(x,y)\,dm(y),\\
 P_3(x)&=\int\sum_i(1-\gamma_i(x))w_i(x,y)(1-\gamma_i(y))f(x,y)\,dm(y),\\
 P_4(x)&=\int\Bigl(1-\sum_iw_i(x,y)\Bigr)f(x,y)\,dm(y).
\end{align*}
In $P_4$ the factor is nonzero only
for $\dH k(x,y)>\rho_{N'}$, where $f=0$, or for $\dH k(x,y)<2\rho_0$, where $\abs f\le C_d2^{a+1}S_J$;
so $\abs{P_4}\le C_d2^{a+1}S_JM$.

Let $\Phi_{x,e}\in\Fc$ with $\ip{\Phi_{x,e}(y)}{e'}=K_J(y,x;e',e)$, and
$F_i=w_i(x,\cdot)\gamma_i\,\Phi_{x,\sigma(x)}$, so that $\int w_i\gamma_i(y)f\,dm(y)=\Lambda_n(F_i)$. By
\cref{lem:energies}(2), $\abs{F_i}\le C_E$, $F_i=0$ beyond radius $4\rho_i$ about $x$, and $F_i$ is
$K/\rho_i$-Lipschitz, since $w_i(x,\cdot)\gamma_i$ is $(2+32M/\varepsilon)/\rho_i$-Lipschitz and vanishes
within $\rho_i$ of $x$. If $F_i\ne0$, some $y$ with $\gamma_i(y)>0$ lies in the shell, so
$m(B(y,\rho_i/8))>\varepsilon/2$, and this ball is counted by
$v_i(u)=\beta(\dH k(x,u)/(8\rho_i))-\beta(4\dH k(x,u)/\rho_i)$. As $8\rho_i=\rho_{i+3}$ and
$\rho_i/4=\rho_{i-2}$, the sum telescopes with a gap of five indices:
\[
 \sum_{i<N'}v_i=\sum_{q=0}^{4}\bigl(\beta(\dH k(x,u)/\rho_{N'+q-2})-\beta(\dH k(x,u)/\rho_{q-2})\bigr)\le5.
\]
So
$\abs{\Lambda_n(F_i)}\le(C_E\alpha+\delta')\frac2\varepsilon\int v_i\,dm$, and for coefficients
$\abs{\kappa_i}\le1$, $\abs{\sum_i\kappa_i\Lambda_n(F_i)}\le10M(C_E\alpha+\delta')/\varepsilon$. This
bounds $P_1$ pointwise; exchanging $x$ and $y$ in the double integral of $P_2$, by the symmetry of $w_i$
and $f$, gives the same bound with $\kappa_i=1-\gamma_i(x)$.

For $P_3$ fix $x$, let $i_0$ be the largest $i<N'$ with $\gamma_i(x)<1$ (if none, $P_3=0$);
then $m(B(x,\rho_{i_0}/16))<\varepsilon$. The terms with $i+6\le i_0$ live in that ball, where the
weights sum to at most one, and cost at most $C_E\varepsilon$. For each of the at most six other $i$,
the set of $y$ with $\dH k(x,y)\le4\rho_i$ and $\gamma_i(y)<1$ has measure at most $N_0\varepsilon$,
since every ball of radius $\rho_i/16$ centred there has measure below $\varepsilon$. So
$\abs{P_3}\le(1+6N_0)C_E\varepsilon$. Integrating in $x$ and using $20M^2\delta'/\varepsilon\le\delta$,
\[
 \abs{\Enp J-\En J}\le20C_EM^2\alpha/\varepsilon+(1+6N_0)C_EM\varepsilon+\delta+t,
\]
for every $t>0$; so $C_1=20C_E$ and $C_2=(1+6N_0)C_E$ serve.
\end{proof}

\section{Polynomial insertion}\label{sec:insert}

This section proves the insertion principle used in the proof of \cref{prop:displacement}. A
bounded sequence in $\Fc^*$ whose layer energies vanish uniformly is shown to annihilate, in the
limit, the gradient of a test multiplied by a fixed polynomial in the gradients of finitely many
further tests, provided its profiles vanish in the frames that these tests list. The multiplier
varies with $n$.

Throughout $k>0$, and the notation of \cref{prop:evaluation}, \cref{lem:energies} and
\cref{prop:extraction} is used: tests $a\in\Tb$ with layers $a_i\in L_2(\Hs k)$, their gradients
$G_a\in\Fc$, the energies $\En J$ and $\Enp J$, frames $c=(x,m)$ with the maps $C_{x,m}$, and
profiles. From now on $(e_s)_{s<2k}$ is the orthonormal basis of $U$ chosen by the declaration
\texttt{horizontalBasis}, Mathlib's \texttt{stdOrthonormalBasis} of $U$, which need not be the standard
basis used in the proof of \cref{lem:energies}(2); it is fixed once, and every statement below refers
to this one basis.

\paragraph{Cells and listed frames.} Let $S_k$ be the compact set of products $gh^{-1}$ with
$\dH k(1,g)\le1/8$ and all $2k+1$ coordinates of $h$ in $[-2,2]$, let
$R_k=\sup\{\dH k(1,u):u\in S_k\}$ and $\rho_k=R_k+\sqrt{2k}+4$. A cell is an element
$q=(i,u,v,t)$ of $\Z\times\Z^k\times\Z^k\times\Z$, with centre
$c_q=\dil{r_i}\bigl(u,v,t-\tfrac12\sum_lu_lv_l\bigr)$ and, for $a\in\Tb$, energy
$e_a(q)=\int_{\dH k(z,c_q)\le\rho_kr_i}a_i(z)^2\,dz$. Fix an injection of the set of cells into
$\N$, and let $q_*$ be the cell of code $0$ if there is one and a fixed cell otherwise. For $\varepsilon>0$ and $\mu\in\N$ let $q_\mu(a,\varepsilon)$ be the cell whose
code is the $\mu$-th element, counted from $0$ in increasing order, of the set of codes of the cells
$q$ with $e_a(q)\ge\varepsilon$, if this set has more than $\mu$ elements, and $q_*$ otherwise. For a
sequence $b=(b_n)$ in $\Tb$ and $\nu,\mu\in\N$, the listed frames $\ell^b_{\nu,\mu}(n)$ are the frames
$(c_q,-i)$ with $q=(i,u,v,t)=q_\mu(b_n,1/(\nu+1))$.

\paragraph{Products.} For $p\in U$, $i\in\Z$ and $f\in L_2(\Hs k)$ put
$u^p_i[f](x)=\int f(z)\,r_i^{-(k+1)}(\partial_pb)(\dil{1/r_i}(z^{-1}x))\,dz$, so that
$\ip{G_a(x)}{p}=\sum_iu^p_i[a_i](x)$, and let $U^p_j[a]=\sum_{i\le j}u^p_i[a_i]$. For
$\zeta\in\Hs k$, $r>0$ and $w\in\R^{2k+1}$ let $\zeta\dil rw$ be the product of $\zeta$ with the
dilate of the point with coordinates $w$; the chart derivatives of a function $f$ at scale $r$ are
the derivatives of $w\mapsto f(\zeta\dil rw)$ at $\abs w_\infty\le1$.

\begin{lemma}\label{lem:product-synthesis}
Let $N\in\N$ and let $P$ be a real polynomial in the variables $X_{q,s}$ ($q<N$, $s<2k$). There is
$C\ge0$, depending only on $k$, $N$ and $P$ (the bump of \cref{sec:tests} being fixed), such that for all
$b_0,\dots,b_{N-1},a\in\Tb$, every finite $J\subset\Z$ containing the supports of all $b_q$ and of
$a$, every $G\in\Fc$ with $G(x)=P((\ip{G_{b_q}(x)}{e_s})_{q,s})\,G_a(x)$ for all $x\in\Hs k$, and
every $L\in\Fc^*$,
\begin{equation}\label{eq:prod-bound}
 \abs{L(G)}\le C\,\Enp J(L)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
(i) Partial sums. There are constants $M_m$, depending only on $k$, $p$ and $m$ (the bump being
fixed), such that for $0<r\le r_i$ the $m$-th chart derivative of $u^p_i[f]$ at scale $r$ is at most
$(r/r_i)^mM_m\nrm f$: in the kernel the variable becomes a fixed translate of
$\dil{r/r_i}w$, each derivative produces a factor $r/r_i$, and the translations that meet the
support of $\partial_pb$ stay in a compact set, so one differentiates under the integral and applies
Cauchy--Schwarz. For $m\ge1$, $\nrm{a_i}\le1$ and $j\le j'$, the bound
$\sum_{i\le j}r_{j'}/r_i\le4$ gives chart derivatives of $U^p_j[a]$ at scale $r_{j'}$ at most
$4M_m$. For order zero, $\int u^p_i[f]^2\le C_{\rm s}r_i^{2k+2}\nrm f^2$ by local Cauchy--Schwarz and
Fubini. For $x$ in the ball $B(\zeta,r_j)$, of volume $r_j^{2k+2}V_1$, the first derivative bound
gives $\abs{U^p_j[a](\zeta)}\le\abs{U^p_j[a](x)}+C_{\rm d}$, while
$U^p_j[a]=\ip{G_a}{p}-\sum_{i>j}u^p_i[a_i]$ with $\abs{G_a}\le1$ for $a\in\Tb$. Averaging over the
ball, Cauchy--Schwarz and $\sum_{i>j}r_i^{k+1}\le r_j^{k+1}$ give
$\abs{U^p_j[a]}\le\abs p+C_{\rm d}+(C_{\rm s}/V_1)^{1/2}$ everywhere. Hence, for $a\in\Tb$ and $j\le j'$, the
chart derivatives of $U^p_j[a]$ at scale $r_{j'}$ through any fixed order are bounded by a constant
$D\ge1$ that depends only on $k$, $p$ and the order.

(ii) One product. Recall from \cref{lem:energies} that
$D'_j(x)e=w'_j(x;\cdot)\,D_0(1)e$ with
$w'_j(x;z,w)=r_j^{-(k+1)}M_b^{-1/2}b'(\dil{1/r_j}(z^{-1}x),w)$ on $\Hs k\times[-1,1]^{2k+1}$,
carrying the product of Haar and Lebesgue measure. Let $g_1,\dots,g_m$ be smooth in
coordinates and suppose that all their chart derivatives at scale $r_j$, including order zero,
through order $2(2k+1)$ are bounded by $B\ge0$. Put $T=u^p_j[f]\prod_tg_t$ and
\[
 \rho(z,w)=\partial_{w_1}^2\cdots\partial_{w_{2k+1}}^2\bigl[b(w)\,T(z\dil{r_j}w)\bigr],
\]
with $b(w)$ the bump read in coordinates; the derivatives are composed. The functions supplied by
(i) satisfy these smoothness assumptions. For smooth compactly supported $\varphi$ on $\R$, two
integrations by parts give $\int(y-t)_+\varphi''(t)\,dt=\varphi(y)$; applied in each coordinate,
$\int\prod_i(y_i-w_i)_+\,\partial_{w_1}^2\cdots\partial_{w_{2k+1}}^2\varphi(w)\,dw=\varphi(y)$ for smooth
compactly supported $\varphi$ on $\R^{2k+1}$. Where $b(y)\ne0$ and $\rho(z,w)\ne0$ we have
$\abs y_\infty<b_*$ and $\abs w_\infty\le b_*$, so the ramps $\min(2,(y_i-w_i)_+)$ of $b'$ equal
the positive parts, and $\rho$ vanishes for $\abs w_\infty>b_*$. With $y$ the coordinates of
$\dil{1/r_j}(z^{-1}x)$, so that $z\dil{r_j}y=x$, this gives
$b(y)\int_{[-1,1]^{2k+1}}\prod_i\min(2,(y_i-w_i)_+)\rho(z,w)\,dw=b(y)^2T(x)$, and integration in
$z$ with $\int b(\dil{1/r}(z^{-1}x))^2\,dz=r^{2k+2}\nrm b_2^2$ gives
\begin{equation}\label{eq:prod-ramp}
 \int w'_j(x;z,w)\,\rho(z,w)\,dz\,dw=r_j^{k+1}\nrm b_2^2M_b^{-1/2}\,T(x).
\end{equation}
Let $B_{\rm G}=D_0(1)^*D_0(1)$, invertible since
$\ip{B_{\rm G}e}{e}=\nrm{\partial_eb}_2^2>0$ for $e\ne0$ (as $t\mapsto b(\widehat{te})$ is not
constant), and $\Phi=D_0(1)B_{\rm G}^{-1}$,
so that $D_0(1)^*\Phi v=v$. For $v\in U$ the coefficient
$\alpha=\kappa\rho\,\Phi v$, $\kappa=r_j^{-(k+1)}M_b^{1/2}\nrm b_2^{-2}$, synthesises
$D'_j(x)^*\alpha=\int w'_j(x;z,w)\kappa\rho(z,w)\,v\,dz\,dw=T(x)v$ by \eqref{eq:prod-ramp}. The product
rule, with the bounds $B$ for the $g_t$, fixed bounds for the cutoff, and the bound
$M'r_j^{-(k+1)}\int\one_{S_k}(\dil{1/r_j}(u^{-1}z))\abs{f(u)}\,du$ for the chart derivatives of
$u^p_j[f]$ at scale $r_j$ at the base point $z$, gives
$\abs{\rho(z,w)}\le K_1B^mr_j^{-(k+1)}\int\one_{S_k}(\dil{1/r_j}(u^{-1}z))\abs{f(u)}\,du$.
Cauchy--Schwarz and Fubini bound the integral over $z$ of the square of the last integral by
$(r_j^{2k+2}\abs{S_k})^2\nrm f^2$. Hence $\nrm\alpha\le K_2B^m\nrm f\abs v$ with
$K_2=\nrm\Phi M_b^{1/2}\nrm b_2^{-2}K_1\abs{S_k}2^{(2k+1)/2}$, independent of $j$.

(iii) Telescoping. Let $p_0,\dots,p_m\in U$ and $b_0,\dots,b_m\in\Tb$ with supports in
$J$, and write $U_t(j)=U^{p_t}_j[b_t]$, so that $U_s(j)-U_s(j-1)=u^{p_s}_j[(b_s)_j]$. For $j\in J$,
\[
 \prod_tU_t(j)-\prod_tU_t(j-1)=\sum_su^{p_s}_j[(b_s)_j]\prod_{t<s}U_t(j-1)\prod_{t>s}U_t(j),
\]
and the sum of the left side over $j\in J$ telescopes to
$\prod_t\ip{G_{b_t}}{p_t}$. By (i) the factors other than the single layer satisfy the hypothesis
of (ii) with $B=1+\sum_tD_t$, so (ii) gives $\alpha_j$ with
$\sum_{j\in J}D'_j(x)^*\alpha_j=\prod_t\ip{G_{b_t}(x)}{p_t}\,v$ and
$\nrm{\alpha_j}\le C\abs v\sum_t\nrm{(b_t)_j}$. If $G$ is this product field, then
$L(G)=\sum_{j\in J}\ip{T'_jL}{\alpha_j}$, and Cauchy--Schwarz with
$\sum_{j\in J}(\sum_t\nrm{(b_t)_j})^2\le(m+1)\sum_t\nrm{b_t}^2\le(m+1)^2$ gives
$\abs{L(G)}\le C(m+1)\abs v\,\Enp J(L)^{1/2}$.

(iv) Writing $G_a=\sum_s\ip{G_a}{e_s}e_s$ and expanding $P$ into monomials exhibits $G$ as a
finite sum of the fields of (iii), which proves \eqref{eq:prod-bound}.
\end{proof}

\begin{lemma}\label{lem:profile-flatness}
Let $b_n\in\Tb$ $(n\in\N)$ and let $c_n=(x_n,m_n)$ be frames such that, for all $\nu,\mu\in\N$ and every
strictly increasing $\psi$, the frames $c\circ\psi$ and $\ell^b_{\nu,\mu}\circ\psi$ are not comparable in
the sense of \cref{prop:extraction}. Then there are a strictly increasing $\psi$ and $\kappa\in U$
with
\begin{equation}\label{eq:flat-limit}
 \int_{\overline B(1,R)}\bigl\lvert G_{b_{\psi(n)}}(C_{c_{\psi(n)}}^{-1}y)-\kappa\bigr\rvert\,dy\to0
 \qquad\text{for every }R>0.
\end{equation}
\end{lemma}

\begin{proof}
The cells of one layer overlap at most $N_k=(3\rho_k+1)^{2k+2}$ times, so the energies of all cells
of $a\in\Tb$ sum to at most $N_k$, and a cell with $e_a(q)\ge\varepsilon$ is $q_\mu(a,\varepsilon)$
for some $\mu$ with $\mu\varepsilon<N_k$. Hence, for fixed $J\in\N$, $R$ and $\varepsilon>0$, eventually
every cell $q=(i,\dots)$ with $\abs{i+m_n}\le J$ and $\dH k(c_q,x_n)\le R2^{m_n}$ has
$e_{b_n}(q)<\varepsilon$: otherwise, for $1/(\nu+1)\le\varepsilon$, one position $\mu$ recurs along a
subsequence, the scale gap is constant along a further one, and the bounded relative centres
converge, which is comparability. For every $\zeta$ and layer $i$ there is a cell of layer $i$
centred within $(\sqrt{2k}+4)r_i$ of $\zeta$ whose ball covers the translate-dilate of $S_k$ on which
the kernel of $u^p_i$ at $\zeta$ lives, so that $u^p_i[f](\zeta)^2\le C\,e_a(q)$ for $f=a_i$. For
$\abs{i+m_n}\le J$ one has $r_i\le2^J2^{m_n}$, so for $\dH k(x_n,\zeta)\le R2^{m_n}$ this cell has
$\dH k(c_q,x_n)\le(R+(\sqrt{2k}+4)2^J)2^{m_n}$. Applying the preceding assertion with the radius
$R+(\sqrt{2k}+4)2^J$, the middle components $u^p_i[(b_n)_i]$, $\abs{i+m_n}\le J$, are eventually at
most $\delta$ in absolute value on $\overline B(x_n,R2^{m_n})$. Choose $J$ with $R2^{-J-1}\le1$. For
$x=C_{c_n}^{-1}y$ with $y\in\overline B(1,R)$, split
$\ip{G_{b_n}(x)}{p}-U^p_{-m_n-1}[b_n](x_n)$ at the indices $-m_n-J-1$ and $-m_n+J$. The coarse
difference is at most $C_oR2^{-J}$ by the first chart derivative bound of step (i) of the proof of
\cref{lem:product-synthesis} at ratio $R2^{m_n}/r_{-m_n-J-1}$; the middle layers contribute at most
$2(2J+1)\delta$; the fine tail has integral over $\overline B(1,R)$ at most $C_fR^{k+1}2^{-J}$ by the
square estimate of step (i) and the change of variables. Choosing $J$ large and then $\delta$ small
shows that the integral tends to zero. The vectors with coordinates $U^{e_s}_{-m_n-1}[b_n](x_n)$ are
bounded by step (i), and a convergent subsequence gives $\kappa$.
\end{proof}

\begin{proposition}\label{prop:insertion}
Let $M\in\R$ and let $\Lambda_n\in\Fc^*$ satisfy $\nrm{\Lambda_n}\le M$ for every $n$ and let the energies of $(\Lambda_n)$ vanish uniformly
(\cref{lem:energies}(4)). Let $N\in\N$, let $b_{q,n}\in\Tb$ for $q<N$ and $n\in\N$, let
$a_n\in\Tb$, let $P$ be a real polynomial in the variables $X_{q,s}$ ($q<N$, $s<2k$), and let
$H_n\in\Fc$ satisfy
\[
 H_n(x)=P\bigl((\ip{G_{b_{q,n}}(x)}{e_s})_{q,s}\bigr)\,G_{a_n}(x)\qquad(x\in\Hs k).
\]
Suppose that $\Lambda_n(G\circ C_{\ell^{b_q}_{\nu,\mu}(n)})\to0$ for all $q<N$, all $\nu,\mu\in\N$ and
all $G\in\Fc$. Then $\Lambda_n(H_n)\to0$.
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Profile frames.} Let $\varphi$ be strictly increasing and let $L\ne0$ be a profile of
$(\Lambda_{\varphi(n)})$ in frames $c_n$. No subsequence of $c$ is comparable to the same
subsequence of a listed frame $\ell^{b_q\circ\varphi}_{\nu,\mu}$, since comparability is symmetric
and, for comparable frames, the tests $G\circ\dil{2^{a}}(q_n\,\cdot)$ converge in norm, so a profile
in frames comparable to frames in which the transported functionals tend to zero vanishes. Applying
\cref{lem:profile-flatness} to each $q<N$ in turn gives one subsequence $\psi$ and vectors $\kappa_q$. Let $\lambda=P((\ip{\kappa_q}{e_s})_{q,s})$
and $Y_n=(H_{\varphi\psi(n)}-\lambda G_{a_{\varphi\psi(n)}})\circ C_{c_{\psi(n)}}^{-1}$. All
coordinates $\ip{G_b}{e_s}$ lie in $[-1,1]$, so on the cube $[-A,A]^{N\times2k}$, $A=1+\sum_q\abs{\kappa_q}$,
which contains these coordinates and those of the $\kappa_q$, the polynomial $P$ is bounded by some $C_L$ and $C_L$-Lipschitz for the $\ell_1$ distance. Hence
$\abs{Y_n}\le C_L+\abs\lambda$ and
$\abs{Y_n(y)}\le C_L\sum_{q,s}\abs{G_{b_{q,\varphi\psi(n)}}(C_{c_{\psi(n)}}^{-1}y)-\kappa_q}$,
whose integral over $\overline B(1,R)$ tends to zero by \eqref{eq:flat-limit}. By \cref{lem:product-synthesis} for
$P-\lambda$ and the index shift of $\Enp J$ under $C_{x,m}$ in \cref{lem:energies},
$\abs{L'(Y_n)}\le C'E^{1/2}$ whenever $\Enp J(L')\le E$ for all $J$.

All $T_jL$ vanish by \cref{lem:energies}, also after transport by $C_{c_n}^{-1}$, so $L$ annihilates
$G_a\circ C_{c_n}^{-1}$ and $L(H_{\varphi\psi(n)}\circ C_{c_{\psi(n)}}^{-1})=L(Y_n)$; moreover
$\Enp J(L)\le C_P\nrm L^2$ for all $J$ by \cref{lem:energies}(4). As $L$ may be singular, it is
replaced by averages over small left translations: for $\varepsilon>0$ put
$L_\varepsilon(G)=\abs{B(1,\varepsilon)}^{-1}\int_{B(1,\varepsilon)}L(G(g\,\cdot))\,dg$. Given
$\eta>0$: since $\Enp J(L)\le C_P\nrm L^2$ for every finite $J$, the series $\sum_{j\in\Z}\nrm{T'_jL}^2$ of
nonnegative terms converges, so there is a finite set $J_0$ of layers outside which
$\sum_j\nrm{T'_jL}^2<\eta/8$. By
\cref{lem:energies}(3) with $m=0$, left translates $L^g=L(\,\cdot\,(g\,\cdot))$ of $L$ have
$\nrm{T'_jL^g}=\nrm{T'_jL}$, hence $\nrm{T'_jL-T'_jL^g}^2=2L(S-S(g\,\cdot))$ with
$S=S'_jT'_jL\in\Fc$, which tends to $0$ as $g\to1$ by dominated convergence in the representation
of \cref{lem:lifts}; so for small $\varepsilon$ we get $\nrm{T'_j(L-L_\varepsilon)}^2\le
\eta/(2(\abs{J_0}+1))$ for $j\in J_0$ and $\nrm{T'_j(L-L_\varepsilon)}\le2\nrm{T'_jL}$ for all $j$,
whence $\Enp J(L-L_\varepsilon)\le\eta$ for all $J$. With the variation measure $m$ and the
representation of \cref{lem:lifts},
$\abs{L_\varepsilon(Y)}\le\abs{B(1,\varepsilon)}^{-1}\bigl(m(\Hs k)\int_{B(1,\varepsilon+R)}\abs Y
+\abs{B(1,\varepsilon)}\sup\abs Y\,m(\Hs k\setminus B(1,R))\bigr)$, so $L_\varepsilon(Y_n)\to0$,
and $\abs{L(Y_n)-L_\varepsilon(Y_n)}\le C'\eta^{1/2}$. Thus
$L(H_{\varphi\psi(n)}\circ C_{c_{\psi(n)}}^{-1})\to0$.

\paragraph{Conclusion.} Suppose $\abs{\Lambda_n(H_n)}\ge\theta>0$ along a subsequence. We first restrict
$(\Lambda_n)$, $(a_n)$, $(b_{q,n})$ and $(H_n)$ to that subsequence; the hypotheses persist, the
listed frames being defined for each $n$ separately. With $C$
from \cref{lem:product-synthesis}, $C_1,C_2$ from \cref{lem:shell} and $K=4C_1M^2+2C_2M$, put
$t=\min(\theta/4,(\theta/(2C+2))^2)$, $\varepsilon=\min(1,t/(2(K+1)))$ and $\delta=t/4$. Apply
\cref{prop:extraction}(3) with $\eta=\varepsilon^2$, taking for
$\mathsf H(\varphi',c)$ the property that there are $\lambda\in\R$, $C'\ge0$ and uniformly bounded
$Y_n\in\Fc$ with $H_{\varphi'(n)}=Y_n\circ C_{c_n}+\lambda G_{a_{\varphi'(n)}}$,
$\int_{\overline B(1,R)}\abs{Y_n}\to0$ for every $R$ and $\abs{L'(Y_n)}\le C'E^{1/2}$ whenever
$\Enp J(L')\le E$ for all $J$. It passes to subsequences, the preceding paragraph supplies it, and
the argument there shows, from it alone, that $L(H_{\varphi'(n)}\circ C_{c_n}^{-1})\to0$ for every
profile $L$ of $(\Lambda_{\varphi'(n)})$ in $c$. This gives a strictly increasing $\varphi$,
profiles $L_1,\dots,L_P$ of $(\Lambda_{\varphi(n)})$ in frames $c_{p,n}$ and the remainder
$\varrho_n=\Lambda_{\varphi(n)}-\sum_pL_p(\,\cdot\circ C_{c_{p,n}}^{-1})$ with
$\nrm{\varrho_n}\le2M$ and vanishing energies by \cref{prop:extraction}(1), (2) and
\cref{lem:energies}(4), (5), and every profile of every subsequence of $(\varrho_n)$ of norm at most
$\varepsilon^2$.
\Cref{lem:shell} with $2M$, $\alpha=\varepsilon^2$ and $\delta$, together with
$\En J(\varrho_n)\le\delta$, gives, from an index that does not depend on $J$,
$\Enp J(\varrho_n)\le4C_1M^2\varepsilon+2C_2M\varepsilon+2\delta\le t$ for all $J$, hence
$\abs{\varrho_n(H_{\varphi(n)})}\le C\sqrt t<\theta/2$ for those $n$ by \eqref{eq:prod-bound}. The
profile terms $L_p(H_{\varphi(n)}\circ C_{c_{p,n}}^{-1})$ tend to zero by $\mathsf H(\varphi,c_p)$, so their sum is
eventually below $\delta<\theta/2$; as $\Lambda_{\varphi(n)}(H_{\varphi(n)})=\varrho_n(H_{\varphi(n)})+\sum_pL_p(H_{\varphi(n)}\circ C_{c_{p,n}}^{-1})$,
this contradicts $\abs{\Lambda_{\varphi(n)}(H_{\varphi(n)})}\ge\theta$.
\end{proof}

\section{The joint limit and strict separation}\label{sec:rank}

This section completes the proof of \cref{prop:displacement} and deduces \cref{thm:strict}.
Throughout, $k\ge1$, $I$ is a set of $2l$ indices labelling the horizontal coordinates of $\Hs l$,
$U=\ell_2^{2k}$ with the orthonormal basis $(e_s)_{s<2k}$ of \cref{sec:insert}, and
$K_0=[-1,1]^{\N\times\{0,\dots,2k-1\}}$ with the product topology; $U^I$, $\Hil^I$ and
$\ell_2(\N)^I$ carry the Euclidean norm over $I$. For tests $(a_q)_{q\in\N}$ in $\Tb$ the
\emph{gradient table} is $\tau(x)=(\ip{G_{a_q}(x)}{e_s})_{q,s}\in K_0$; it is continuous and tends
to $0$ at infinity. Let $\mathcal A$ be the set of functions on $K_0$ given by polynomials with
rational coefficients in finitely many coordinates. A lift is an element $(h,\Lambda)$ of
$\Hil\times\Fc^*$ as in \cref{lem:lifts}. A function $s$ on $\Hs l$ is
\emph{$(K,r)$-concentrated at $g_0$} if $\abs{s(g)}\le Kr^{-(2l+2)}\one_{\overline B(g_0,r)}(g)$ for all
$g$.

\begin{lemma}\label{lem:hilbert-diff}
Let $l\ge1$, let $E$ be a real Hilbert space, let $M',R\in\R$, $B=\overline B(1,R)$, and let
$H_n\colon\Hs l\to E$ $(n\in\N)$ be strongly measurable with $\nrm{H_n(g)}\le M'$ for all $n,g$. There
is a strictly increasing $\nu\colon\N\to\N$ such that almost every $g_0$ with $\dH l(1,g_0)<R$ has the
following property: for all $K\in\R$ and $\varepsilon>0$ there is $\delta>0$ such that for $0<r<\delta$
and every $\phi\in C_0(\Hs l)$ with $\int\phi=0$ that is $(K,r)$-concentrated at $g_0$, eventually in
$n$ we have $\nrm{\int_B\phi H_{\nu(n)}}<\varepsilon$.
\end{lemma}

\begin{proof}
The functionals
$\Phi\mapsto\iint_{B\times B}\Phi(g,h)\ip{H_n(g)}{H_n(h)}\,dg\,dh$ on $C_0(\Hs l\times\Hs l)$ are
bounded by $M'^2\operatorname{vol}(B)^2$; as this space is separable, a subsequence converges weak-star
to $\Gamma$. On products $\phi\otimes\psi$ the limit is symmetric, $\Gamma(\phi\otimes\phi)\ge0$,
$\abs{\Gamma(\phi\otimes\psi)}\le M_1^2\nrm\phi_{L_1(B)}\nrm\psi_{L_1(B)}$ with $M_1=\max(M',1)$, and
$\nrm{\int_B\phi H_{\nu(n)}}^2\to\Gamma(\phi\otimes\phi)$. Dividing out the null space of
$\Gamma$ and completing gives a Hilbert space $\mathcal G$ and a linear map $\phi\mapsto[\phi]$ with
$\nrm{[\phi]}^2=\Gamma(\phi\otimes\phi)$, so $\abs{\ip w{[\phi]}}\le M_1\nrm w\nrm\phi_{L_1(B)}$ for
$w\in\mathcal G$. As $\mathcal G$ is the completion of a quotient of the separable space $C_0(\Hs l)$,
it has a countable orthonormal basis $(w_\beta)$. By $L_1$--$L_\infty$ duality on $B$ each
$\phi\mapsto\ip{w_\beta}{[\phi]}$ has a strongly measurable density $\psi_\beta$ with
$\abs{\psi_\beta}\le M_1$, that is $\ip{w_\beta}{[\phi]}=\int_B\psi_\beta\phi$. For finitely supported
rational coefficients $c$ the same duality, applied to $w=\sum c_\beta w_\beta$, gives
$\abs{\sum c_\beta\psi_\beta}\le M_1\abs c_2$ almost everywhere; these are countably many
conditions, so off one null set they hold for all such $c$, and by density of the rational
coefficients in each finite set of indices $\sum_{\beta\in F}\psi_\beta^2\le M_1^2$ for every finite
$F$. Hence $\psi=\sum_\beta\psi_\beta w_\beta$ is strongly measurable with $\nrm\psi\le M_1$, and its
coordinate integrals identify $\int_B\phi\psi$ with $[\phi]$. By the Lebesgue differentiation theorem
for the doubling Haar measure, which Mathlib proves for locally integrable functions with values in a
Banach space, almost every $g_0$ has $\operatorname{av}_{\overline B(g_0,r)}\nrm{\psi-\psi(g_0)}\to0$
as $r\to0$. For such $g_0$ in the open ball and $r<R-\dH l(1,g_0)$, since $\int\phi=0$ and
$\operatorname{vol}\overline B(g_0,r)=r^{2l+2}V$ with $V=\operatorname{vol}\overline B(1,1)$,
\begin{equation}\label{eq:hd-lebesgue}
\nrm{[\phi]}=\Bigl\lVert\int\phi\,(\psi-\psi(g_0))\Bigr\rVert
\le\max(K,0)\,V\operatorname{av}_{\overline B(g_0,r)}\nrm{\psi-\psi(g_0)} .
\end{equation}
For small $r$ this is below $\varepsilon$, hence $\Gamma(\phi\otimes\phi)<\varepsilon^2$ and
$\nrm{\int_B\phi H_{\nu(n)}}<\varepsilon$ eventually.
\end{proof}

\begin{lemma}\label{lem:joint-limit}
Let $l\ge1$ and $M\ge0$. For $n\in\N$ and $i\in I$ let $y_{ni}=(h_{ni},\Lambda_{ni})\colon\Hs l\to
\Hil\times\Fc^*$ be strongly measurable with $\nrm{y_{ni}(g)}\le M$. Let $a_{nq}\in\Tb$
$(n,q\in\N)$, let $\tau_n$ be the gradient table of $(a_{nq})_q$, let $T_{\pi n}$ $(\pi,n\in\N)$ be
homeomorphisms of $\Hs k$, let $\vartheta_\pi\in\Fc$ with $\nrm{\vartheta_\pi}\le1$, and let
$\mathcal Q\subseteq\R^I$ be countable. For $F\in C_0(\Hs l\times K_0;U^I)$ put
\[
\Xi_n(F)=\int_{\overline B(1,4)}\sum_{i\in I}\Lambda_{ni}(g)\bigl[x\mapsto
F_i(g,\tau_n(x))-F_i(g,0)\bigr]\,dg .
\]
There are a strictly increasing $\nu\colon\N\to\N$, a continuous linear functional $\Xi$ on
$C_0(\Hs l\times K_0;U^I)$ and $g_0\in\Hs l$ with $\dH l(1,g_0)<1$ such that the following hold.
\begin{enumerate}[label=(\alph*)]
\item For all $K\in\R$ and $\varepsilon>0$ there is $\delta>0$ such that for $0<r<\delta$ and every
$\phi\in C_0(\Hs l)$ with $\int\phi=0$ that is $(K,r)$-concentrated at $g_0$, eventually in $n$
\[
\Bigl\lVert\int_{\overline B(1,4)}\phi(g)\bigl(h_{\nu(n)i}(g)\bigr)_i\,dg\Bigr\rVert<\varepsilon,
\qquad
\Bigl\lVert\int_{\overline B(1,4)}\phi(g)\bigl(2^{-\pi}\Lambda_{\nu(n)i}(g)(\vartheta_\pi\circ
T_{\pi\nu(n)})\bigr)_{i,\pi}\,dg\Bigr\rVert<\varepsilon .
\]
\item $\Xi_{\nu(n)}(F)\to\Xi(F)$ for every $F$.
\item Let $m$ be the variation measure of $\Xi$ and $m_1$ its image under the first projection.
Then $m_1$ is absolutely continuous with respect to Haar measure.
\item Let $\Theta\colon\Hs l\times K_0\to U^I$ be the strongly measurable map with $\nrm\Theta\le1$ and
$\Xi(F)=\int\ip{\Theta}{F}\,dm$ that the representation theorem behind \cref{lem:lifts} chooses for
$\Xi$, let $(\kappa_g)$ be the conditional kernel of $m$ with respect to $m_1$, a probability kernel
defined at every $g$ with $m=\int\kappa_g\,dm_1(g)$, and let $\frac{dm_1}{dg}$ be the finite part of
the Radon--Nikodym derivative of $m_1$ with respect to Haar measure, an infinite value (which occurs
only on a null set) being replaced by $0$. Put $\mu_g=\frac{dm_1}{dg}(g)\,\kappa_g$, a finite measure,
$M_g(y)\xi=\sum_i\xi_i\Theta_i(g,y)$ and
\[
N_{\xi,\chi}(g)=\int_{K_0}\abs{\chi(y)}\,\abs{M_g(y)\xi}\,d\mu_g(y).
\]
For $\xi\in\mathcal Q$, $\chi\in\mathcal A$, $K\in\R$ and $\varepsilon>0$ there is $\delta>0$ with
$\abs{\int sN_{\xi,\chi}-N_{\xi,\chi}(g_0)\int s}\le\varepsilon$ for $0<r<\delta$ and every
continuous $s$ that is $(K,r)$-concentrated at $g_0$.
\item For $s\in C_0(\Hs l)$, $\xi\in\R^I$, continuous functions $\chi\colon K_0\to\R$ and
$\Psi\colon K_0\to U$, and $D\ge0$ with $\abs{\Psi(y)}\le D\abs{\chi(y)}$ for all $y$,
$\abs{\Xi\bigl((g,y)\mapsto s(g)(\xi_i\Psi(y))_i\bigr)}\le D\int\abs s\,N_{\xi,\chi}$.
\end{enumerate}
\end{lemma}

\begin{proof}\leavevmode
\paragraph{The two Hilbert conclusions.} Apply \cref{lem:hilbert-diff} with $R=4$ and $E=\Hil^I$ to $H_n=(h_{ni})_i$, of norm at most
$2lM$, which gives $\nu_1$, and then, with $R=4$ and $E=\ell_2(\N)^I$, along $\nu_1$ to
$H_n=(\sum_\pi2^{-\pi}\Lambda_{ni}(\vartheta_\pi\circ T_{\pi n})\,\mathbf e_\pi)_i$, which gives $\nu_2$, where
$\mathbf e_\pi$ is the unit sequence in $\ell_2(\N)$. Each coordinate is bounded by $2^{-\pi}M$, so
$\nrm{H_n}\le 4lM$. This gives (a) at
almost every $g_0\in B(1,4)$ along $\nu_1\circ\nu_2$.

\paragraph{The joint limit.} For fixed $g$ the field $x\mapsto F_i(g,\tau_n(x))-F_i(g,0)$ lies in
$\Fc$ and has norm at most $2\sup_y\nrm{F(g,y)}$, and it depends continuously on $g$ by compactness
of $K_0$. Hence $\Xi_n$ is a bounded functional with
$\nrm{\Xi_n}\le 2l\cdot2M\operatorname{vol}\overline B(1,4)$, and
$\Xi_n(F)\le 4lM\int\varphi$ whenever $\nrm{F(g,y)}\le\varphi(g)$ with $\varphi$ integrable. As
$C_0(\Hs l\times K_0;U^I)$ is separable, a further subsequence $\nu_3$ gives (b), and the last bound
passes to $\Xi$. For compact $F_0\subseteq\Hs l$ of measure zero and $\eta>0$, a continuous cutoff
equal to $1$ on $F_0$, with values in $[0,1]$ and supported in the closed $\eta$-neighbourhood
$F_0^\eta$, bounds $m(F_0\times K_0)\le4lM\operatorname{vol}F_0^\eta$ through the definition of the
variation; letting $\eta\to0$ and using inner regularity gives (c).

\paragraph{Densities.} The representation theorem behind \cref{lem:lifts}, applied to $\Xi$ on the
locally compact space $\Hs l\times K_0$ with the finite-dimensional value space $U^I$, gives
$\Theta$, and the finite measure $m$ on the product of $\Hs l$ with the compact metrisable space
$K_0$ disintegrates over $m_1$ through its conditional kernel. For (e),
$\ip{\Theta(g,y)}{(s(g)\xi_i\Psi(y))_i}=s(g)\ip{M_g(y)\xi}{\Psi(y)}$ has modulus at most
$D\abs{s(g)}\abs{\chi(y)}\abs{M_g(y)\xi}$; integrate against $m=\int\kappa_g\,dm_1$ and use (c) to
write $dm_1=\frac{dm_1}{dg}\,dg$ with the finite density of (d). For fixed $(\xi,\chi)$, almost every $g_0$ is a Lebesgue point of
$N_{\xi,\chi}$, and then $\abs{\int sN_{\xi,\chi}-N_{\xi,\chi}(g_0)\int s}\le\max(K,0)\,V\operatorname{av}_{\overline
B(g_0,r)}\abs{N_{\xi,\chi}-N_{\xi,\chi}(g_0)}$ as in \eqref{eq:hd-lebesgue}. The set
$\mathcal Q\times\mathcal A$ is countable, so (d) holds at almost every $g_0$.

\paragraph{One point.} The open ball $B(1,1)$ has positive measure, so it contains a point $g_0$
at which (a) and (d) hold; (a) applies there since $B(1,1)\subseteq B(1,4)$. Take
$\nu=\nu_1\circ\nu_2\circ\nu_3$.
\end{proof}

The directions are selected at $g_0$ by a statement about one finite measure, which we state in
the generality in which it is proved. On $\R^\iota$ we use the supremum norm, and for
$W\colon\mathcal K\to V^\iota$ we write $Wv=\sum_i v_iW_i$.

\begin{lemma}\label{lem:selection}
Let $\iota$ be a finite nonempty set, $V$ a finite-dimensional real normed space with
$\dim V<\abs\iota$, $\mathcal K$ a compact normal space with its Borel $\sigma$-algebra, $\mu$ a
finite weakly regular Borel measure on $\mathcal K$, and $W\colon\mathcal K\to V^\iota$ with
measurable columns $W_i$ and $\nrm{W_i(y)}\le1$. Let $\mathcal D\subseteq\R^\iota$ be dense, let
$\mathcal A_0$ be a dense additive subgroup of $C(\mathcal K)$ containing $1$, and let
$\varepsilon>0$. There are $P\in\N$, $v_p\in\R^\iota$ and $\chi_p\in\mathcal A_0$ $(p\in\N)$ with
$P\ge1$ if $\mathcal K\ne\emptyset$, $v_p\in\mathcal D$ and $\frac12\le\nrm{v_p}\le2$ for $p<P$,
and
\[
\sum_{p<P}\chi_p=1,\qquad\sum_{p<P}\int\abs{\chi_p}\,\nrm{Wv_p}\,d\mu<\varepsilon,\qquad
\sum_{p<P}\int\abs{\chi_p}\,d\mu\le\mu(\mathcal K)+1 .
\]
\end{lemma}

\begin{proof}
Put $c=\abs\iota$, $m=\mu(\mathcal K)$ and $\delta=\min(1,\varepsilon/(4(cm+1)))$. By compactness of
the unit sphere of $\R^\iota$ and density of $\mathcal D$ there is a finite nonempty set
$\{v_0,\dots,v_{P-1}\}\subseteq\mathcal D$ with $\frac12\le\nrm{v_p}\le2$ such that every unit
vector lies within $\delta$ of some $v_p$. For each $y$ the linear map $\xi\mapsto W(y)\xi$ has a
kernel vector $\xi$ of norm one, since $\dim V<c$; if $\nrm{\xi-v_p}<\delta$ then
$\nrm{W(y)v_p}=\nrm{W(y)(v_p-\xi)}\le c\delta$. Hence the measurable sets
$B_p=\{y:\nrm{W(y)v_p}\le c\delta\}$ cover $\mathcal K$, and their disjointed sets
$B'_p=B_p\setminus\bigcup_{p'<p}B_{p'}$ have indicators $\one_p$ summing to $1$.

Put $e=\min(1/(2P),\varepsilon/(16cP))$ and $\eta=e/(m+1)$. By weak regularity $\one_p$ is within
$\eta$ in $L_1(\mu)$ of a bounded continuous function, and by density of $\mathcal A_0$ that
function is within $\eta$ uniformly of some $a_p\in\mathcal A_0$; thus $\int\abs{a_p-\one_p}\,d\mu\le
e$. Let $\chi_0=1-\sum_{0<p<P}a_p$ and $\chi_p=a_p$ for $p\ne0$. Since $\sum_p\one_p=1$,
$\abs{\chi_p-\one_p}\le\epsilon_p$ with $\epsilon_0=\sum_{0<p<P}\abs{a_p-\one_p}$ and
$\epsilon_p=\abs{a_p-\one_p}$ otherwise, and $\sum_{p<P}\int\epsilon_p\,d\mu\le2Pe$. As
$\nrm{Wv_p}\le c\nrm{v_p}\le2c$ everywhere and $\nrm{Wv_p}\le c\delta$ on $B'_p$, pointwise
\[
\sum_{p<P}\abs{\chi_p}\nrm{Wv_p}\le c\delta+2c\sum_{p<P}\epsilon_p,\qquad
\sum_{p<P}\abs{\chi_p}\le1+\sum_{p<P}\epsilon_p .
\]
Integrating, the first sum is at most $c\delta m+4cPe<\varepsilon/4+\varepsilon/4$ and the second at
most $m+2Pe\le m+1$. Evaluating $\sum_{p<P}\chi_p=1$ at a point shows $P\ge1$ when
$\mathcal K\ne\emptyset$.
\end{proof}

The last test of the rank argument moves with the scale, so \cref{prop:insertion} is used in a
diagonal form, with functionals depending on two indices. A property $\mathsf Q(j,n)$ of pairs of
natural numbers holds \emph{eventually in $(j,n)$} if
\[
 \exists j_0\ \forall j\ge j_0\ \exists n_0\ \forall n\ge n_0\colon\ \mathsf Q(j,n).
\]

\begin{corollary}\label{cor:two-indices}
Let $M\in\R$, $\mu_{j,n}\in\Fc^*$ and $\varepsilon_{j,n}\in\R$ satisfy $\nrm{\mu_{j,n}}\le M$ and
$\En J(\mu_{j,n})\le\varepsilon_{j,n}$ for all $j,n$ and finite $J$, and, for every $\varepsilon>0$,
$\varepsilon_{j,n}\le\varepsilon$ eventually in $(j,n)$. Let $a_{n,q}\in\Tb$ ($n,q\in\N$), $N\in\N$,
$\beta\colon\{0,\dots,N-1\}\to\N$, $P$ a real polynomial in the variables $X_{r,s}$ ($r<N$,
$s<2k$), $\gamma\colon\N\to\N$, and $H_{j,n}\in\Fc$ with
$H_{j,n}(x)=P((\ip{G_{a_{n,\beta(r)}}(x)}{e_s})_{r,s})\,G_{a_{n,\gamma(j)}}(x)$. Let $T_{\pi,n}$ be
homeomorphisms of $\Hs k$ and $\vartheta'_\pi\in\Fc$ ($\pi\in\N$) such that for every $\pi$ and
$\varepsilon>0$, $\abs{\mu_{j,n}(\vartheta'_\pi\circ T_{\pi,n})}\le\varepsilon$ eventually in
$(j,n)$. Let $(\vartheta_\theta)_{\theta\in\N}$ have dense range in $\Fc$, and suppose that for all
$q,\alpha,\sigma,\theta\in\N$ there are $\pi$ and $c>0$ with $T_{\pi,n}=C_{\ell^{b}_{\alpha,\sigma}(n)}$ for every $n$,
where $b=(a_{n,q})_n$, and $\vartheta'_\pi=c\,\vartheta_\theta$. Then for every $\varepsilon>0$,
$\abs{\mu_{j,n}(H_{j,n})}\le\varepsilon$ eventually in $(j,n)$.
\end{corollary}
\begin{proof}
Otherwise there is $\varepsilon>0$ such that for arbitrarily large $j$ there are arbitrarily large
$n$ with $\abs{\mu_{j,n}(H_{j,n})}>\varepsilon$. Given $m$, the finitely many properties
$\varepsilon_{j,n}\le1/(m+1)$ and $\abs{\mu_{j,n}(\vartheta'_\pi\circ T_{\pi,n})}\le1/(m+1)$ for
$\pi\le m$ hold together eventually in $(j,n)$; we first choose such a $j=j_m$ beyond their common
threshold $j_0$, and then $n=n_m\ge m$ beyond the threshold $n_0$ for this $j$ with
$\abs{\mu_{j_m,n_m}(H_{j_m,n_m})}>\varepsilon$. As listed frames are defined for each $n$
separately, density and the bound $M$ give the hypotheses of \cref{prop:insertion} for the sequence
$(\mu_{j_m,n_m})_m$ with the tests $a_{n_m,\beta(r)}$ and $a_{n_m,\gamma(j_m)}$, contradicting its
conclusion.
\end{proof}

\begin{proof}[Completion of the proof of \cref{prop:displacement}]
Recall the standing assumption: $0<k<l$ and $\Dp_l(X_k,R,C)$ for every $R\in\N$ at one $C\in\R$.
\Cref{lem:approx} with radius $4$ and $m=n+1$ gives $L,A\ge0$, maps $f_n$ continuous on
$\overline B=\overline B(1,4)$ with
$\dH l(g,h)-A/(n+1)\le\nrm{f_n(g)-f_n(h)}\le L\dH l(g,h)+A/(n+1)$ there, and strongly measurable
lifts $y_{ni}=(h_{ni},\Lambda_{ni})$, $i\in I$, of norm at most $M=3\max(L,0)$, representing the
horizontal derivatives of $f_n$ on $\overline B$. Let $z=(0,0,1)\in\Hs l$; then $c_z=\dH l(1,z)\ge2$
by \cref{lem:heis}(a).

\emph{Tests before extraction.} Fix a dense sequence $(u_\lambda)_{\lambda\in\N}$ in $\Hs l$, put $t_j=1/(j+1)$, and
for $q=\langle\lambda,j\rangle$, a fixed bijection of $\N\times\N$ onto $\N$, choose $a_{nq}\in\Tb$ with
$\abs{x_{nq}(a_{nq})}\ge\nrm{x_{nq}}-1/(n+1)$, where $x_{nq}=t_j^{-1}(f_n(u_\lambda\dil{t_j}z)-f_n(u_\lambda))$.
Fix a dense sequence $(\vartheta^0_\theta)$ in $\Fc$ and $\vartheta_\theta=
\vartheta^0_\theta/(1+\nrm{\vartheta^0_\theta})$. Enumerate the quadruples $(q,\alpha,\sigma,\theta)$ by
$\pi\in\N$, let $T_{\pi n}=C_{\ell^b_{\alpha,\sigma}(n)}$ for $b=(a_{nq})_n$ (the listed frames of \cref{prop:insertion}), and let $\vartheta'_\pi=\vartheta_\theta$.
Let $\mathcal D$ be the rational points of $\R^I$, identify $v\in\R^I$ with a horizontal vector, and
for $v\ne0$ put $w(v)=\abs v^{-2}(-v_y,v_x)$, so that $\omega(v,w(v))=1$ and $\abs{w(v)}=\abs v^{-1}$.
Apply \cref{lem:joint-limit} with $\mathcal Q=\mathcal D\cup w(\mathcal D\setminus\{0\})$, and from now on
index by $\nu(n)$. Passing to a subsequence commutes with the construction of the listed frames,
which is pointwise in $n$. Each candidate norming test and each frame probe has therefore already
been included in the extraction, although the row $q(j)$ used at scale $t_j$ is chosen later.

\emph{Directions.} Let $\mu=\mu_{g_0}$, $m=\mu(K_0)$, $d_*=2k+1$,
$R_*=1+64d_*l(m+1)/c_z$ and $\delta_*=c_z/(16d_*R_*)$. Since $2k<2l$ and $\mu$ is finite, hence weakly regular on the compact metrisable space $K_0$, \cref{lem:selection} applies to
$\mathcal K=K_0$, $W=M_{g_0}$, $\mathcal D$, and $\mathcal A_0=\mathcal A$, which is dense by the
Stone--Weierstrass theorem and rational approximation of coefficients; it gives $P\ge1$, $v_p$ and
$\chi_p$ with $\sum_{p<P}N_{v_p,\chi_p}(g_0)<\delta_*$ and $\sum_{p<P}\int\abs{\chi_p}\,d\mu\le m+1$.
For $p<P$ let the rectangle $p$ have steps $p_{p0}=R_*v_p$, $p_{p1}=R_*^{-1}w(v_p)$,
$p_{p2}=-p_{p0}$, $p_{p3}=-p_{p1}$; its product is $z$ and its step sum is $0$. Put
$N_{pb}=N_{p_{pb},\chi_p}(g_0)$. As $N_{c\xi,\chi}=\abs cN_{\xi,\chi}$ and, by $\nrm{w(v_p)}_\infty\le
\abs{v_p}^{-1}\le2$, $N_{w(v_p),\chi_p}(g_0)\le4l\int\abs{\chi_p}\,d\mu$,
\[
d_*\sum_{p<P}\sum_{b<4}N_{pb}\le d_*\Bigl(2R_*\delta_*+\frac{8l(m+1)}{R_*}\Bigr)\le\frac{c_z}8+\frac{c_z}8 .
\]

\emph{Lifts of the rectangles.} Let $\zeta$ be the averaging kernel of \cref{lem:sides} of radius
$\rho_0=c_z/(16(L+1))$, so $4L\rho_0\le c_z/4$, let $S$ be the sum of the lengths of the $P$
rectangles, and call $j$ admissible if $t_j(\rho_0+2S+c_z+1)\le3$; all large $j$ are. For admissible
$j$ and $p<P$, \cref{lem:sides} gives lifts $Z_p=(h_p,\Lambda_p)$ (depending on $n,j$) with
$h_p=\sum_i\int w_{ip}h_{ni}$, $\Lambda_p=\sum_i\int w_{ip}\Lambda_{ni}$ and common pairing
$\Pair(Z_p)=D_{nt_j}$, where $D_{nt}=t^{-1}\int\zeta(u)\bigl(f_n(g_0\dil t(uz))-f_n(g_0\dil tu)\bigr)\,du$ is the right side of \eqref{eq:tests-endpoint} for $f_n$ and $c_4=z$; otherwise $Z_p=0$. Then $\nrm{\Lambda_p}\le2lSM$. Choose $\lambda(j)$ with
$\dH l(u_{\lambda(j)},g_0)<t_j\rho_0$, put $q(j)=\langle\lambda(j),j\rangle$ and $a=a_{nq(j)}$. Below,
\emph{eventually} means eventually in $(j,n)$. Let
$\varepsilon=c_z/(4(2+4P(d_*+1)+P))$.

\emph{Lower bound.} The lower estimate of \cref{lem:sides} at $g'=u_{\lambda(j)}$, with norming error
$1/(\nu(n)+1)$, approximation error $A/(\nu(n)+1)$ and $4L\rho_0\le c_z/4$, gives
$\abs{D_{nt_j}(a)}\ge3c_z/4-(1+3A/t_j)/(\nu(n)+1)$, hence eventually
$\abs{D_{nt_j}(a)}\ge3c_z/4-\varepsilon$.

\emph{Decomposition.} With $H_p(x)=\chi_p(\tau_n(x))\,G_a(x)$ we have $\sum_pH_p=G_a$, and
$\nrm a_\Hil\le1$ gives
\[
\abs{D_{nt_j}(a)}\le\nrm{h_0}+\sum_{p<P}\abs{\Lambda_p(H_p)}+\sum_{p<P}\abs{(\Lambda_0-\Lambda_p)(H_p)} .
\]

\emph{Hilbert terms and probes.} Each weight $w_{ip}$ is continuous with integral zero, vanishes
off $\overline B(g_0,t_j(\rho_0+2S))\subseteq\overline B$ and is bounded by a constant multiple of
$t_j^{-(2l+2)}$. \Cref{lem:joint-limit}(a) therefore gives, for every $\varepsilon'>0$, eventually
$\nrm{h_p}\le\varepsilon'$ and $\abs{\Lambda_p(\vartheta'_\pi\circ T_{\pi n})}\le\varepsilon'$ for each
fixed $\pi$, the factor $2^\pi$ being fixed: for a fixed rectangle one sums the $2l$ bounds furnished
by (a) with tolerance $\varepsilon'/(2l)$, for a fixed probe $\pi$ with tolerance
$2^{-\pi}\varepsilon'/(2l)$, and only finitely many rectangles are involved. In particular
$\nrm{h_0}\le\varepsilon$ eventually.

\emph{Differences of lifts.} $\Pair(Z_0-Z_p)=0$, so \cref{lem:energies}(1) gives
$\En J(\Lambda_0-\Lambda_p)\le\nrm{h_0-h_p}^2$ for every finite $J$, which tends to zero in the
eventual order, as do the probes of $\Lambda_0-\Lambda_p$; the norms are at most $4lSM$. Since
$\chi_p\in\mathcal A$, $H_p$ is a fixed real polynomial in the gradient coordinates of finitely many
fixed rows times $G_{a_{nq(j)}}$, and for all $q,\alpha,\sigma,\theta$ some $\pi$ has $T_{\pi n}=C_{\ell^b_{\alpha,\sigma}(n)}$, $b=(a_{nq})_n$, for every $n$, and $\vartheta'_\pi=c\,\vartheta^0_\theta$ with $c>0$. \Cref{cor:two-indices} gives eventually
$\abs{(\Lambda_0-\Lambda_p)(H_p)}\le\varepsilon$.

\emph{Sides.} By the formula for $\Lambda_p$, $\Lambda_p(H_p)=\sum_{b<4}\Xi_n(F_{pb})$ with
$F_{pb}(g,y)=s_{pb}(g)(\xi_{pb,i}\Psi(y))_i$, where $s_{pb}$ is the weight of side $b$ (continuous,
nonnegative, of mass one, vanishing off $\overline B(g_0,t_j(\rho_0+2S))$ and bounded by a multiple
of $t_j^{-(2l+2)}$), $\xi_{pb}$ the coordinates of $p_{pb}$, and
$\Psi(y)=\chi_p(y)\sum_sy_{q(j)s}e_s$, which vanishes at $y=0$ and satisfies
$\abs{\Psi(y)}\le2k\abs{\chi_p(y)}\le d_*\abs{\chi_p(y)}$. As $\xi_{pb}$ is a multiple of $v_p$ or
$w(v_p)$, \cref{lem:joint-limit}(d) applies to it: for a scalar multiple $a\xi$ of a selected
direction $\xi$ one uses (d) at $\xi$ with tolerance $\varepsilon/(\abs a+1)$ and
$N_{a\xi,\chi}=\abs aN_{\xi,\chi}$. So for large $j$
$\int s_{pb}N_{p_{pb},\chi_p}\le N_{pb}+\varepsilon$ and by (e)
$\abs{\Xi(F_{pb})}\le d_*(N_{pb}+\varepsilon)$; for that $j$, (b) gives
$\abs{\Xi_n(F_{pb})}\le d_*(N_{pb}+\varepsilon)+\varepsilon$ for large $n$.

\emph{Contradiction.} Only finitely many estimates are involved, so one pair $(j,n)$ satisfies all
of them. By the decomposition and the bound for the $N_{pb}$,
\[
\frac34c_z-\varepsilon\le\varepsilon+\sum_{p<P}\sum_{b<4}\bigl(d_*(N_{pb}+\varepsilon)+\varepsilon\bigr)+P\varepsilon
\le\frac{c_z}4+\bigl(1+4P(d_*+1)+P\bigr)\varepsilon ,
\]
so $c_z/2\le(2+4P(d_*+1)+P)\varepsilon=c_z/4$, which is false as $c_z>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:strict}]
By \cref{prop:displacement}, for all integers $0<k<l$ and every $C\in\R$ there is $R\in\N$ for
which $\Dp_l(X_k,R,C)$ fails. Fix $k\ge1$.

(1) Let $\iota$ be the inclusion of \cref{lem:heis} with $m=1$. Composition with $\iota$ turns a
bi-Lipschitz map of $\Hs{k+1}$ or of $\Gs{k+1}$ into one of $\Hs k$ or of $\Gs k$, by
$\dW{k+1}(\iota g,\iota h)\le\dW k(g,h)$ and \cref{lem:heis}(d), and \cref{lem:heis}(e) with $m=1$
gives $\Vp_{k+1}(Y)\Rightarrow\Vp_k(Y)$.

(2) The witness is $X_k$, a separable real Banach space with $\Gp_k(X_k)$ by
\cref{prop:evaluation}; restriction to $\Gs k$ and $\dH k\le\dW k\le(2k+10)\dH k$
(\cref{lem:heis}(b)) give $\Lp_k(X_k)$, and restriction to the balls $\Bw kR$ gives $\Vp_k(X_k)$. If
linear maps $\R^N\to X_k$ with bounds $1,c$ existed for every $N$, \cref{lem:heis} would give
$\Dp_{k+1}(X_k,R,c)$ for every $R$, against \cref{prop:displacement} at $(k,k+1,c)$. Given $C$, take
$R$ from \cref{prop:displacement} at $(k,k+1,\max(C,0)\,3(2(k+1)+10))$; for $l=k+1+m>k$,
\cref{lem:heis}(e) turns $\Dp_l(X_k,R,C)$ into the excluded
$\Dp_{k+1}(X_k,R,\max(C,0)\,3(2(k+1)+10))$, so the same $R$ serves every $l>k$. Finally, let $l>k$,
$r>0$ and let $f$ be a map of $\{g\in\Hs l:\dH l(1,g)<r\}$ to $X_k$ with
$c\,\dH l(g,h)\le\nrm{f(g)-f(h)}\le C'\dH l(g,h)$, $c>0$. For $R\in\N$ the dilation by
$\epsilon=r/(R+1)$ maps the word ball $\Bw lR$ into this ball, since $\dH l(1,g)\le\dW l(1,g)\le R$,
and by \cref{lem:heis}(b) the map on $\Gs l$ equal to $f(\dil\epsilon g)$ at $g$ when $\dil\epsilon g$ lies in this ball and to $0$ otherwise has
$\Dp_l(X_k,R,\max(C',0)(2l+10)/c)$ with scale $c\epsilon/(2l+10)$, a constant independent of $R$,
against \cref{prop:displacement} at $(k,l,\max(C',0)(2l+10)/c)$.
\end{proof}

\begin{corollary}\label{cor:chains}
Let $k\ge1$. For $l,R\in\N$ and a normed abelian group $Y$ let $\theta_l(Y,R)\in[-\infty,\infty]$
be the infimum of the real $C$ with $\Dp_l(Y,R,C)$, with $\inf\emptyset=+\infty$. There is a
separable real Banach space $X$ such that $\Lp_j(X)$, $\Gp_j(X)$ and $\Vp_j(X)$ hold for
$1\le j\le k$; $\Lp_l(X)$, $\Gp_l(X)$ and $\Vp_l(X)$ fail for $l>k$; for no $c\in\R$ does every
$N\in\N$ admit a linear $T\colon\R^N\to X$ with $\nrm v_\infty\le\nrm{Tv}\le c\nrm v_\infty$; for
every $C\in\R$ there is $R_0\in\N$ such that $\Dp_l(X,R,C)$ fails for all $R\ge R_0$ and $l>k$;
$\inf_{l>k}\theta_l(X,R)\to+\infty$ as $R\to\infty$; and for $l>k$ no map from a nonempty open
subset of $\Hs l$ to $X$ is bi-Lipschitz for $\dH l$.
\end{corollary}

\begin{proof}
Take the witness $X$ of \cref{thm:strict}(2) at $k$; \cref{thm:strict}(1), applied repeatedly, gives
the ranks $j\le k$. For $l>k$ the uniform radius excludes $\Vp_l(X)$, hence $\Lp_l(X)$ and $\Gp_l(X)$,
since $\Gp_l\Rightarrow\Lp_l\Rightarrow\Vp_l$ by restriction as in the proof of \cref{thm:strict}. As
$\Dp_l(X,R,C)$ implies $\Dp_l(X,R',C')$ for $R'\le R$ and $C'\ge C$, for every $x\in\R$ the radius
$R_0$ given for $C=x+1$ serves all $R\ge R_0$ and gives $\theta_l(X,R)\ge x+1$ for all $R\ge R_0$
and $l>k$. Open sets contain left
translates of open identity balls, and left translations are isometries of $\dH l$.
\end{proof}

\section{Real interpolation on rooted forests}\label{sec:forest}


This section proves the estimates for both real interpolation norms on forests that
\cref{sec:critical} sharpens at the exponent $2$ and that the finite models of \cref{sec:jets} use
for \cref{thm:universal,thm:endpoints,thm:reflexive}. On the dual side a set of marked nodes cuts
the forest into blocks, and the number of child blocks of a block is the weight by which the dual
variation is normalised.

\begin{definition}\label{def:couple}
A \emph{norm function} on a real vector space $E$ is $N\colon E\to\R$ with $N\ge0$,
$N(f+g)\le N(f)+N(g)$, $N(cf)=\abs c N(f)$ and $N(f)=0\Rightarrow f=0$. For
$A,B\colon E\to\R$, $t\in\R$, $f\in E$, $p\in\R$, a finite $s\subseteq\Z$ and $f_\bullet\colon\Z\to E$
let
\begin{align*}
K(t,f)&=\inf_{g\in E}\bigl(A(g)+tB(f-g)\bigr), &
W_p(f)&=\Bigl(\sum_{j\in\Z}\bigl(2^{-j(1-1/p)}K(2^j,f)\bigr)^p\Bigr)^{1/p},\\
J(t,f)&=\max\bigl(A(f),tB(f)\bigr), &
J_p(s,f_\bullet)&=\Bigl(\sum_{j\in s}\bigl(2^{-j(1-1/p)}J(2^j,f_j)\bigr)^p\Bigr)^{1/p},
\end{align*}
with the infimum and the series read by the conventions of \cref{sec:defs}; we write $K_{A,B}$,
$W_p(A,B)$ when the pair matters. For linear $\mu\colon E\to\R$ put
$N^*(\mu)=\sup\{\mu(f):N(f)\le1\}$.
\end{definition}

\begin{definition}\label{def:forest}
A \emph{forest} is a finite set of nodes with a partial map $\pa$ (parent) and $\operatorname{rank}\colon
\text{nodes}\to\N$ such that $\operatorname{rank}u<\operatorname{rank}v$ whenever $\pa v=u$; $u$ is an
\emph{ancestor} of $v$ ($u\preceq v$) if $u=\pa^k v$ for some $k\in\N$, and
$[u,v]=\{w:u\preceq w\preceq v\}$. A \emph{normed forest} adds finite-dimensional real normed spaces
$X_v$ and continuous linear edges $E_{vu}\colon X_u\to X_v$ for $\pa v=u$; a \emph{Hilbert forest}
has $X_v=\ell_2^{d_v}$, $d_v\in\N$, and is regarded as a normed forest. The \emph{transfers} are
$P_{vv}=\mathrm{id}$, and for $u\ne v$, $P_{vu}=0$ if $v$ is a root and $P_{vu}=E_{v\pa v}P_{\pa v,u}$
otherwise; so $P_{vu}=0$ unless $u\preceq v$. The forest has \emph{transfer bound} $c$ if
$\nrm{P_{vu}}\le c$ for all $u,v$. For families $f=(f_v)\in\prod_vX_v$ and dual families
$\mu=(\mu_v)\in\prod_vX_v^*$ let $\Delta_vf=f_v-E_{v\pa v}f_{\pa v}$ ($\Delta_vf=f_v$ at roots),
$\ip\mu f=\sum_v\mu_v(f_v)$ and $\Phi_u\mu=\sum_v\mu_v\circ P_{vu}$. With maxima over the empty set
equal to $0$, for $n\in\N$, $r\in\R$, $F\in(\prod_vX_v)^n$ and $M\in(\prod_vX_v^*)^n$ let
\begin{align*}
A(f)&=\sum_v\nrm{\Delta_vf}, & \inn Ar(F)&=\sum_v\Bigl(\sum_i\nrm{\Delta_vF_i}^r\Bigr)^{1/r},\\
B(f)&=\max_v\nrm{f_v}, & \inn Br(F)&=\max_v\Bigl(\sum_i\nrm{F_i(v)}^r\Bigr)^{1/r},\\
A^\circ(\mu)&=\sum_v\nrm{\mu_v}, & \inn{A^\circ}r(M)&=\sum_v\Bigl(\sum_i\nrm{M_i(v)}^r\Bigr)^{1/r},\\
B^\circ(\mu)&=\max_u\nrm{\Phi_u\mu}, & \inn{B^\circ}r(M)&=\max_u\Bigl(\sum_i\nrm{\Phi_uM_i}^r\Bigr)^{1/r},
\end{align*}
$W_p=W_p(A,B)$, $\Wc p=W_p(A^\circ,B^\circ)$, $\inn{W_p}r=W_p(\inn Ar,\inn Br)$ and
$\inn{\Wc p}r=W_p(\inn{A^\circ}r,\inn{B^\circ}r)$. The genuine duals are $\Ws p(\mu)=\sup\{\ip\mu f:
W_p(f)\le1\}$, $(\Wc p)^*(f)=\sup\{\ip\mu f:\Wc p(\mu)\le1\}$, $\inn{W_p}s^*(M)=\sup\{\sum_i\ip{M_i}{F_i}:
\inn{W_p}s(F)\le1\}$ and $\inn{\Wc p}s^*(F)=\sup\{\sum_i\ip{M_i}{F_i}:\inn{\Wc p}s(M)\le1\}$.
\end{definition}

\begin{definition}\label{def:tests}
Let $N$ be a function on a real vector space $V$ and $\nrm\alpha_r=(\sum_i\abs{\alpha_i}^r)^{1/r}$.
Then $\Mt_{r,s}(N;K)$ asserts that for all $m,n\in\N$, all $T\in\R^{n\times m}$ and all $c\in\R$
with $\nrm{T\alpha}_s\le c\nrm\alpha_r$ for every $\alpha\in\R^m$, and all $x\in V^m$,
\[
\Bigl(\sum_iN\Bigl(\sum_jT_{ij}x_j\Bigr)^s\Bigr)^{1/s}\le Kc\Bigl(\sum_jN(x_j)^r\Bigr)^{1/r}.
\]
$\Ot_n(N;K)$ asserts that for all orthogonal $U\in\R^{n\times n}$ and $x\in V^n$
\[
\Bigl(\sum_iN\Bigl(\sum_jU_{ij}x_j\Bigr)^2\Bigr)^{1/2}\le K\Bigl(\sum_jN(x_j)^2\Bigr)^{1/2}.
\]
For subspaces $Z\subseteq Y$ of $V$ and $x\in Y/Z$ let $q(x)=\inf\{N(y):y\in Y,\ [y]=x\}$. For
$e\colon\N\to\R$, $\SQ(N;e)$ asserts that for all such $Z\subseteq Y$ and every subspace $F$ of
$Y/Z$ with $d=\finrank F\ge1$ there is a linear $L\colon F\to\ell_2^d$ with
$q(x)\le\nrm{Lx}\le e(d)q(x)$ on $F$. For a normed space $Z$, $\Mt_{r,s}(Z;K)$ and $\Ot_n(Z;K)$ are
these assertions for $N=\nrm\cdot$.
\end{definition}

The constants of the following theorem are, for real $p,r,s>1$,
\begin{gather*}
\kap p=\frac1{1-2^{-1/p}}+\frac1{2^{1-1/p}-1},\qquad c_r=\frac{2\cdot10^{1-1/r}}{1-2^{-1/r}},\\
\cst0{r,p}=3\Bigl(\frac1{1-2^{-1/p}}+\frac{16\kap r}{2^{1/r-1/p}-1}\Bigr),\qquad
\cst\circ{r,p}=3\Bigl(\frac1{1-2^{-1/p}}+\frac{4c_r\kap r}{2^{1/r-1/p}-1}\Bigr),
\end{gather*}
$\cst0{r,p,s}=3\kap p\cst0{r,p}\cst\circ{s',p'}$ and $\cst\circ{r,p,s}=3\kap p\cst\circ{r,p}\cst0{s',p'}$.
Write $h_n=(\log_2(n+1))^{1/2}$ and $e(d)=4.62\cdot10^7\log_2(d+1)$. In the theorem every clause
quantifies afresh over all forests of the stated kind with transfer bound $2$; the norms of a
Hilbert forest are those of the associated normed forest.

\begin{theorem}\label{thm:forest}
The following nine assertions hold. Matrix estimates:
\begin{enumerate}[label=(\arabic*)]
\item For all real $1<r<p<s$ and every Hilbert forest, $\Mt_{r,s}(W_p;\cst0{r,p,s})$.
\item For all real $1<r<p<s$ and every Hilbert forest, $\Mt_{r,s}(\Wc p;\cst\circ{r,p,s})$.
\item For all real $a,p,b$ with $p>1$ and $1<a<p'<b$ and every Hilbert forest,
  $\Mt_{a,b}(\Ws p;\cst0{b',p,a'})$.
\end{enumerate}
Mixed, orthogonal and subquotient estimates for $W_2$:
\begin{enumerate}[label=(\arabic*),resume]
\item For every normed forest, every $n\ge1$ and every $F\in(\prod_vX_v)^n$,
  $\inn{W_2}2(F)\le500\,h_n(\sum_iW_2(F_i)^2)^{1/2}$ and
  $(\sum_iW_2(F_i)^2)^{1/2}\le46100\,h_n\inn{W_2}2(F)$.
\item For every Hilbert forest and every $n\ge1$, $\Ot_n(W_2;2.31\cdot10^7\log_2(n+1))$, and
  $\Ot_n(W_2;K)\Leftrightarrow\Ot_n(\Ws2;K)$ for every $K\in\R$.
\item For every Hilbert forest, $\SQ(W_2;e)$ and $\SQ(\Ws2;e)$.
\end{enumerate}
The same for $\Wc2$:
\begin{enumerate}[label=(\arabic*),resume]
\item For every normed forest, every $n\ge1$ and every $M\in(\prod_vX_v^*)^n$,
  $\inn{\Wc2}2(M)\le2631\,h_n(\sum_i\Wc2(M_i)^2)^{1/2}$ and
  $(\sum_i\Wc2(M_i)^2)^{1/2}\le8743\,h_n\inn{\Wc2}2(M)$.
\item For every Hilbert forest and every $n\ge1$, $\Ot_n(\Wc2;2.31\cdot10^7\log_2(n+1))$.
\item For every Hilbert forest, $\SQ(\Wc2;e)$.
\end{enumerate}
\end{theorem}

Clauses (1) and (2) are proved at the end of this section, and (3) to (9) in \cref{sec:critical}.

\begin{lemma}\label{lem:couple-facts}
\begin{enumerate}[label=(\alph*)]
\item Let $A,B$ be norm functions on a finite-dimensional real vector space $E$ and $p>1$. Then
  $W_p$ is a norm function, the series defining $W_p(f)$ converges for every $f$, and
  $0\le K(t,f)\le A(f)$, $K(t,f)\le tB(f)$ for $t>0$. For every finite $s\subseteq\Z$ and
  $f_\bullet\colon\Z\to E$, $W_p(\sum_{j\in s}f_j)\le\kap pJ_p(s,f_\bullet)$, and every $x\in E$ equals
  $\sum_{j\in s}f_j$ for some $s,f_\bullet$ with $J_p(s,f_\bullet)\le3W_p(x)$. For $t>0$ and linear
  $\mu$, $K_{A^*,B^*}(t,\mu)=\sup\{\mu(f):A(f)\le1,\ B(f)\le t\}$, and
  $\kap p^{-1}W_{p'}(B^*,A^*)(\mu)\le W_p(A,B)^*(\mu)\le3W_{p'}(B^*,A^*)(\mu)$.
\item Let $Y_k$ ($k$ in a finite set) be finite-dimensional real normed spaces, $w_k\in\N$ with
  $w_k\ge1$, $r>1$, $A_w(y)=\sum_kw_k\nrm{y_k}$ and $B_\infty(y)=\max_k\nrm{y_k}$. Then
  $(\sum_kw_k\nrm{x_k}^r)^{1/r}\le2^{1/r}W_r(A_w,B_\infty)(x)$ for every $x\in\prod_kY_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The choices $g=0$ and $g=f$ bound $K(2^j,f)$ by $2^jB(f)$ and by $A(f)$, which gives two
geometric tails, and the equivalence of $A$ and $B$ on $E$ gives definiteness. A piece $f_j$
contributes to the $l$-th term at most its $J$-term times $2^{-(j-l)/p}$ ($j\ge l$) or
$2^{-(l-j)(1-1/p)}$ ($j<l$), and summing the two kernels gives $\kap p$. For the decomposition,
the equivalence of $A$ and $B$ gives $M\ge1$ such that $0$ attains $K(2^j,x)$ for $j\le-M$ and $x$
attains it for $j\ge M$; in between, $K(2^j,x)$ is attained at some $g_j$ since $E$ is
finite-dimensional. With $g_j=0$ for $j\le-M$, $g_j=x$ for $j\ge M$, $f_j=g_j-g_{j-1}$ for
$-M<j\le M$ and $b_j=2^{-j(1-1/p)}K(2^j,x)$, the pieces sum to $x$, and $J\le A+tB$ and the
triangle inequality give
\[
2^{-j(1-1/p)}J(2^j,f_j)\le2^{-j(1-1/p)}\bigl(A(g_j)+2^jB(x-g_j)+A(g_{j-1})+2\cdot2^{j-1}B(x-g_{j-1})\bigr)
\le b_j+2^{1/p}b_{j-1},
\]
so $J_p\le(1+2^{1/p})W_p(x)\le3W_p(x)$. For the formula for $K_{A^*,B^*}$, each $\mu(f)$ with $A(f)\le1$,
$B(f)\le t$ is at most $A^*(\nu)+tB^*(\mu-\nu)$ for every $\nu$; conversely, as $E$ is
finite-dimensional, a functional of norm one for the norm function $K_{A^*,B^*}(t,\cdot)$ on $E^*$
that attains it at $\mu$ is evaluation at some $f$, and the functionals norming $f$ for $A$ and for
$B$ give $A(f)\le1$ and $B(f)\le t$.

Since $J(2^j,g)\le1$ means $A(g)\le1$ and $B(g)\le2^{-j}$, and
$K_{A^*,B^*}(2^{-j},\mu)=2^{-j}K_{B^*,A^*}(2^j,\mu)$, the formula gives
$\sup\{\mu(g):J(2^j,g)\le1\}=2^{-j}K_{B^*,A^*}(2^j,\mu)$, attained at some $g$. Put
$c_j=2^{-j/p}K_{B^*,A^*}(2^j,\mu)$, the $j$-th term of $W_{p'}(B^*,A^*)(\mu)$. For the upper
bound write $x$ as above; then $\mu(f_j)\le c_j\,2^{-j(1-1/p)}J(2^j,f_j)$, and H\"older's inequality
gives $\mu(x)\le3W_p(x)W_{p'}(B^*,A^*)(\mu)$. For the lower bound choose $g_j$ with
$J(2^j,g_j)\le1$ and $\mu(g_j)=2^{-j/p'}c_j$ and put $f_j=2^{j(1-1/p)}c_j^{p'-1}g_j$. For finite
$F\subseteq\Z$ and $S=\sum_{j\in F}c_j^{p'}$ this gives $\mu(\sum_{j\in F}f_j)=S$ and
$J_p(F,f_\bullet)\le S^{1/p}$, so the first estimate yields $S\le W_p(A,B)^*(\mu)\,\kap pS^{1/p}$,
that is $S^{1/p'}\le\kap pW_p(A,B)^*(\mu)$; let $F$ increase.

(b) For each $k$ let $n_k$ be the total weight of $\{l:\nrm{x_l}\ge\nrm{x_k}\}$ and $j_k\in\N$ the
index with $2^{j_k}\le n_k<2^{j_k+1}$. At $t=2^{j_k}$, for every $g$ the indices $l$ with
$\nrm{x_l}\ge\nrm{x_k}$ carry weight at least $t$, so $A_w(g)+tB_\infty(x-g)\ge t\nrm{x_k}$ and
$\nrm{x_k}\le2^{-j_k}K(2^{j_k},x)$. The $k$ with $j_k=j$ have total weight at most the $n_k$ of the
smallest of them, hence below $2^{j+1}$, and
$\sum_kw_k\nrm{x_k}^r\le\sum_j2^{j+1}(2^{-j}K(2^j,x))^r=2\sum_j(2^{-j(1-1/r)}K(2^j,x))^r$.
\end{proof}

The norm functions on a forest are compared as follows. For a family $f$ and $u\preceq v$ put
$b_{uv}(f)=f_v-P_{v,\pa u}f_{\pa u}$ ($b_{uv}(f)=f_v$ if $u$ is a root); by induction along the path,
$b_{uv}(f)=\sum_{w\in[u,v]}P_{vw}\Delta_wf$. For $F\in(\prod_vX_v)^n$ and $r>1$ let
\[
V_n(F)=\sup_{\mathcal I}\Bigl(\sum_{(u,v)\in\mathcal I}\sum_i\nrm{b_{uv}(F_i)}^r\Bigr)^{1/r},
\]
the supremum over finite sets $\mathcal I$ of pairs $u\preceq v$ with pairwise disjoint segments.

\begin{proposition}\label{prop:paths}
Consider a normed forest.
\begin{enumerate}[label=(\roman*)]
\item $A$ and $B$ are norm functions, and so are $\inn Ar$ and $\inn Br$ for $r\ge1$ and $n\in\N$.
\item If the forest has transfer bound $2$ and $p>1$, then $B(f)\le2W_p(f)$ and $W_p(f)\le2\kap pA(f)$.
\item If the forest has transfer bound $2$ and $r>1$, there are $V_n\colon(\prod_vX_v)^n\to[0,\infty)$,
  $n\in\N$, with $V_1(f)\le4W_r(f)$, $K_{\inn Ar,\inn Br}(t,F)\le4t^{1-1/r}V_n(F)$ for $t>0$, and
  $V_n(F)\le(\sum_iV_1(F_i)^r)^{1/r}$.
\item Let $\mathcal S$ be a finite set of pairs $u\preceq v$ of nodes of a forest and $t\in\R$ such
  that every $\mathcal D\subseteq\mathcal S$ with pairwise disjoint segments has $\#\mathcal D<t$.
  Then some set $M$ of nodes with $\#M<t$ meets $[u,v]$ for every $(u,v)\in\mathcal S$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) All properties but definiteness come from the norms of the $X_v$ and Minkowski's inequality in
$\ell_r^n$. If $A(f)=0$, then $f_v=b_{\rho v}(f)=\sum_{w\in[\rho,v]}P_{vw}\Delta_wf=0$ for the root
$\rho\preceq v$.

(ii) The path formula gives $\nrm{b_{uv}(f)}\le2\sum_{w\in[u,v]}\nrm{\Delta_wf}$, and
$\nrm{b_{uv}(f)}\le3B(f)$ by the transfer bound. With $u$ the root above $v$ this yields $B\le2A$, hence
$B(f)\le B(g)+B(f-g)\le2(A(g)+B(f-g))$ for all $g$, so $B(f)\le2K(1,f)\le2W_p(f)$ by the term $j=0$.
\Cref{lem:couple-facts}(a) with the single piece $f$ at $j=0$ gives
$W_p(f)\le\kap p\max(A(f),B(f))\le2\kap pA(f)$.

(iv) Induction on $\#\mathcal S$; for $\mathcal S=\emptyset$ take $M=\emptyset$, since $0<t$ by
$\mathcal D=\emptyset$. Otherwise choose $(u_0,v_0)\in\mathcal S$ with $\operatorname{rank}u_0$ maximal
and let $\mathcal Q$ consist of the pairs whose segment omits $u_0$. If $w\in[u_0,v_0]\cap[u,v]$ with
$(u,v)\in\mathcal Q$, then $u,u_0\preceq w$ and $\operatorname{rank}u\le\operatorname{rank}u_0$ give
$u\preceq u_0\preceq v$, a contradiction. So $(u_0,v_0)$ may be added to every disjoint
$\mathcal D\subseteq\mathcal Q$, whence $\#\mathcal D<t-1$; the induction hypothesis gives $M'$ with
$\#M'<t-1$, and $M=M'\cup\{u_0\}$ works.

(iii) We show that the functions $V_n$ defined above satisfy (iii). First $n=1$. Fix a disjoint
$\mathcal I$ and $R(g)=(b_{uv}(g))_{(u,v)\in\mathcal I}$. Then $A_1(Rg)\le2A(g)$ by disjointness and
$B_\infty(Rf-Rg)\le3B(f-g)$ (notation of \cref{lem:couple-facts}(b) with weights $1$), so
$K_{A_1,B_\infty}(\tau,Rf)\le2K(2\tau,f)$. Shifting the dyadic index by one,
$W_r(A_1,B_\infty)(Rf)\le2\cdot2^{1-1/r}W_r(f)$, and \cref{lem:couple-facts}(b) gives
$(\sum_{\mathcal I}\nrm{b_{uv}(f)}^r)^{1/r}\le2^{1/r}\cdot2\cdot2^{1-1/r}W_r(f)=4W_r(f)$.

Next let $V=V_1(f)$ and $t>0$. The pair $(\rho,v)$ with $\rho$ the root above $v$ gives
$\nrm{f_v}\le V$, so $K(t,f)\le tV$, which suffices if $t\le1$ or $V=0$. Otherwise put
$\delta=t^{-1/r}V$ and let $\mathcal S$ be the pairs $u\preceq v$ with $\nrm{b_{uv}(f)}>\delta$. A
nonempty disjoint $\mathcal D\subseteq\mathcal S$ has $\#\mathcal D\,\delta^r<V^r=t\delta^r$, so (iv)
gives $M$ with $\#M<t$ meeting every segment of $\mathcal S$. Let $g_v=f_v$ on $M$, $g_v=0$ at unmarked
roots and $g_v=E_{v\pa v}g_{\pa v}$ elsewhere. For $v\notin M$, $f_v-g_v=b_{av}(f)$ where $[a,v]$ is
the longest segment ending at $v$ that avoids $M$; thus $(a,v)\notin\mathcal S$ and
$B(f-g)\le\delta$. Further $\Delta_vg=0$ off $M$. At a marked root $\Delta_vg=\Delta_vf$; at every
other $v\in M$, $\Delta_vg=\Delta_vf+E_{v\pa v}(f_{\pa v}-g_{\pa v})$ has norm at most
$\nrm{\Delta_vf}+2\delta$. Since singletons are disjoint segments, H\"older gives
$\sum_{v\in M}\nrm{\Delta_vf}\le(\#M)^{1-1/r}V\le t^{1-1/r}V$, and
$\#M\,\delta\le t\delta=t^{1-1/r}V$. Hence $K(t,f)\le A(g)+tB(f-g)\le3t^{1-1/r}V+t^{1-1/r}V$.

For general $n$ apply the case $n=1$ to the forest with nodes $\ell_r^n(X_v)$ and edges acting
coordinatewise: its transfers act coordinatewise with the same bound $2$, its $A,B$ are
$\inn Ar,\inn Br$ and its $V_1$ is $V_n$. Finally
$\sum_{\mathcal I}\sum_i\nrm{b_{uv}(F_i)}^r=\sum_i\sum_{\mathcal I}\nrm{b_{uv}(F_i)}^r\le
\sum_iV_1(F_i)^r$.
\end{proof}

For the dual side fix a set $U$ of nodes. The \emph{top} of $v$ is the nearest $w\preceq v$ in $U$,
or the root above $v$ if there is none; the tops are $U$ and the roots. For a top $w$ let
$\omega_w=1+\#\{c:\ c\text{ is a top}\ne w,\ \pa c\text{ has top }w\}$ and
$b_w(\mu)=\sum_{v\text{ has top }w}\mu_v\circ P_{vw}$. For $r>1$ and $M\in(\prod_vX_v^*)^n$ let
\[
V^\circ_n(M)=\sup_U\Bigl(\sum_{w\text{ top}}\omega_w\bigl(\nrm{(\nrm{b_w(M_i)})_i}_r/\omega_w\bigr)^r\Bigr)^{1/r}.
\]

\begin{proposition}\label{prop:blocks}
Consider a normed forest.
\begin{enumerate}[label=(\roman*)]
\item $A^\circ$ and $B^\circ$ are norm functions, and so are $\inn{A^\circ}r$ and $\inn{B^\circ}r$
  for $r\ge1$ and $n\in\N$.
\item Let the forest have transfer bound $2$, $p>1$, $s>1$ and $n\in\N$. Then
  $\kap p^{-1}\Wc{p'}\le\Ws p\le3\Wc{p'}$, $\kap p^{-1}W_{p'}\le(\Wc p)^*\le3W_{p'}$,
  $\kap p^{-1}\inn{\Wc{p'}}{s'}\le\inn{W_p}s^*\le3\inn{\Wc{p'}}{s'}$ and
  $\kap p^{-1}\inn{W_{p'}}{s'}\le\inn{\Wc p}s^*\le3\inn{W_{p'}}{s'}$.
\item Let the forest have transfer bound $2$ and $r>1$. There are $V^\circ_n\colon(\prod_vX_v^*)^n\to[0,\infty)$
  with $V^\circ_1(\mu)\le4\Wc r(\mu)$, $V^\circ_n(M)\le(\sum_iV^\circ_1(M_i)^r)^{1/r}$ and
  \[
  K_{\inn{A^\circ}r,\inn{B^\circ}r}(t,M)\le\frac{2\cdot8^{1-1/r}}{1-2^{-1/r}}\,t^{1-1/r}V^\circ_n(M)
  \qquad(t>0).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) As in \cref{prop:paths}(i); for definiteness note
$\ip\mu f=\sum_v\mu_v(\sum_{w\preceq v}P_{vw}\Delta_wf)=\sum_w(\Phi_w\mu)(\Delta_wf)$ and that $\Delta$ is
bijective, with inverse $g\mapsto(\sum_{w\preceq v}P_{vw}g_w)_v$.

(ii) By this identity, finite dimensionality and H\"older's inequality in $\ell_s^n$, under
$\mu\mapsto\ip\mu\cdot$ the duals of $A,B,\inn As,\inn Bs$ are $B^\circ,A^\circ,\inn{B^\circ}{s'},
\inn{A^\circ}{s'}$, and under $f\mapsto\ip\cdot f$ the duals of $A^\circ,B^\circ$ and their inner forms are
$B,A$ and theirs. Both maps are linear bijections, so \cref{lem:couple-facts}(a) gives the four
comparisons.

(iii) The functions $V^\circ_n$ above satisfy (iii). The subadditivity holds with equality before the
supremum over $U$. For $V^\circ_1$ fix $U$ and $L\nu=(b_w(\nu)/\omega_w)_w$. Each node lies in one
block, so $\sum_w\omega_w\nrm{(L\nu)_w}\le2A^\circ(\nu)$; and $\Phi_w\nu=b_w(\nu)+\sum_c\Phi_c\nu\circ
P_{cw}$ over the child tops $c$ gives $\nrm{b_w(\nu)}\le(1+2(\omega_w-1))B^\circ(\nu)$, so
$\max_w\nrm{(L\nu)_w}\le2B^\circ(\nu)$. Hence $W_r(A_\omega,B_\infty)(L\mu)\le2\Wc r(\mu)$, and
\cref{lem:couple-facts}(b) with weights $\omega_w$ gives the bound $2^{1/r}\cdot2\Wc r(\mu)\le4\Wc r(\mu)$.

For the $K$-estimate, the identification of duals in the proof of (ii) at $s=r'$ and \cref{lem:couple-facts}(a) give
$K(t,M)=\sup\{\sum_i\ip{M_i}{F_i}:\inn B{r'}(F)\le1,\ \inn A{r'}(F)\le t\}$. Fix such $F$, put $q=r'$
and $b_{uv}(F)=(b_{uv}(F_i))_i$ with the norm of $\ell_q^n(X_v)$. By the path formula and
disjointness, $\sum_{\mathcal D}\nrm{b_{uv}(F)}\le2\inn Aq(F)\le2t$, so for $j=0,1,\dots$ a disjoint
family of pairs with $\nrm{b_{uv}(F)}>2^{-j}$ has fewer than $2t2^j$ members, and
\cref{prop:paths}(iv) gives $N_j$ with $\#N_j<2t2^j$ meeting all their segments. For $k=0,1,\dots$
let $U_k=\bigcup_{j<k}N_j$, so $\#U_k\le2t2^k$, and
let $F^{(k)}_i(v)=P_{vw}F_i(w)$ if the top $w$ of $v$ for $U_k$ lies in $U_k$, and $0$ otherwise.
As in the proof of \cref{prop:paths}(iii), $F(v)-F^{(k)}(v)$ is a segment difference along a
segment avoiding $U_k$, so $\nrm{F(v)-F^{(k)}(v)}\le2\cdot2^{-k}$ (for $k=0$ use $\inn Bq(F)\le1$).

Let $e=F^{(k+1)}-F^{(k)}$ and $W=U_{k+1}$. Since $U_k\subseteq W$, $e$ propagates exactly inside the
blocks of $W$ and vanishes at the unmarked roots, and $e(w)=F(w)-F^{(k)}(w)$ for $w\in W$. Thus, with
$z_w=\nrm{(\nrm{b_w(M_i)})_i}_r$ and H\"older,
$\sum_i\ip{M_i}{e_i}=\sum_{w\in W}\sum_ib_w(M_i)(e_i(w))\le2\cdot2^{-k}\sum_{w\in W}z_w$. Each child
top charged to a member of $W$ is itself a member of $W$ and has only one parent block, so
$\sum_{w\in W}\omega_w\le2\#W\le8t2^k$, and the weighted H\"older inequality gives
$\sum_{W}z_w=\sum_W\omega_w(z_w/\omega_w)\le(8t2^k)^{1-1/r}V^\circ_n(M)$. The $k$-th stage is
therefore at most $2\cdot8^{1-1/r}t^{1-1/r}V^\circ_n(M)2^{-k/r}$. Since $F^{(0)}=0$,
\[
\sum_i\ip{M_i}{F_i}\le2\cdot2^{-m}\sum_{i,v}\nrm{M_i(v)}+\frac{2\cdot8^{1-1/r}}{1-2^{-1/r}}\,
t^{1-1/r}V^\circ_n(M)
\]
for every $m\in\N$, and $m\to\infty$ gives the estimate.
\end{proof}

\begin{proposition}\label{prop:mixed}
Consider a normed forest with transfer bound $2$, $n\in\N$, $F\in(\prod_vX_v)^n$ and
$M\in(\prod_vX_v^*)^n$.
\begin{enumerate}[label=(\roman*)]
\item If $1<r<p$, then $\inn{W_p}r(F)\le\cst0{r,p}(\sum_iW_p(F_i)^r)^{1/r}$ and
  $\inn{\Wc p}r(M)\le\cst\circ{r,p}(\sum_i\Wc p(M_i)^r)^{1/r}$.
\item If $1<p<s$, then $(\sum_iW_p(F_i)^s)^{1/s}\le3\cst\circ{s',p'}\kap p\inn{W_p}s(F)$ and
  $(\sum_i\Wc p(M_i)^s)^{1/s}\le3\cst0{s',p'}\kap p\inn{\Wc p}s(M)$.
\item (Euclidean extension.) If $d,m,n\in\N$, $1\le r\le s$, $T\in\R^{n\times m}$,
  $\nrm{T\alpha}_s\le c\nrm\alpha_r$ for all $\alpha\in\R^m$ and $x_1,\dots,x_m\in\ell_2^d$, then
  $(\sum_i\nrm{\sum_jT_{ij}x_j}^s)^{1/s}\le c(\sum_j\nrm{x_j}^r)^{1/r}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We prove the first inequality for a constant $c\ge0$ in place of $4$ in \cref{prop:paths}(iii),
with $16\kap r$ replaced by $4c\kap r$ in $\cst0{r,p}$; $c=4$ gives it, and the same argument for
$A^\circ,B^\circ$ with $c=c_r$ gives the second, since the constant of \cref{prop:blocks}(iii) is
at most $c_r$. By \cref{lem:couple-facts}(a), $F_i=\sum_{j\in S}g_{ij}$ over
a common finite $S$ with $J_p(S,g_{i\bullet})\le3W_p(F_i)$. Let $a_{ij}=2^{-j(1-1/p)}J(2^j,g_{ij})$,
$u_j=(\sum_ia_{ij}^r)^{1/r}$ and $G_j=(g_{ij})_i$; Minkowski's inequality in $\ell_{p/r}$ gives
$\nrm u_p\le3(\sum_iW_p(F_i)^r)^{1/r}$. With $K=K_{\inn Ar,\inn Br}$, subadditivity gives
$K(2^l,F)\le\sum_jK(2^l,G_j)$. For $j\ge l$,
$K(2^l,G_j)\le2^l\inn Br(G_j)\le2^l(\sum_iB(g_{ij})^r)^{1/r}$ gives
$2^{-l(1-1/p)}K(2^l,G_j)\le2^{-(j-l)/p}u_j$. For $j<l$, \cref{prop:paths}(iii) and
$W_r(g_{ij})\le\kap r2^{-j(1-1/r)}J(2^j,g_{ij})$ give
$K(2^l,G_j)\le c2^{l(1-1/r)}(\sum_iV_1(g_{ij})^r)^{1/r}\le4c\kap r2^{(l-j)(1-1/r)}(\sum_iJ(2^j,g_{ij})^r)^{1/r}$,
that is $2^{-l(1-1/p)}K(2^l,G_j)\le4c\kap r2^{-(l-j)(1/r-1/p)}u_j$. Minkowski's inequality for the
translates bounds $\inn{W_p}r(F)$ by $\nrm u_p$ times
$(1-2^{-1/p})^{-1}+4c\kap r/(2^{1/r-1/p}-1)$.

(ii) For each $i$ choose a linear $\ell_i$ with $\ell_i\le W_p$ pointwise and $\ell_i(F_i)=W_p(F_i)$, write $\ell_i=\ip{\mu_i}\cdot$,
so $\Wc{p'}(\mu_i)\le\kap p$ by \cref{prop:blocks}(ii), and choose $\beta_i\ge0$ with
$\nrm\beta_{s'}\le1$ and $\sum_i\beta_iW_p(F_i)=(\sum_iW_p(F_i)^s)^{1/s}$. Since $1<s'<p'$, the
third comparison of \cref{prop:blocks}(ii) and (i) give
\[
\Bigl(\sum_iW_p(F_i)^s\Bigr)^{1/s}=\sum_i\ip{\beta_i\mu_i}{F_i}\le3\inn{\Wc{p'}}{s'}(\beta\mu)\inn{W_p}s(F)
\le3\cst\circ{s',p'}\kap p\inn{W_p}s(F).
\]
The second inequality follows in the same way from the second and fourth comparisons and the first
inequality of (i).

(iii) If $m=0$ or $d=0$ there is nothing to prove, and otherwise $\alpha=(1,\dots,1)$ gives $c\ge0$.
For $y$ uniform on the unit ball of $\ell_2^d$, rotation invariance gives
$\mathbb E\abs{\ip zy}^s=\gamma\nrm z^s$ with $0<\gamma<\infty$. The hypothesis at
$\alpha_j=\ip{x_j}y$ and Minkowski's inequality in $L_{s/r}$ give
$\gamma\sum_i\nrm{\sum_jT_{ij}x_j}^s\le c^s\,\mathbb E(\sum_j\abs{\ip{x_j}y}^r)^{s/r}
\le\gamma c^s(\sum_j\nrm{x_j}^r)^{s/r}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:forest}(1) and (2)]
Consider a Hilbert forest with transfer bound $2$ and $1<r<p<s$, and let $T\in\R^{n\times m}$, $c$
and $x\in(\prod_vX_v)^m$ be as in $\Mt_{r,s}$. If $m=0$ both sides vanish; otherwise $c\ge0$. Since $\Delta_v$ commutes with $T$, \cref{prop:mixed}(iii) at every node
gives $\inn As(Tx)\le c\inn Ar(x)$ and $\inn Bs(Tx)\le c\inn Br(x)$, hence $K_{\inn As,\inn Bs}(t,Tx)\le
cK_{\inn Ar,\inn Br}(t,x)$ and $\inn{W_p}s(Tx)\le c\inn{W_p}r(x)$. By \cref{prop:mixed}(ii) and (i),
\[
\Bigl(\sum_iW_p((Tx)_i)^s\Bigr)^{1/s}\le3\cst\circ{s',p'}\kap p\,c\inn{W_p}r(x)
\le3\kap p\cst\circ{s',p'}\cst0{r,p}\,c\Bigl(\sum_jW_p(x_j)^r\Bigr)^{1/r},
\]
which is (1). The same chain for dual families, where $\Phi_u$ commutes with $T$ and
$(\ell_2^d)^*$ is isometric to $\ell_2^d$, gives (2).
\end{proof}

\section{The critical exponent and Euclidean subquotients}\label{sec:critical}


This section completes the proof of \cref{thm:forest}. \Cref{lem:signs,lem:permanence} collect the
sign and permanence estimates used here and in \cref{sec:targets}. At the exponent $2$ the geometric
decay of the off-diagonal columns in the proof of \cref{prop:mixed} disappears, and a window of
$\lfloor\log_2n\rfloor+2$ middle columns is estimated together at the cost $h_n$. \Cref{prop:euclid}
converts orthogonal estimates into quadratic forms.

For a norm function $N$ on $V$ and subspaces $Z\subseteq Y$ of $V$ write $N_{Y/Z}$ for the quotient
norm $N_{Y/Z}(x)=\inf\{N(y):y\in Y,\ y+Z=x\}$ on $Y/Z$.

\begin{lemma}\label{lem:signs}
Let $Z$ be a normed space and $K\in\R$. For $1\le a\le2$, $\Mt_{a,2}(Z;K)$ and $\Mt_{a,4}(Z;K)$ give
the type-$a$ constants $K$ and $3^{1/4}K$; for $b\ge2$, $\Mt_{2,b}(Z;K)$ and $\Mt_{4/3,b}(Z;K)$ give
the cotype-$b$ constants $K$ and $3^{1/4}K$.
\end{lemma}

\begin{proof}
Let $n\in\N$, $x\in Z^n$, $m=2^n$, and for $q=2,4$ let $S_q\in\R^{m\times n}$ have the rows
$m^{-1/q}\epsilon$, $\epsilon\in\{-1,1\}^n$. Since $\sum_\epsilon(\sum_i\epsilon_i\alpha_i)^2=m\sum_i\alpha_i^2$
and, as only even multiplicities survive, $\sum_\epsilon(\sum_i\epsilon_i\alpha_i)^4\le3m(\sum_i\alpha_i^2)^2$,
we have $\nrm{S_2\alpha}_2=\nrm\alpha_2\le\nrm\alpha_a$ and $\nrm{S_4\alpha}_4\le3^{1/4}\nrm\alpha_2\le
3^{1/4}\nrm\alpha_a$ for $1\le a\le2$. The outputs of $S_q$ on $x$ are $m^{-1/q}\sum_i\epsilon_ix_i$, so
$\Mt_{a,q}(Z;K)$ bounds $(m^{-1}\sum_\epsilon\nrm{\sum_i\epsilon_ix_i}^q)^{1/q}$ by $K$, respectively
$3^{1/4}K$, times $(\sum_i\nrm{x_i}^a)^{1/a}$; for $q=2$ the left side is $\rad(x)$, and for $q=4$ it
dominates $\rad(x)$ by monotonicity of normalised moments. For cotype, the transpose $S_q^\top$ has
norm at most $1$, respectively $3^{1/4}$, from $\ell_{q'}^m$ to $\ell_2^n$, hence to $\ell_b^n$ for
$b\ge2$. Put $y_\epsilon=m^{-1/q'}\sum_i\epsilon_ix_i$. Since $\sum_\epsilon\epsilon_i\epsilon_j=m$ for
$i=j$ and $0$ otherwise, $S_q^\top y=x$, and
$(\sum_\epsilon\nrm{y_\epsilon}^{q'})^{1/q'}=(m^{-1}\sum_\epsilon\nrm{\sum_i\epsilon_ix_i}^{q'})^{1/q'}\le\rad(x)$
as $q'\le2$. Thus $\Mt_{q',b}(Z;K)$ applied to $S_q^\top$ and $y$ gives the cotype constants.
\end{proof}

\begin{lemma}\label{lem:permanence}
Let $r,s,K\in\R$ and $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every set $I$, ultrafilter $\mathcal U$ on $I$ and Banach spaces $Z_i$, $i\in I$, there are a
Banach space $Y$ and a map $J\colon\prod_iZ_i\to Y$ with $J(x-y)=Jx-Jy$ and
$\lim_{\mathcal U}\nrm{x_i}=\nrm{Jx}$ for bounded $x,y$, such that $\Mt_{r,s}(Z_i;K)$ for all $i$
implies $\Mt_{r,s}(Y;K)$ when $r,s\ge1$, and $\Ot_n(Z_i;K)$ for all $i$ implies $\Ot_n(Y;K)$.
\item $\Mt_{r,s}(Z;K)$ and $\Ot_n(Z;K)$ pass from a normed space $Z$ to its subspaces. If $Z$ is a
finite-dimensional normed space and $r,s>1$, then $\Mt_{s',r'}(Z;K)$ implies $\Mt_{r,s}(Z^*;K)$, and
$\Ot_n(Z;K)$ holds if and only if $\Ot_n(Z^*;K)$. If $N$ is a norm function on a finite-dimensional
space $V$ and $Z\subseteq Y$, then $\Mt_{r,s}(N;K)$ implies $\Mt_{r,s}(N_{Y/Z};K)$ when $r,s\ge1$,
and $\Ot_n(N;K)$ implies $\Ot_n(N_{Y/Z};K)$; if $r,s>1$, $\Mt_{s',r'}(N;K)$ implies
$\Mt_{r,s}(N^*;K)$, and $\Ot_n(N;K)$ holds if and only if $\Ot_n(N^*;K)$.
\item Let $E_j$, $j\in J$, be normed spaces and $R=(\bigoplus_jE_j)_2$. A common $\Ot_n(\cdot\,;K)$,
a common type-$a$ constant with $1\le a\le2$ and a common cotype-$b$ constant with $b\ge2$ pass to
$R$, each inclusion $E_j\to R$ is isometric, and if $J$ is countable and every $E_j$ is
finite-dimensional, then $R$ is separable and reflexive.
\item For a Hilbert forest with transfer bound $2$ let $Z\subseteq Y$ be
subspaces of the space of families (for $W_p$) or of dual families (for $\Wc p$ and $\Ws p$), and
let $F$ be a subspace of $Y/Z$. On $F$ the quotient norms satisfy $\Mt_{r,s}((W_p)_{Y/Z};\cst0{r,p,s})$
and $\Mt_{r,s}((\Wc p)_{Y/Z};\cst\circ{r,p,s})$ for $1<r<p<s$, and
$\Mt_{a,b}((\Ws p)_{Y/Z};\cst0{b',p,a'})$ for $p>1$ and $1<a<p'<b$. The spaces of families with $W_2$
and of dual families with $\Wc2$ and with $\Ws2$, and each such $F$ normed by the quotient norm of
$W_2$, $\Wc2$ or $\Ws2$, are normed spaces with type $a$ and cotype $b$ for all $1\le a<2<b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Y$ be the space of bounded sections modulo the closed subspace on which
$\lim_{\mathcal U}\nrm{x_i}=0$, normed by this limit; let $Jx$ be the class of $x$ for bounded $x$
and $Jx=0$ for unbounded $x$. All asserted identities concern bounded sections, and finite
inequalities pass to the limit. (b) For duals, pair the outputs with norming vectors weighted by
H\"older-dual coefficients and move the matrix to the other side, where its transpose has the same
norm between the conjugate exponents; the converse orthogonal implication pairs in the other order.
For quotients, the infimum defining $N_{Y/Z}$ is attained since $V$ is finite-dimensional, and
combinations of attaining representatives represent the outputs. (c) Interchange finite square sums
with the coordinate sums and use Minkowski in the exponents $2/a$ and $b/2$; functionals on $R$ are
square-summable sequences of coordinate functionals, and rational combinations from countable dense
sets are dense. (d) The matrix estimates of \cref{thm:forest}(1) to (3) pass to the quotient norms
by (b) and to $F$ by restriction; the proof of \cref{thm:forest}(3), given next, uses only (b). For
$1<a<2<b$, the estimates $\Mt_{a,4}$ and $\Mt_{4/3,b}$ at $p=2$, given by (1) to (3) and by their
subquotient forms, yield type $a$ and cotype $b$ by \cref{lem:signs}. Type $1$ with constant $1$
follows from the triangle inequality.
\end{proof}

\begin{proof}[Proof of \cref{thm:forest}(3)]
For a Hilbert forest with transfer bound $2$, $p>1$ and $1<a<p'<b$ we have $1<b'<p<a'$, so
\cref{thm:forest}(1) yields $\Mt_{b',a'}(W_p;\cst0{b',p,a'})$. \Cref{lem:permanence}(b), applied to
the norm function $W_p$ on the finite-dimensional space of families, turns it into $\Mt_{a,b}$ for
the dual norm of $W_p$, which is $\Ws p$ under the linear bijection $\mu\mapsto\ip\mu\cdot$.
\end{proof}

For norm functions $A,B$ on a finite-dimensional vector space $E$ write $K_{A,B}$, $J_{A,B}$ and $W_{A,B}$ for the
functions $K$, $J$ and $W_2$ of the couple $(A,B)$ (\cref{def:couple}), so that
$W_{A,B}(x)=(\sum_{l\in\Z}(2^{-l/2}K_{A,B}(2^l,x))^2)^{1/2}$, and put $\rho=2^{-1/2}$.

\begin{proof}[Proof of \cref{thm:forest}(4), (5), (7) and (8)]
\emph{An abstract estimate.} Let $n\ge1$, let $A_n,B_n$ be norm functions on $E^n$, let $c\ge0$,
and let $V_1\ge0$ on $E$ and $V_n$ on $E^n$ satisfy, for all $F\in E^n$, $f\in E$ and $t>0$,
\begin{equation}\label{eq:crit-hyp}
\begin{gathered}
B_n(F)\le\Bigl(\sum_iB(F_i)^2\Bigr)^{1/2},\qquad A_n(F)\le\sum_iA(F_i),\qquad
V_1(f)\le4W_{A,B}(f),\\
K_{A_n,B_n}(t,F)\le ct^{1/2}V_n(F),\qquad V_n(F)\le\Bigl(\sum_iV_1(F_i)^2\Bigr)^{1/2}.
\end{gathered}
\end{equation}
With $L=\lfloor\log_2n\rfloor+1$ we show
\begin{equation}\label{eq:crit-abs}
W_{A_n,B_n}(F)\le3\bigl(2(1+\sqrt2)+4c\kap2\sqrt{L+1}\bigr)\Bigl(\sum_iW_{A,B}(F_i)^2\Bigr)^{1/2}.
\end{equation}
By the decomposition estimate of \cref{lem:couple-facts}(a) at $p=2$, applied to each $F_i$ and
extended by zero to a common finite set $S\subset\Z$, we have $F_i=\sum_{j\in S}g_{ij}$ with
$(\sum_j\alpha_{ij}^2)^{1/2}\le3W_{A,B}(F_i)$, where
$\alpha_{ij}=2^{-j/2}J_{A,B}(2^j,g_{ij})=\max(2^{-j/2}A(g_{ij}),2^{j/2}B(g_{ij}))$. Put
$u_j=(\sum_i\alpha_{ij}^2)^{1/2}$ and $G_j=(g_{ij})_i\in E^n$; then $F=\sum_jG_j$ and
$\nrm u_2\le3(\sum_iW_{A,B}(F_i)^2)^{1/2}$. Fix $l\in\Z$ and split $F$ into the window
$M_l=\sum_{l-L\le j\le l}G_j$ and the remaining columns; $K_{A_n,B_n}(2^l,\cdot)$ is subadditive.
For $j>l$, $K_{A_n,B_n}(2^l,G_j)\le2^lB_n(G_j)\le2^{l-j/2}u_j$. For $j<l-L$,
$K_{A_n,B_n}(2^l,G_j)\le A_n(G_j)\le\sum_iA(g_{ij})\le2^{j/2}\sum_i\alpha_{ij}\le2^{j/2}\sqrt n\,u_j$
by Cauchy--Schwarz. In the window, \eqref{eq:crit-hyp} and the first estimate of
\cref{lem:couple-facts}(a) give
$V_1(\sum_{l-L\le j\le l}g_{ij})\le4\kap2(\sum_{l-L\le j\le l}\alpha_{ij}^2)^{1/2}$. Hence
\begin{equation}\label{eq:crit-split}
2^{-l/2}K_{A_n,B_n}(2^l,F)\le\sum_jk(j-l)u_j+4c\kap2\Bigl(\sum_j\chi(j-l)u_j^2\Bigr)^{1/2},
\end{equation}
where $k(m)=\rho^m$ for $m\ge1$, $k(m)=\sqrt n\,\rho^{-m}$ for $m\le-L-1$, $k(m)=0$ otherwise,
and $\chi$ is the indicator of $[-L,0]$. Take the $\ell_2$ norm in $l$; by Minkowski and
Young's inequality the first term contributes at most $\nrm k_1\nrm u_2$, and
$\nrm k_1=\rho/(1-\rho)+\sqrt n\,\rho^{L+1}/(1-\rho)=(1+\sqrt2)(1+\sqrt n\,\rho^L)\le2(1+\sqrt2)$
because $n<2^L$. Each column lies in $L+1$ windows, so the square of the second term sums to
$(4c\kap2)^2(L+1)\nrm u_2^2$. This proves \eqref{eq:crit-abs}.

\emph{Upper estimates.} For a forest with transfer bound $2$ apply \eqref{eq:crit-abs} to the couple
$(A,B)$ with $A_n=\inn A2$, $B_n=\inn B2$ and the variation of \cref{prop:paths} at $r=2$, $c=4$,
and to $(A^\circ,B^\circ)$ with $\inn{A^\circ}2$, $\inn{B^\circ}2$ and the variation of
\cref{prop:blocks}, with $c=c_2$, which is at least the constant of \cref{prop:blocks}(iii); the
first two inequalities of \eqref{eq:crit-hyp} hold because a
maximum over nodes of square sums is at most the square sum of maxima and
$(\sum_i\nrm{y_i}^2)^{1/2}\le\sum_i\nrm{y_i}$. Since $\lfloor\log_2n\rfloor\le\log_2(n+1)$ and
$1\le\log_2(n+1)$, we have $L+1\le3h_n^2$ and $1\le h_n$, so the constant in \eqref{eq:crit-abs}
is at most $3(2(1+\sqrt2)+4c\kap2\sqrt3)h_n$. Here $\kap2=(2+\sqrt2)+(1+\sqrt2)=3+2\sqrt2$,
$c_2=2\sqrt{10}(2+\sqrt2)$ and $(2+\sqrt2)(3+2\sqrt2)=10+7\sqrt2$, and with $\sqrt2\le1.41422$,
$\sqrt3\le1.73206$, $\sqrt{10}\le3.16228$,
\begin{equation}\label{eq:crit-num}
3\bigl(2(1+\sqrt2)+16\kap2\sqrt3\bigr)\le500,\qquad
3\bigl(2(1+\sqrt2)+8\sqrt{30}(10+7\sqrt2)\bigr)\le2631.
\end{equation}
This is the upper half of (4) and of (7). For a forest with transfer bound $2$, the constant
$2\cdot8^{1/2}/(1-2^{-1/2})=8(1+\sqrt2)$ of \cref{prop:blocks}(iii) at $r=2$ in place of $c_2$
gives $4c\kap2=32(7+5\sqrt2)$, and hence
$\inn{\Wc2}2(M)\le2355\,h_n(\sum_i\Wc2(M_i)^2)^{1/2}$ for every $n\ge1$ and $M\in(\prod_vX_v^*)^n$.

\emph{Lower estimates.} The argument of the proof of \cref{prop:mixed}(ii), at $p=s=2$, with the
upper half of (7) in place of \cref{prop:mixed}(i) and $\Wc2(\mu_i)\le\kap2\Ws2(\mu_i)\le\kap2$
for the norming dual families (\cref{prop:blocks}(ii)), gives
$(\sum_iW_2(F_i)^2)^{1/2}\le3\cdot2631\,\kap2h_n\inn{W_2}2(F)$, and $3\cdot2631\,\kap2\le46100$.
With the two couples exchanged, the upper half of (4) and $3\cdot500\,\kap2\le8743$ give the lower
half of (7).

\emph{Orthogonal matrices.} Let the nodes be Euclidean, $U$ an orthogonal $n\times n$ matrix and $x$
an $n$-tuple of families. Since $\nrm{U\alpha}_2=\nrm\alpha_2$, \cref{prop:mixed}(iii) at every node,
as in the proof of \cref{thm:forest}(1) and (2), with $r=s=2$ and $c=1$ gives
$\inn{W_2}2(Ux)\le\inn{W_2}2(x)$. By (4),
\[
\Bigl(\sum_iW_2((Ux)_i)^2\Bigr)^{1/2}\le46100h_n\inn{W_2}2(Ux)\le500\cdot46100\,h_n^2
\Bigl(\sum_jW_2(x_j)^2\Bigr)^{1/2},
\]
and $500\cdot46100\le2.31\cdot10^7$, $h_n^2=\log_2(n+1)$; this is the first part of (5). The
same computation with (7) and $2631\cdot8743\le2.31\cdot10^7$ gives (8). $\Ws2$ is the
dual norm of $W_2$ composed with the pairing, a linear bijection from dual families onto the dual
of the family space. By \cref{lem:permanence}(b), $\Ot_n(W_2;K)$ holds if and only if the dual norm
satisfies it, and an orthogonal estimate is preserved by composition with a linear map and
reflected by a surjective one. This gives the equivalence in (5) for every real $K$.
\end{proof}

Kwapie\'n \cite{kwapien1972} characterises the spaces isomorphic to Hilbert spaces by orthogonal
series with vector-valued coefficients.

\begin{proposition}\label{prop:euclid}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a finite-dimensional normed space with $d=\finrank F\ge1$, and let $D<D'$ be real
numbers with $\Ot_{d^2+1}(F;D)$. Then there is a linear map $L\colon F\to\ell_2^d$ with
$\nrm x\le\nrm{Lx}\le D'\nrm x$ for all $x\in F$.
\item Let $Z$ be a normed space and $c_0>0$ with $\Ot_N(Z;c_0\log_2(N+1))$ for every $N\ge1$. Then
$\Ep_Z(n,2c_0\log_2(n+1))$ for every $n\ge1$.
\item Let $N$ be a norm function on a finite-dimensional vector space $V$ with $d=\finrank V\ge1$,
and $c_0>0$ with $\Ot_m(N;c_0\log_2(m+1))$ for every $m\ge1$. Then there is a linear map
$L\colon V\to\ell_2^d$ with $N(x)\le\nrm{Lx}\le2c_0\log_2(d+1)N(x)$ for all $x\in V$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In coordinates put $Q(x)=(x_ax_b)_{a,b}\in\R^{d\times d}$. Since
$\varphi(x)^2=\sum_{a,b}x_ax_b\varphi(e_a)\varphi(e_b)$, families $x,y\in F^N$ with
$\sum_iQ(x_i)=\sum_iQ(y_i)$ have evaluation maps $\varphi\mapsto(\varphi(x_i))_i$ and
$\varphi\mapsto(\varphi(y_i))_i$ from $F^*$ to $\ell_2^N$ of equal norm at every $\varphi$; the
second is the first followed by an isometry of its range, extended to $\ell_2^N$, so
$y=Ux$ for an orthogonal $U$, and $\Ot_N(F;D)$ gives $\sum_i\nrm{y_i}^2\le D^2\sum_i\nrm{x_i}^2$.
Any finite family can be replaced by one of length $d^2+1$ with the same sum of $Q$ and of
squared norms: normalise by the total $t$, write $t^{-1}\sum_iQ(x_i)$ as a convex combination
$\sum_j\lambda_jQ(u_j)$ of at most $d^2+1$ points $Q(u_j)$, $\nrm{u_j}=1$, by Carath\'eodory's theorem, and put
$x'_j=(t\lambda_j)^{1/2}u_j$ (take $x'=0$ if $t=0$). Hence $\sum_i\nrm{x_i}^2\le D^2\sum_k\nrm{y_k}^2$
for all finite families with $\sum_iQ(x_i)=\sum_kQ(y_k)$. Testing $\Ot_{d^2+1}(F;D)$ with the
identity gives $D\ge1$. The compact convex hull of the points $(Q(x),-1)$ and $(-Q(y),D'^2)$,
$\nrm x=\nrm y=1$, does not contain $0$: a convex combination equal to $0$ with weights $w_j$
on the two kinds gives families $(w_j^{1/2}x_j)$, $(w_j^{1/2}y_j)$ with equal sums of $Q$ and
$\sum w_j=D'^2\sum w_k\le D^2\sum w_k$, where $\sum w_k>0$ since all weights sum to $1$; this
contradicts $D<D'$. Strict separation gives a linear $\psi$ negative on both families. With
$c=-\psi(0,1)$ and $q(x)=-\psi(Q(x),0)$ we get $c<q(x)$, $q(y)<D'^2c$ on unit vectors, so $c>0$
and $c\nrm x^2\le q(x)\le D'^2c\nrm x^2$; $L$ is the coordinate map of an orthonormal basis of the
positive definite form $q/c$.
(b) A subspace $F$ with $1\le d=\finrank F\le n$ inherits $\Ot_{d^2+1}(F;c_0\log_2(d^2+2))$, and
$d^2+2<(d+1)^2$ gives the strict inequality $c_0\log_2(d^2+2)<2c_0\log_2(d+1)\le2c_0\log_2(n+1)$
needed in (a). (c) As in (b), apply (a) to $V$ normed by $N$ with $D'=2c_0\log_2(d+1)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:forest}(6) and (9)]
Let $N$ be one of $W_2$, $\Ws2$, $\Wc2$ for a Hilbert forest with transfer bound $2$.
Each is a norm function: $\Ws2$ because it is the dual norm composed with the pairing bijection. By
(5) and (8), $\Ot_m(N;2.31\cdot10^7\log_2(m+1))$ for every $m\ge1$. Let $Z\subseteq Y$ be subspaces
and $F$ a subspace of $Y/Z$ with $\finrank F\ge1$. The quotient norm is a norm function: it is
subadditive and homogeneous by choosing representatives, and if it vanishes at $y+Z$ there are
$y_k\in y+Z$ with $N(y_k)\to0$, so $y\in Z$ because $Z$ is closed. By \cref{lem:permanence}(b), the
orthogonal estimates pass to the quotient norm and to its restriction to $F$. \Cref{prop:euclid}(c)
with $c_0=2.31\cdot10^7$ gives the factor $4.62\cdot10^7\log_2(d+1)$.
\end{proof}

\section{Horizontal jets and finite models}\label{sec:jets}


Let $x\ne y$ be points of a Carnot group with $100^{-k}\le\dcc(x,y)<100^{1-k}$. For a bump $\psi$
with $\psi(0)=1$ supported in the unit ball, $100^{-k}\psi(\dil{100^k}(x^{-1}\bmul\cdot))$ separates
$x$ from $y$ with loss $100$, and its horizontal gradient is a dilated translate of one function.
We write such gradients as families on a forest of nets of mesh $100^{-j}$ whose edges transport
horizontal jets, with $A$ bounded and $B$ controlling the Lipschitz constant
(\cref{prop:finite-models}, used in \cref{sec:targets}).

Throughout, $\sigma$ is a stratification of step $s$ of a finite-dimensional real Lie algebra $\g$,
$Q$ is its homogeneous dimension, $m=\dim\lay1$, and $\dil r$ is the linear map equal to $r^j$ on
$\lay j$ for $1\le j\le s$. For $n\in\N$, $x\bmul_ny$ denotes the product of \cref{def:strat}
truncated at degree $n$ in place of $s$, so that $\bmul=\bmul_s$. Let $\theta\colon\g\to\ell_2^{\dim\g}$ be the linear isomorphism given
by a fixed basis of $\g$, and transport $\bmul$, $\dcc$ and $\dil r$ by $\theta$,
writing $x\cdot y$, $d(x,y)$ and again $\dil r$. Let $e_1,\dots,e_m$ be the images under $\theta$ of
a fixed orthonormal basis of $(\lay1,\ip\cdot\cdot_\sigma)$, and
$\bar v=\sum_iv_ie_i$ for $v\in\R^m$. These identifications are made once.

\begin{proposition}\label{prop:stratified}
\begin{enumerate}[label=(\alph*)]
\item For all $x,y,z\in\g$ and $r\in\R$: $(x\bmul y)\bmul z=x\bmul(y\bmul z)$,
$\dil r(x\bmul_ny)=\dil rx\bmul_n\dil ry$ for $n\in\N$, $\det\dil r=r^Q$ and $\dcc(x,x)=0$.
\item If $s\ge1$, then $0\bmul x=x\bmul0=x$, $x\bmul(-x)=(-x)\bmul x=0$,
$\dcc(z\bmul x,z\bmul y)=\dcc(x,y)$ and, for $r>0$, $\dcc(\dil rx,\dil ry)=r\,\dcc(x,y)$.
\item If $s\ge2$, then every $y\in\g$ equals $(\cdots((0\bmul v_1)\bmul v_2)\cdots)\bmul v_N$ for
some $v_1,\dots,v_N\in\lay1$; $\dcc$ is symmetric, satisfies the triangle inequality and is positive
off the diagonal; $d$ is continuous on $\ell_2^{\dim\g}\times\ell_2^{\dim\g}$; the set
$\{y:d(x,y)\le R\}$ is compact for every $x$ and every $R>0$; and $y\mapsto x\cdot y$ and
$y\mapsto y\cdot x$ preserve Lebesgue measure.
\item If $s=1$, there are $h\ge1$ and $f\colon\g\to\ell_2^h$ with $\dcc(x,y)=\nrm{f(x)-f(y)}$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{The group law.} Let $D$ be the linear map equal to $j$ on $\lay j$. Generation and the
Jacobi identity give $[\lay i,\lay j]\subseteq\lay{i+j}$, with $\lay j=0$ for $j>s$, so $D$ is a
derivation and $\rho(x)(a,y)=(0,[x,y]-aDx)$ defines a Lie algebra homomorphism $\rho$ from $\g$ to
the linear maps of $\R\times\g$, injective as $\rho(x)(1,0)=(0,-Dx)$. Each $\rho(x)$ maps
$\R\times\g$ into $0\times\g$ and raises the filtration of $0\times\g$ by layers, so every product
of $s+1$ such maps vanishes. In the free associative algebra over $\R$ on two letters $X,Y$ let
$E=\sum X^pY^q/(p!\,q!)$ over $0\le p,q\le s$ with $p+q>0$, and
$\ell=\sum_{n<s}(-1)^nE^{n+1}/(n+1)$. Let each letter act on finite combinations of pairs of
words in three ways: by prepending it to the left word, by prepending it to the right word, or by
the sum of these two maps, each map sending a pair of total length $s$ or more to $0$. The first two
actions commute, and as $1+E$ is a product of exponentials of letters, the image of $\ell$ under the
third action is the sum of its images under the first two, so $\ell$ is primitive up to length $s$. The Dynkin--Specht--Wever argument then
shows that the right-normed bracketing $w_1\cdots w_d\mapsto[w_1,[w_2,\dots,w_d]]$ multiplies the
degree $d$ component $\ell_d$ by $d$ for $d\le s$, so $\sum_{d\le s}\ell_d$ is the Dynkin expression
$X\bmul_sY$ of \cref{def:strat}. Evaluated at elements $a,b$ of an associative algebra in which
every product of $s+1$ factors $a$ or $b$ vanishes, this gives $\exp a\exp b=\exp(a\bmul_sb)$ for the
truncated exponentials. For $a=\rho(x)$, $b=\rho(y)$, as $\rho$ preserves the Dynkin expression,
$\exp\rho(x\bmul y)=\exp\rho(x)\exp\rho(y)$; the exponential is injective on nilpotent maps, with
inverse the logarithm, and $\rho$ is injective, so associativity follows from that of
composition. For $s\ge1$, the formula reduces to $x+y$ when $[x,y]=0$, which gives the identity
$0$ and the inverse $-x$. The map $\dil r$ preserves brackets, hence every $\bmul_n$, and has
determinant $r^Q$; $\dcc(x,x)=0$ by the empty list. Lists from $x$ to $y$ are lists from $z\bmul x$
to $z\bmul y$, and $\dil r$ maps lists to lists, multiplying lengths by $r$; this gives (b).

\paragraph{Generation and the layer bounds.} Let $s\ge2$. A group commutator of elements of weights
$i$ and $j$ equals their bracket modulo layers of weight above $i+j$, so an iterated group
commutator of horizontal vectors is their right-normed bracket modulo higher layers. As these
brackets span the layers, every $y$ whose components below layer $j$ vanish differs from a
horizontal product by an element whose components up to layer $j$ vanish; correcting layer by layer
writes $y$ as a horizontal product. Reversing a list and negating its vectors gives symmetry, and
concatenation gives the triangle inequality. For the lower bound let $\tau_jx$ be the sum of the
components of $x$ in the layers below $j$. The grading of brackets shows that
$x\bmul w-x-(\tau_jx\bmul w-\tau_jx)$ has no component in $\lay j$. By induction on $j$, the
truncations $\tau_j$ of the partial products of a horizontal list of total length at most $1$ are
bounded, so a bound $\nrm{z\cdot w-z}\le M\abs w$ for bounded $z,w$, from the smoothness of the
product, bounds the $\lay j$ component of such a product by a constant $C_j$. Dilation gives
$\nrm{\theta\pi_jy}\le C_j\dcc(0,y)^j$ for all $y$, where $\pi_j$ is the projection onto $\lay j$.
Hence $\dcc(0,y)=0$ only for $y=0$, and by left invariance $\dcc$ is positive off the diagonal.

\paragraph{Continuity, balls and measure.} For $n,K\in\N$ the images under the product map of the
horizontal lists of $K$ vectors and total length at most $n$ are compact, and by generation they
cover $\ell_2^{\dim\g}$. By the Baire theorem one of them has an interior point $u$. The set $W$ of
$x$ with $u\cdot x$ in that interior is a neighbourhood of $0$, and $x=u^{-1}\cdot(u\cdot x)$ gives
$d(0,x)\le2n$ on $W$. Since $d(0,x)=r\,d(0,\dil{1/r}x)$ and $\dil{1/r}x\in W$ for $x$ near $0$,
$d(0,\cdot)$ is continuous at $0$; translation and the triangle inequality give continuity of $d$.
The closed balls are closed by continuity and bounded by the layer bounds, hence compact. The
Jacobian determinant of $y\mapsto x\cdot y$ at $y$ is a continuous function $J(x,y)$ with
$J(0,0)=1$, and conjugating by $\dil r$ gives $J(\dil rx,\dil ry)=J(x,y)$ for $r\ne0$; letting
$r\to0$ gives $J=1$, and the change of variables formula gives invariance of Lebesgue measure. The
argument for right translation is the same.

For $s=1$, $\bmul$ is addition and an orthonormal basis of $\lay1=\g$ gives $f$. The Euclidean
structure of $\ell_2^{\dim\g}$ enters only through its topology and Lebesgue measure, so $\theta$
need not be orthogonal for any inner product on $\g$.
\end{proof}

Below $e_\nu$ is a unit vector of $\R^I$, and $A$, $B$, $W_p$ and the predicates $\Mt$ and $\Ot$
are those of \cref{def:forest,def:tests}.

\begin{proposition}\label{prop:finite-models}
Let $s\ge2$.
\begin{enumerate}[label=(\alph*)]
\item There is $A_\sigma>0$ such that for every finite $S\subseteq\g$ there are a Hilbert forest with
transfer bound $2$, a finite set $I$ and linear maps $a\mapsto Ra$ from $\R^I$ to the families of
the forest and $a\mapsto u_a$ from $\R^I$ to the real functions on $\g$ such that
$\abs{u_a(x)-u_a(y)}\le2B(Ra)\,\dcc(x,y)$ for all $a,x,y$, $A(Re_\nu)\le A_\sigma$ for all $\nu\in I$, and
for all $x\ne y$ in $S$ some $\nu\in I$ satisfies $\dcc(x,y)\le100\abs{u_{e_\nu}(x)-u_{e_\nu}(y)}$.
\item There is $A_0>0$ such that for every real $p>1$ and every finite $S\subseteq\g$ there are a
finite-dimensional normed space $E$ and $\phi\colon\g\to E$ with $\phi(0)=0$,
$\nrm{\phi(x)-\phi(y)}\le4\,\dcc(x,y)$ for all $x,y\in\g$,
$\dcc(x,y)\le200\,\kap pA_0\nrm{\phi(x)-\phi(y)}$ for all $x,y\in S$, and the following: for real
$r,q,K$ with $r,q>1$, if $\Mt_{q',r'}(W_p;K)$ holds for every Hilbert forest with transfer
bound $2$, then $\Mt_{r,q}(E;K)$; and for $N\in\N$ and $K\in\R$, if $\Ot_N(W_p;K)$ holds for
every Hilbert forest with transfer bound $2$, then $\Ot_N(E;K)$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Jet transport.} We construct $K\in\N$, linear maps $P(h,t)$ of $\ell_2^K$, functions
$\psi$, $g$ and $b$ on $\ell_2^{\dim\g}$, $\ell_2^{\dim\g}$ and $\ell_2^{\dim\g}\times\R$ with values in
$\R$, $\R^m$ and $\ell_2^K$, a linear $\Lambda\colon\ell_2^K\to\R^m$ and reals $C_T,C_R$ with, for
$t,t_i,\tau>0$,
\begin{gather}
\nrm{P(h,t)}\le2\ \text{if }d(0,h)\le\tfrac{100}{99},\ t\le1;\qquad
P(h_1,t_1)P(h_2,t_2)=P(h_2\cdot\dil{t_2}h_1,t_1t_2),\quad P(0,1)=I;\label{eq:jet-trans}\\
b(\zeta,\tau)=0\ \text{if }d(0,\zeta)\ge1;\qquad\nrm{b(\zeta,1)}\le C_T;\qquad
\Lambda b(\zeta,\tau)=g(\zeta),\quad\nrm{\Lambda q}\le\nrm q;\label{eq:jet-coef}\\
\nrm{b(\zeta\cdot\dil\tau h,\tfrac\tau{100})-P(h,\tfrac1{100})b(\zeta,\tau)}\le C_R\tau^{Q+1}
\ \text{if }d(0,h)\le\tfrac{100}{99},\ \tau\le1;
\label{eq:jet-rem}
\end{gather}
the difference in \eqref{eq:jet-rem} is $0$ if $d(0,\zeta)\ge3$; $\psi$ is smooth with $\psi(0)=1$ and vanishes near every $x$ with $d(0,x)\ge1$, $g$ is continuous
with compact support, and $g(x)_i=\frac{d}{dt}\big|_{t=0}\psi(x\cdot te_i)$. Since $d$ is continuous
(\cref{prop:stratified}(c)), some $\rho>0$ has $d(0,x)<1$ for $\abs x<\rho$; let $\psi$ be a smooth
bump at $0$ supported in $\{\abs x\le\rho/2\}$ and define $g$ by the last formula.

Let $\pi_j$ be the projection onto $\theta\lay j$. For $l\le Q$ let $\mathcal T_l$ be the space of
functions $y\mapsto\sum\frac1{n!}L_n(\pi_{j_1}y,\dots,\pi_{j_n}y)$, the sum over $0\le n\le Q$
and $1\le j_1,\dots,j_n\le s$ with $j_1+\dots+j_n=l$, the empty monomial ($n=0$) being the constant
term of weight $0$, with $L_n$ multilinear into $\R^m$, and $\mathcal T=\prod_{0\le l\le Q}\mathcal T_l$,
identified with functions by summation; $q\in\mathcal T_l$ satisfies $q(\dil ty)=t^lq(y)$. For smooth
$F$ let $T_QF\in\mathcal T$ have weight $l$ part obtained from the derivatives $D^nF(0)$, $n\le Q$, in
this way.
Expanding $\dil ty=\sum_jt^j\pi_jy$ in the Taylor polynomial of $F$ shows that the weight $l$ part of
$T_QF$ at $y$ is $\frac1{l!}\frac{d^l}{dt^l}F(\dil ty)|_{t=0}$; hence $T_Q$ fixes $\mathcal T$, and
$T_QF=F$ whenever every $t\mapsto F(\dil ty)$ is a polynomial of degree at most $Q$. By the grading of
brackets the weight $j$ coordinate of $h\cdot\dil ty$ is a polynomial of degree at most $j$ in $t$,
so $\tilde P(h,\lambda)q=T_Q[y\mapsto q(h\cdot\dil\lambda y)]$ equals $q(h\cdot\dil\lambda\,\cdot)$, which gives the
composition law and $\tilde P(0,1)=I$. Moreover $\tilde P(h,\lambda)=\mathcal D_\lambda\tilde P(h,1)$, with
$\mathcal D_\lambda$ multiplying weight $l$ by $\lambda^l$, and $\tilde P(h,1)q-q$ has only weights below $l$ for
$q\in\mathcal T_l$, because $q(h\cdot y)$ has weight $l$ part $q$ and no higher one. Take a basis
$(\beta_i)$ of $\mathcal T$ by weights and scale the coordinate of $\beta_i$ by $c_0R^{\deg i}$; in
these coordinates $\ell_2^K$ the off-diagonal part of $\tilde P(h,1)$ has norm at most
$R^{-1}$ times the sum over $i$ of the unscaled coordinate norms of $\tilde P(h,1)\beta_i-\beta_i$,
a continuous function of $h$. Choosing $R\ge1$ above its maximum on the compact set
$d(0,h)\le100/99$ and using $\abs{\lambda^l}\le1$ gives $\nrm{P(h,\lambda)}\le2$ for the transported $P$, and
$c_0\ge1$ at least the norm of $q\mapsto q_0(0)$ in unscaled coordinates makes $\Lambda q=q_0(0)$ a
contraction.

Put $b(\zeta,\tau)=T_Q[y\mapsto g(\zeta\cdot\dil\tau y)]$ in these coordinates. Then
$\Lambda b(\zeta,\tau)=g(\zeta)$; $b(\zeta,\tau)=0$ if $d(0,\zeta)\ge1$, as $g$ then vanishes near
$\zeta$; and $C_T$ bounds the continuous map $\zeta\mapsto b(\zeta,1)$ on the compact ball
$d(0,\zeta)\le1$. Taylor's formula with integral remainder for $a\mapsto g(\zeta\cdot\dil ax)$ on
$[0,\tau]$, whose Taylor polynomial of degree $Q$ at $a=0$ is $a\mapsto(T_Q[g(\zeta\cdot\,)])(\dil ax)$
by the description of the weight $l$ parts, gives
$g(\zeta\cdot\dil\tau x)-(T_Q[g(\zeta\cdot\,)])(\dil\tau x)=\tau^{Q+1}r(\tau,x,\zeta)$ with
\[
r(\tau,x,\zeta)=\frac1{Q!}\int_0^1(1-u)^Q\,\frac{\partial^{Q+1}}{\partial a^{Q+1}}\,
g(\zeta\cdot\dil ax)\Big|_{a=u\tau}\,du .
\]
The integrand is smooth in $(u,\tau,x,\zeta)$, so differentiation under the integral over $[0,1]$
shows that $r$ is smooth jointly in all parameters, also at $\tau=0$. In the next identity we
identify coefficient vectors with their polynomials by the chosen scaled basis; conjugating the
identity by the coordinate map gives the corresponding identity with $P$. As
$\dil\tau(h\cdot\dil\lambda y)=\dil\tau h\cdot\dil{\tau\lambda}y$ and $b(\zeta,\tau)=
\mathcal D_\tau T_Q[g(\zeta\cdot\,)]$,
\[
b(\zeta\cdot\dil\tau h,\tau\lambda)-\tilde P(h,\lambda)b(\zeta,\tau)
=\tau^{Q+1}\,T_Q\bigl[y\mapsto r(\tau,h\cdot\dil\lambda y,\zeta)\bigr].
\]
At $\lambda=1/100$ the right-hand side is continuous in $(\tau,\zeta,h)$, so $C_R\ge0$ bounds its last
factor on $[0,1]\times\{d(0,\zeta)\le3\}\times\{d(0,h)\le100/99\}$. If $d(0,\zeta)\ge3$, then
$d(0,\zeta\cdot\dil\tau h)\ge3-\tau d(0,h)\ge1$ and both coefficients in \eqref{eq:jet-rem} vanish.

\paragraph{The forest.} Let $A_\sigma=3^QC_T+9^QC_R100^{Q+1}/99+1$, positive as $C_T,C_R\ge0$
by \eqref{eq:jet-coef} and \eqref{eq:jet-rem}. Write $\epsilon_j=100^{-j}$ and, for $c\in\ell_2^{\dim\g}$
and $k\in\Z$, $\zeta_{c,k}(x)=\dil{100^k}(c^{-1}\cdot x)$. Choose integers
$j_0\le j_1$ such that every pair $x\ne y$ in $\theta S$ has some $j\in[j_0,j_1]$ with
$\epsilon_j\le d(x,y)<100\epsilon_j$, and $M>0$ with $d(0,c)+\epsilon_{j_0}+1\le M$ for $c\in\theta S$. Let
$I=\theta S\times\{j_0,\dots,j_1\}$ and, for $\nu=(c,k)\in I$, $u_\nu(x)=\epsilon_k\psi(\zeta_{c,k}(\theta x))$
and $g_\nu=g\circ\zeta_{c,k}$; extend $\nu\mapsto u_\nu$ linearly to $a\mapsto u_a$ and put
$G_a=\sum_\nu a_\nu g_\nu$. Since $\zeta_{c,k}(x\cdot t\bar v)=\zeta_{c,k}(x)\cdot100^kt\bar v$,
the factors $\epsilon_k$, $100^k$ cancel and $\frac d{dt}|_{t=0}u_a(\theta^{-1}(x\cdot t\bar v))=
\sum_iv_iG_a(x)_i$. On the compact ball $C=\{d(0,x)\le M\}$ the restrictions of the $g_\nu$ span a
finite-dimensional space of continuous functions with the supremum norm. Fix a basis $(\gamma_i)$ of it
with coordinate functionals $\gamma_i^*$, put $c'=1+\sum_i\nrm{\gamma_i^*}$, and take $\delta>0$ with
$\nrm{\gamma_i(x)-\gamma_i(y)}<1/(2c')$ for all $i$ and $x,y\in C$ with $\abs{x-y}<\delta$, by uniform
continuity. As $G_a|_C=\sum_i\gamma_i^*(G_a)\gamma_i$ and $\abs{\gamma_i^*(G_a)}\le\nrm{\gamma_i^*}\max_C\nrm{G_a}$,
this gives $\nrm{G_a(x)-G_a(y)}\le\frac12\max_C\nrm{G_a}$ for all $a$ and such $x,y$; by
compactness and positivity of $d$ there is $\eta>0$ with $\abs{x-y}<\delta$ whenever $x,y\in C$ and
$d(x,y)<\eta$. Fix $J\ge j_1$ with $\epsilon_J\le\eta$. For each $j$ pick a finite set $Z_j\subseteq C$ with
distinct points at distance at least $\epsilon_j$ and every point of $C$ at distance less than $\epsilon_j$ from
$Z_j$; by \cref{prop:stratified} disjoint balls of radius $\epsilon_j/2$ show that at most
$(2R/\epsilon_j+1)^Q$ points of $Z_j$ lie in any open ball of radius $R$.

The nodes are $(j,z)$ with $j_0\le j\le J$, $z\in Z_j$, of rank $j-j_0$; for $j>j_0$ the parent is a
point $w\in Z_{j-1}$ with $d(w,z)<\epsilon_{j-1}$, and the edge is $P(\dil{100^{j-1}}(w^{-1}\cdot z),1/100)$.
The transfers satisfy the transfer bound $2$: by induction along the path, using
\eqref{eq:jet-trans} and $\dil{100^i}(u^{-1}w)\cdot\dil{100^{i-j}}\dil{100^j}(w^{-1}z)=
\dil{100^i}(u^{-1}z)$, a nonzero transfer from $(i,u)$ to $(l,z)$ equals
$P(\dil{100^i}(u^{-1}\cdot z),100^{i-l})$ with $d(u,z)\le\frac{100}{99}(\epsilon_i-\epsilon_l)$, and
\eqref{eq:jet-trans} applies. For $\nu=(c,k)$ let $Re_\nu$ be the family with value $0$ at $(j,z)$
for $j<k$ and $b(\zeta_{c,k}(z),100^{k-j})$ for $j\ge k$. Its increment is $0$ for $j<k$; for
$j=k$ it is $b(\zeta_{c,k}(z),1)$, of norm at most $C_T$ and zero unless $d(c,z)<\epsilon_k$; for $j>k$, with
parent $w$, $\tau=100^{k-j+1}$ and $h=\dil{100^{j-1}}(w^{-1}\cdot z)$, it is
$b(\zeta_{c,k}(w)\cdot\dil\tau h,\tau/100)-P(h,1/100)b(\zeta_{c,k}(w),\tau)$, of norm at most
$C_R\tau^{Q+1}$ and zero if $d(c,z)\ge4\epsilon_k$, since then $d(0,\zeta_{c,k}(w))\ge100^k(4\epsilon_k-\epsilon_{j-1})\ge3$.
Counting nodes in balls of radius $\epsilon_k$ and $4\epsilon_k$,
\[
A(Re_\nu)\le3^QC_T+\sum_{j>k}9^Q100^{Q(j-k)}C_R100^{(k-j+1)(Q+1)}=3^QC_T+9^QC_R\frac{100^{Q+1}}{99}<A_\sigma.
\]
If $x\ne y$ in $S$ and $\epsilon_j\le d(\theta x,\theta y)<100\epsilon_j$, then $\nu=(\theta x,j)$ gives
$u_\nu(x)=\epsilon_j$ and $u_\nu(y)=0$, as $d(0,\zeta_{\theta x,j}(\theta y))\ge1$.

For the Lipschitz bound, $G_a(w)=0$ if $d(0,w)>M$, because then $d(0,\zeta_{c,k}(w))\ge1$ for every
$\nu$. Let $\nrm{G_a}$ attain its maximum over $C$ at $x_0$ and take $z\in Z_J$ with
$d(z,x_0)<\epsilon_J$. Then $\nrm{G_a(x_0)-G_a(z)}\le\frac12\nrm{G_a(x_0)}$, and since $k\le J$ for all
$\nu$, \eqref{eq:jet-coef} gives $G_a(z)=\Lambda(Ra)_{(J,z)}$, so $\nrm{G_a(z)}\le B(Ra)$. Hence
$\nrm{G_a}\le2B(Ra)$ everywhere. Integrating along horizontal lists from $\theta x$ to
$\theta y$ and taking the infimum proves (a).

\paragraph{The model.} Let $A_0=A_\sigma$, let $p>1$, and take $R$, $u$ as in (a). By \cref{lem:couple-facts} and
\cref{prop:paths}, $W_p$ is a norm with $B(f)\le2W_p(f)$ and $W_p(f)\le2\kap pA(f)$. Let $E$ be the dual
of the range of $R$ with the norm $W_p$. If $Ra=0$, then $B(Ra)=0$ and $u_a$ is constant, so
$\phi(x)(Ra)=u_a(x)-u_a(0)$ defines $\phi\colon\g\to E$ with $\phi(0)=0$. For $W_p(Ra)\le1$,
$\abs{u_a(x)-u_a(y)}\le2B(Ra)\dcc(x,y)\le4\dcc(x,y)$. For $x\ne y$ in $S$ and $\nu$ as in (a),
$\dcc(x,y)\le100\nrm{\phi(x)-\phi(y)}W_p(Re_\nu)\le200\kap pA_0\nrm{\phi(x)-\phi(y)}$. A common bound
$\Mt_{q',r'}(W_p;K)$ passes to the range of $R$ and, by duality, to $\Mt_{r,q}(E;K)$, and
$\Ot_N(W_p;K)$ passes to the range and to its dual, by \cref{lem:permanence}(b).
\end{proof}

\section{Common targets, sharpness and reflexive sums}\label{sec:targets}


\begin{theorem}\label{thm:sum}
Say that a normed space $E$ has the \emph{forest bounds at $p>1$} if for all real $r,s>1$ and $K$,
$\Mt_{r,s}(E;K)$ holds whenever $\Mt_{s',r'}(W_p;K)$ holds for every Hilbert forest with transfer
bound $2$, and for all $N\in\N$ and $K\in\R$, $\Ot_N(E;K)$ holds whenever $\Ot_N(W_p;K)$ holds for
every such forest. For $\varepsilon>0$ put $p_+(\varepsilon)=\frac12(\max(3/2,(2+\varepsilon)')+2)$,
and for $0<\varepsilon<1$ put $p_-(\varepsilon)=\frac12(2+\min(3,(2-\varepsilon)'))$.
\begin{enumerate}[label=(\alph*)]
\item For every real $p>1$ there are a set $I$ and Banach spaces $Y_i$ ($i\in I$) with the forest
bounds at $p$, and maps $f_{\g,\sigma}\colon\g\to(\bigoplus_{i\in I}Y_i)_2$, one for every
finite-dimensional real Lie algebra $\g$ and stratification $\sigma$ of $\g$, each with some $c>0$
such that $c\,\dcc(x,y)\le\nrm{f_{\g,\sigma}(x)-f_{\g,\sigma}(y)}\le4\,\dcc(x,y)$ for all $x,y\in\g$.
\item Let $Y_i$ ($i\in I$) be normed spaces and $Y=(\bigoplus_{i\in I}Y_i)_2$. If every $Y_i$ has
the forest bounds at $2$, then $\Ep_Y(n,4.62\cdot10^7\log_2(n+1))$,
$\Ep_Y(n,6.67\cdot10^7\log(n+1))$ and $\Ep_Y(n,10^8\log(n+1))$ for every $n\ge1$, and $\Tp_a(Y)$ and
$\Cp_b(Y)$ for all real $1\le a<2<b$. If $\varepsilon>0$ and every $Y_i$ has the forest bounds at
$p_+(\varepsilon)$, then $\Tp_2(Y)$ and $\Cp_{2+\varepsilon}(Y)$. If $0<\varepsilon<1$ and every
$Y_i$ has the forest bounds at $p_-(\varepsilon)$, then $\Tp_{2-\varepsilon}(Y)$ and $\Cp_2(Y)$.
\item There are a Banach space $X$ and, for all $\g,\sigma$ as in (a), maps $f_{\g,\sigma}\colon\g\to X$
with the bounds of (a), such that
$\Ep_X(n,10^8\log(n+1))$ for $n\ge1$, $\Tp_a(X)$ and $\Cp_b(X)$ for $1\le a<2<b$, and for every
countable family $(\g_k,\sigma_k)_{k\in K}$ the closure $X'$ of the span of
$\bigcup_kf_{\g_k,\sigma_k}(\g_k)$ is separable, contains these images, satisfies $\Ep_{X'}(n,D)$
whenever $\Ep_X(n,D)$, and has every type and every cotype constant of $X$, for every exponent. The same holds
with $\Tp_2(X)$ and $\Cp_{2+\varepsilon}(X)$ in place of the Euclidean, type and cotype assertions
on $X$, for every $\varepsilon>0$, and with $\Tp_{2-\varepsilon}(X)$ and $\Cp_2(X)$, for every
$0<\varepsilon<1$. For $X$ and the maps of each of these three versions and every countable family
$(\g_k,\sigma_k)_{k\in K}$ there are a separable Banach space $Y$, a linear isometry
$\iota\colon Y\to X$ and maps $f_k\colon\g_k\to Y$ with the bounds of (a) and
$\iota\circ f_k=f_{\g_k,\sigma_k}$, and $Y$ satisfies the Euclidean, type and cotype assertions
made on $X$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $p>1$ and first a stratification $\sigma$ of step at least $2$. Let $A_G>0$ be the constant
of \cref{prop:finite-models}(b) for $\sigma$: every finite $S\subseteq\g$ has a
finite-dimensional space $E_S$ with the forest bounds at $p$ and $\phi_S\colon\g\to E_S$ with
\[
\phi_S(0)=0,\qquad\nrm{\phi_S(x)-\phi_S(y)}\le4\,\dcc(x,y),\qquad
\dcc(x,y)\le200\kap pA_G\nrm{\phi_S(x)-\phi_S(y)}\quad(x,y\in S).
\]
Only the set of the lower bound depends on $S$; $A_G$ and the forest bounds do not. Let $\mathcal U$ be
an ultrafilter on the finite subsets of $\g$ containing every set $\{S:S\supseteq S_0\}$, and $J$
the map of sections into the ultraproduct $Y$ of \cref{lem:permanence}(a): additive on bounded ones, $\nrm{J(z)}=\lim_{\mathcal U}\nrm{z_S}$, and every common $\Mt_{r,s}$ and $\Ot_N$ bound
passes to $Y$, so $Y$ has the forest bounds at $p$. As $\nrm{\phi_S(x)}\le4\,\dcc(x,0)$, the map $F(x)=J((\phi_S(x))_S)$ satisfies
$\nrm{F(x)-F(y)}=\lim_{\mathcal U}\nrm{\phi_S(x)-\phi_S(y)}\le4\,\dcc(x,y)$, and since the sets $S$
containing $x$ and $y$ form a member of $\mathcal U$, the last display gives
$(200\kap pA_G)^{-1}\dcc(x,y)\le\nrm{F(x)-F(y)}$.

The \emph{code} of $\sigma$ is $(m,h,s,(c_{ijk}),(u_{ik}))$, where $m=\dim\g$, $h=\dim\lay1$, $s$ is
the step, $[b_i,b_j]=\sum_kc_{ijk}b_k$ in the basis $(b_i)$ fixed for $\g$, and $u_i=\sum_ku_{ik}b_k$
for the orthonormal basis $(u_i)$ of $\lay1$ fixed with $\sigma$, the arrays extended by zero to
$\N^3$ and $\N^2$. For equal codes the linear bijection $b_i\mapsto b'_i$ preserves brackets and the
step and maps $u_i$ to $u'_i$, hence horizontal lists to lists of equal length and products to
products, in both directions: it is an isometry. Let $I\subseteq\N^3\times\R^{\N^3}\times\R^{\N^2}$ be the set of codes of
stratifications of step at least $2$, choose one $(\g_\mu,\sigma_\mu)$ of code $\mu$ for each
$\mu\in I$, and let $Y_\mu,F_\mu$ be the space and map just built. For $\sigma$ of step at least $2$
with code $\mu$ and the isometry $\psi\colon\g\to\g_\mu$, $x\mapsto e_\mu(F_\mu(\psi x))$ has the
bounds of (a), $e_\mu$ being the isometric inclusion of the coordinate $\mu$. If $\sigma$ has step one, \cref{prop:stratified} gives an isometry of
$(\g,\dcc)$ into $\ell_2^h$ with $h\ge1$, and $x\mapsto(x,0,0)$ is an isometry of $\ell_2^h$ into
$(\R^h\times\R^h\times\R,d_{\sigma_h})$ of step $2$ (\cref{cor:lattices}(a) and \cref{lem:heis}(a) with $t=0$); compose.

(b) By \cref{thm:forest}(1), a space with the forest bounds at $p$ satisfies
$\Mt_{r,s}(\cdot\,;\cst0{s',p,r'})$ whenever $r,s>1$ and $1<s'<p<r'$. At $p=2$,
\cref{thm:forest}(5) gives $\Ot_N(Y_i;2.31\cdot10^7\log_2(N+1))$ and, by \cref{lem:permanence}(c), the
same for $Y$, for $N\ge1$, so \cref{prop:euclid}(b) gives $\Ep_Y(n,4.62\cdot10^7\log_2(n+1))$, and
$4.62\cdot10^7/\log2\le6.67\cdot10^7\le10^8$. The triangle inequality gives type $1$. For $1<a<2$ one has $4'=4/3<2<a'$, hence $\Mt_{a,4}(Y_i;K)$ and, by
\cref{lem:signs}, the type-$a$ constant $3^{1/4}K$ on each $Y_i$; for $b>2$,
$1<b'<2<4=(4/3)'$ gives $\Mt_{4/3,b}$ and the cotype-$b$ constant $3^{1/4}K$. Next
$7/4\le p_+<2$, as $(2+\varepsilon)'<2$; then $4/3<p_+<2'$ gives $\Mt_{2,4}$ and type $2$, and
$(2+\varepsilon)'<p_+<2$ gives $\Mt_{2,2+\varepsilon}$ and cotype $2+\varepsilon$. Finally
$2<p_-\le5/2$, $p_-<(2-\varepsilon)'$, so $\Mt_{2-\varepsilon,2}$ gives type $2-\varepsilon$ and
$\Mt_{4/3,2}$ gives cotype $2$. \Cref{lem:signs,lem:permanence}(c) give each constant on the
$Y_i$ and pass it to the sum.

(c) Take (a) at $p=2$, $p_\pm(\varepsilon)$ with (b). Each $(\g,\dcc)$ is separable
(\cref{prop:stratified}), hence so are the Lipschitz images and the closed span of countably many.
A subspace keeps the square means over signs and restricted linear maps, hence the constants.
For the last assertion fix the maps first and take $Y=X'$ with its inclusion $\iota$: $Y$ is closed,
hence complete, the maps $f_{\g_k,\sigma_k}$ take values in $Y$ and keep their bounds there, as
$\iota$ is isometric, and $Y$ inherits the Euclidean, type and cotype constants of $X$.
\end{proof}

Parts (a) and (b) at $p=2$ give the first three clauses of \cref{thm:universal}, and at
$p_\pm(\varepsilon)$ \cref{thm:endpoints}.

\paragraph{Optimality hypotheses.}\label{par:optimality}
\hyp{OptimalityHypotheses} is the conjunction of the following three fields. Among the main
results these three fields occur only in the fourth clause of \cref{thm:universal}, and fields
(iv) and (v) of \cref{par:finite-determination} only in \cref{thm:reflexive}; each statement of
this section that uses a field names it in its statement.
\begin{enumerate}[label=(\roman*)]
\item \hyp{uniformConvexity}: every superreflexive Banach space is linearly homeomorphic to a
uniformly convex Banach space.
\item \hyp{powerType}: every uniformly convex Banach space is linearly homeomorphic to a Banach
space satisfying $P_{p,K}$ for some $p\ge2$ and $K>0$.
\item \hyp{ballDistortion}: if a Banach space $Z$ satisfies $P_{p,K}$ with $p\ge2$ and $K>0$, then
for no $C\in\R$ do the balls of $\Hz$ embed in $Z$ with distortion at most $C$.
\end{enumerate}
Field (i) is Enflo's theorem \cite[Corollary~3, p.~287]{enflo1972},
\cite[Theorem~3.37, (i)$\Rightarrow$(iii), p.~75]{pisier2011}, proved in Lean as
\path{hasEquivalentUCNorm_iff_reflexive_finitelyRepresentable} of \cite{openai2026a}, with the
identity onto the renormed space. Field (ii) is \cite[Theorems~3.1(a) and~3.2, pp.~337,
340]{pisier1975}; in Lean \path{finiteTriangularObstruction_of_hasEquivalentUCNorm},
\path{finiteLowerL2_of_obstruction} and \path{finiteLowerL2_extrapolate_dyadic} of
\cite{openai2026b} and \path{DyadicConvex.equivalentNorm}, \path{DyadicConvex.seminorm_symmetric}
of \cite{openai2026a}: these give $q\ge2$, $A\ge1$ and an equivalent norm $N$ with
$N(u)^q+A^{-1}N(v)^q\le(N(u+v)^q+N(u-v)^q)/2$, which at $u=(x+y)/2$, $v=(x-y)/2$ is $P_{q,K}$ for
$N$ with $K=A^{1/q}$. Field (iii) is
\cite[(4) and Theorem~1.3, pp.~498, 500]{austin2013}; for a modulus of convexity at least
$(\eta t)^q$, \cite[Corollary~1.2]{lafforgue2014} gives the lower bound $c(\log n)^{1/q}$ on the
ball of radius $n$.

\begin{proposition}\label{prop:obstruction}
\begin{enumerate}[label=(\alph*)]
\item Let $H_n=\sum_{m=1}^nm^{-1}$. For every $n\in\N$, $\frac6{25}\log(n+1)\le\max(1,(H_n-1)/\pi)$.
If a Banach space $X$ is not superreflexive, then $\Ep_X(n,D)$ fails for every integer $n\ge1$ and
every real $D<\max(1,(H_n-1)/\pi)$.
\item If $\hthree$ embeds in a normed space $X$, then for some $C\in\R$ the balls of $\Hz$ embed in
$X$ with distortion at most $C$.
\item Assume \hyp{OptimalityHypotheses}, and let $X$ be a Banach space. If for some $C\in\R$ the
balls of $\Hz$ embed in $X$ with distortion at most $C$, then $X$ is not superreflexive. If the
balls of $\Hz$ embed in $X$ with distortion at most some $C\in\R$, or $\hthree$ embeds in $X$, or
some map $\Hz\to X$ is bi-Lipschitz for $\dZ$, then $\Ep_X(n,D)$ fails for every integer $n\ge1$
and every real $D<\max(1,(\log n-1)/\pi)$.
\item Some Banach space $X$ satisfies the first three clauses of \cref{thm:universal} and, if
\hyp{OptimalityHypotheses} holds, the failure of $\Ep_X(n,D)$ for every integer $n\ge1$ and every
real $D<\max(1,(\log n-1)/\pi)$.
\end{enumerate}
\end{proposition}

\begin{proof}\leavevmode
\paragraph{Triangular arrays.} Let $Z$ be a Banach space that is not reflexive, $0<\theta<1$
and $n\in\N$. There are $x_0,\dots,x_{n-1}$ in the closed unit ball of $Z$ and
$\xi_0,\dots,\xi_{n-1}$ in the closed unit ball of $Z^*$ with $\xi_j(x_i)=\theta$ for $j\le i$ and
$\xi_j(x_i)=0$ for $j>i$. This is the finite restriction of the Pt\'ak--James triangular-system
characterisation of nonreflexivity, in the normalisation of \cite[Theorem~3.10,
pp.~55--56]{pisier2011}. For a proof put $\theta_0=(1+\theta)/2$ and take $\Phi\in Z^{**}$,
$s=\nrm\Phi>0$, with $\nrm{\Phi-\hat z}\ge(1+\theta_0)s/2$ for all $z\in Z$ (Riesz). Given
$x_i,\xi_i$ ($i<m$), a Hahn--Banach argument gives $\xi_m$ of norm at most $1$ vanishing at the
$x_i$ with $\Phi(\xi_m)=\theta_0s$, and Helly's lemma gives $x_m$ with $\nrm{x_m}\le s\theta_0/\theta$
and $\xi_j(x_m)=\theta_0s$ for $j\le m$. Multiply all $x_i$ by $\theta/(\theta_0s)$.

\paragraph{Hilbert form.} For $u_0,\dots,u_{n-1}$, $v_0,\dots,v_{n-1}$ in a real inner product
space, with $k-l$ the difference in $\Z$ of $k,l\in\{0,\dots,n-1\}$,
$H(u,v)=\sum_{k\ne l}\ip{u_k}{v_l}/(k-l)$ satisfies
$H(u,v)\le\frac\pi2(\sum_k\nrm{u_k}^2+\sum_l\nrm{v_l}^2)$ and, applying this to
$(\pm\lambda u,\lambda^{-1}v)$ for suitable $\lambda>0$ (or as $H=0$ if a sum vanishes),
$\abs{H(u,v)}\le\pi(\sum_k\nrm{u_k}^2)^{1/2}(\sum_l\nrm{v_l}^2)^{1/2}$. Indeed, for each
$m\in\Z\setminus\{0\}$ integration by parts gives $\int_0^{2\pi}(\pi-t)\sin(mt)\,dt=2\pi/m$, hence
$2\pi H(u,v)=\int_0^{2\pi}(\pi-t)(\ip{S_u}{C_v}-\ip{C_u}{S_v})\,dt$, $S_u=\sum_k\sin(kt)u_k$,
$C_u=\sum_k\cos(kt)u_k$; the integrand is at most $\frac\pi2(\nrm{S_u}^2+\nrm{C_u}^2+\nrm{S_v}^2+\nrm{C_v}^2)$,
and $\nrm{S_u}^2+\nrm{C_u}^2=\sum_{k,l}\cos((k-l)t)\ip{u_k}{u_l}$ integrates to $2\pi\sum_k\nrm{u_k}^2$.

(a) As $\log(n+1)\le H_n$, the first assertion holds if $\log(n+1)\le25/6$, and otherwise
$\log(n+1)(1-6\pi/25)\ge1$ because $\pi<3.15$. As the spaces finitely representable in $\{0\}$
are zero, $X$ has some $x\ne0$, and the line $\R x$ excludes $\Ep_X(n,D)$ for $D<1$. For $D\ge1$,
$D<L=(H_n-1)/\pi$; let $Z$ be non-reflexive and finitely representable in $X$, and $\rho=D/L\in(0,1)$, $\theta=(1+\rho)/2$, $\eta=(1-\rho)/4$. Suppose $\Ep_X(n,D)$ and take the
triangular array of $Z$ for $\theta,n$; its span $E$ has $1\le\dim E\le n$, as $\xi_0(x_0)\ne0$.
Finite representability gives a linear
$T\colon E\to X$ with bounds $1,1+\eta$, and $\Ep_X(n,D)$ applied to $TE$ gives a linear bijection
$U\colon E\to\ell_2^d$ with $\nrm e\le\nrm{Ue}\le c\nrm e$, $c=D(1+\eta)>0$. Let $b_j\in\ell_2^d$
represent $\xi_j\circ U^{-1}$, so $\nrm{b_j}\le1$, and $a_i=Ux_i$, so $\nrm{a_i}\le c$ and
$\ip{a_i}{b_j}=\theta$ for $j\le i$ and $0$ for $j>i$. The Hilbert form gives
$c^{-1}\theta\Sigma_n=H(c^{-1}a,b)\le\pi n$, with
$\Sigma_n=\sum_{0\le l<k<n}(k-l)^{-1}=\sum_{k<n}H_k=n(H_n-1)=n\pi L$, the third equality by
induction on $n$, hence $\theta L\le D(1+\eta)=\rho L(1+\eta)$, that is
$(1+\rho)/2\le\rho+\rho(1-\rho)/4$, which is false for $0<\rho<1$.

(b) Let $f$ be bi-Lipschitz for $d_{\shthree}$ with constants $c>0$ and $C$, and let $\phi$ be the map
of \cref{cor:lattices}(b), for which $d_{\shthree}(\phi g,\phi h)\le\dZ(g,h)\le20\,d_{\shthree}(\phi
g,\phi h)$. On every ball, $f\circ\phi$ has scale $c/20$ and distortion at most $20\max(C,0)/c$.

(c) If $X$ were superreflexive, fields (i) and (ii) would give a linear
homeomorphism $e$ of $X$ onto a Banach space satisfying $P_{p,K}$ with $p\ge2$, $K>0$; composing the
maps of the balls with $e$ and dividing the scale by $\nrm{e^{-1}}+1$ gives distortion at most
$\nrm eC(\nrm{e^{-1}}+1)$ on every ball, contrary to field (iii). A map with bounds
$c\,\dZ\le\nrm{f(g)-f(h)}\le C\dZ$ has, on every ball, scale $c$ and distortion at most $C/c$; so
in each of the three cases the balls of $\Hz$ embed in $X$ with some distortion, by (b) in the
second, $X$ is not superreflexive, and (a) applies, as $\log n<H_n$.

(d) The space of \cref{thm:sum}(a) at $p=2$ satisfies the first three clauses of
\cref{thm:universal} by \cref{thm:sum}(b) and receives $\hthree$ by $\Up(X)$; apply (c).
\end{proof}

By \path{Optimal.log_succ_div_five_le}, $\log(n+1)/5\le\max(1,(\log n-1)/\pi)$ for $n\ge1$, so
\cref{prop:obstruction}(d) gives the fourth clause of \cref{thm:universal}.

\paragraph{Finite determination and word metrics.}\label{par:finite-determination}
\hyp{FiniteDeterminationHypothesis}, used in part~(1) of \cref{thm:reflexive}, has one field, and
\hyp{LatticeHypotheses}, used in part~(2), consists of \hyp{FiniteDeterminationHypothesis} and one
further field.
\begin{enumerate}[label=(\roman*),start=4]
\item \hyp{finiteDetermination}: let $\delta$ be a metric function with finite closed balls on a
set $A$, $X$ a Banach space and $C\in\R$; if for every finite $E\subseteq A$ some map $A\to X$ has
distortion at most $C$ on $E$, then some map $A\to X$ is bi-Lipschitz for $\delta$.
\item \hyp{wordMetricBound}: if $(\g,\sigma)$, $\Gamma$, $S$ and $\iota$ satisfy the hypotheses of
\cref{thm:reflexive}(2) for one index, there are $C,C'\in\R$ with
$\abs{g^{-1}h}_S\le C\,\dcc(\iota g,\iota h)+C'$ for all $g,h\in\Gamma$.
\end{enumerate}
Field (iv) is \cite[Theorem~1.2]{ostrovskii2012}. For field (v) the statement of
\hyp{LatticeHypotheses} in \cite{clarelab2026math} cites \cite[Part~I, Proposition~8.19,
p.~140]{bridson1999}, the \v{S}varc--Milnor lemma; the general bound
$d_G\le A\,d_H(f\cdot,f\cdot)+B$ for proper homomorphisms $f\colon G\to H$ with coarsely dense image
is \path{properHom_coarse_lower} of \cite{openai2026b}, under its own hypotheses on the metrics of
$G$ and $H$, and the orbit map version is \path{svarc_milnor} of \cite{ggt2026}.

\begin{theorem}\label{thm:families}
\begin{enumerate}[label=(\alph*)]
\item For every finite-dimensional real Lie algebra $\g$, stratification $\sigma$ of $\g$ and real
$p>1$ there is $A>0$ such that every finite $S\subseteq\g$ has a finite-dimensional normed space $E$
with the forest bounds at $p$ and $\phi\colon\g\to E$ with $\nrm{\phi(x)-\phi(y)}\le4\,\dcc(x,y)$ for
all $x,y$, $\phi(0)=0$, and $\dcc(x,y)\le200\kap pA\nrm{\phi(x)-\phi(y)}$ for $x,y\in S$.
\item Assume field (iv), let $p>1$, let $K$ be countable, and for $k\in K$ let
$\delta_k$ be a metric function with finite closed balls on a set $A_k$ that embeds in a Carnot
group. There are a countable set $J$ and finite-dimensional normed spaces $E_j$ ($j\in J$) with the
forest bounds at $p$ such that every $A_k$ admits a map into $(\bigoplus_{j\in J}E_j)_2$ that is
bi-Lipschitz for $\delta_k$.
\item Assume field (iv), and let $(A_k,\delta_k)_{k\in K}$ be as in (b) without $p$, or $K=\N$,
$A_k=\Gs{k+1}$ and $\delta_k=\dW{k+1}$. Then $\Rp(A,\delta)$ holds, and there are a countable set
$J$ and finite-dimensional normed spaces $E_j$ such that $R=(\bigoplus_{j\in J}E_j)_2$ is separable
and reflexive, $\Ep_R(n,10^8\log(n+1))$ for $n\ge1$, $\Tp_a(R)$ and $\Cp_b(R)$ for all
$1\le a<2<b$, and every $A_k$ admits a map into $R$ that is bi-Lipschitz for $\delta_k$.
\item For every $k\ge1$, $\dW k$ is a metric function with finite closed balls on $\Gs k$ that
embeds in a Carnot group.
\item If $S$ is a finite symmetric generating set of a group $\Gamma$, then
$(g,h)\mapsto\abs{g^{-1}h}_S$ is a metric function with finite closed balls on $\Gamma$. If moreover
$(\g,\sigma)$ and $\iota\colon\Gamma\to\g$ satisfy the remaining hypotheses of
\cref{thm:reflexive}(2) for one index and field (v) holds, it embeds in a Carnot group.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For step at least $2$ this is \cref{prop:finite-models}(b); for step one apply it, with map
$\phi'$, to the image $f(S)$ under the isometry $f$ of the proof of \cref{thm:sum}(a), and put
$\phi(x)=\phi'(f(x))-\phi'(f(0))$.

(b) An empty $A_k$ is countable. Otherwise fix a base point and exhaust $A_k$ by its closed balls
of integer radius, which are finite. Composing with the isometries used for
step one in the proof of \cref{thm:sum}(a), each $A_k$ has a map $g_k$ into an algebra $(\g_k,\sigma_k)$ of step at least $2$ with
$c_k\delta_k\le d_{\sigma_k}(g_kx,g_ky)\le C_k\delta_k$, $c_k>0$. Let $J$ be the countable set of
pairs $(k,T)$ with $T\subseteq A_k$ finite, and $E_{(k,T)}$, $\phi_{k,T}$ the space and map of
\cref{prop:finite-models} for $\sigma_k$, $p$ and $g_k(T)$, with constant $a_k$. Fix $k$. For finite
$T\subseteq A_k$, $a\mapsto e_{(k,T)}(\phi_{k,T}(g_ka))$ has on $T$ scale $c_k/(200\kap pa_k)$ and
distortion at most $800\kap pa_kC_k/c_k$, since $c_k\delta_k\le200\kap pa_k\nrm{\phi_{k,T}(g_kx)-
\phi_{k,T}(g_ky)}\le800\kap pa_kC_k\delta_k$ on $T$. This does not depend on $T$, so field (iv) for
$A_k$ and $(\bigoplus_jE_j)_2$ gives the map.

(c) By (d) the lattice family is a family as in (b). Apply (b) at $p=2$ and $p_\pm(\varepsilon)$,
\cref{lem:permanence}(c) for separability and reflexivity of the sum, and \cref{thm:sum}(b); at
$p=2$ the one sum has the Euclidean bound and all types $a<2$ and cotypes $b>2$.

(d) Word lengths are symmetric and triangular with finite balls, and $\dW k\ge\dH k\ge1$ off the
diagonal by \cref{lem:heis}(b). The inclusion into
$(\R^k\times\R^k\times\R,\sigma_k)$ satisfies $(2k+10)^{-1}\dW k\le d_{\sigma_k}=\dH k\le\dW k$ by
\cref{cor:lattices}(a) and \cref{lem:heis}.

(e) Symmetry and generation give shortest words; inversion, concatenation and finiteness of the
sets of short words give the metric axioms and finite balls. Then
$\iota(1)=0$ and, by left invariance,
$\dcc(\iota g,\iota h)=\dcc(0,\iota(g^{-1}h))\le M\abs{g^{-1}h}_S$ with
$M=\sum_{s\in S}\dcc(0,\iota s)$, summing along a shortest word. Field (v) gives
$\abs{g^{-1}h}_S\le C\dcc(\iota g,\iota h)+C'$; for $g\ne h$ separation gives
$\dcc(\iota g,\iota h)\ge c$, so $\abs{g^{-1}h}_S\le(\abs C+\abs{C'}/c+1)\dcc(\iota g,\iota h)$, which
also holds for $g=h$.
\end{proof}

Parts (c), (d) and (e) prove \cref{thm:reflexive}, as \hyp{LatticeHypotheses} contains field (iv).

\begin{proposition}\label{prop:word-metric}
\begin{enumerate}[label=(\alph*)]
\item Field (v) holds.
\item Part (2) of \cref{thm:reflexive} holds with \hyp{FiniteDeterminationHypothesis} in place of
\hyp{LatticeHypotheses}.
\item Assume field (iv). For every integer $k\ge1$ and every Banach space $X$, $\Lp_k(X)$ holds if
and only if $\Vp_k(X)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $(\g,\sigma)$, $\Gamma$, $S$, $\iota$, $R$ and $c$ be as in field (v), and write $d=\dcc$.
Then $\iota(1)=0$, and left invariance gives $d(\iota g,\iota h)=d(0,\iota(g^{-1}h))$. The points
$\iota\gamma$ with $d(0,\iota\gamma)\le2R+1$ have pairwise distances at least $c$, and a ball of
$(\g,d)$ contains only finitely many such points: for step at least $2$ by the comparison of $d$
with the coordinate distances, and for step one because $(\g,d)$ is Euclidean
(\cref{prop:stratified}). As $\iota$ is injective, these $\gamma$ form a finite set; let $W$ be the
largest of their word lengths. By induction on $N\in\N$, $d(\iota g,\iota h)\le N/2$ implies
$\abs{g^{-1}h}_S\le W(N+1)$. This holds by the choice of $W$ if $d(\iota g,\iota h)\le R+1$.
Otherwise take a horizontal list from $\iota g$ to $\iota h$ of length $\ell<d(\iota g,\iota h)+1/2$,
a point $z$ on its polygon with $d(\iota g,z)\le R+1$ from which the rest of the list has length
at most $\ell-R-1$, and $g'\in\Gamma$ with $d(z,\iota g')\le R$. Then
$d(\iota g,\iota g')\le2R+1$ and $d(\iota g',\iota h)<d(\iota g,\iota h)-1/2$, so
$\abs{g^{-1}h}_S\le\abs{g^{-1}g'}_S+\abs{g'^{-1}h}_S\le W+WN$. With $N=\lceil2d(\iota g,\iota h)\rceil$
this gives field (v) with $C=C'=2W$.

(b) \hyp{LatticeHypotheses} consists of field (iv) and field (v); apply (a).

(c) A map bi-Lipschitz for $\dW k$ with constants $c>0$ and $C$ has, on every word ball, scale $c$
and distortion at most $C/c$. Conversely, every finite $E\subseteq\Gs k$ lies in $\Bw kR$ for the
largest $R$ of the values $\dW k(1,g)$, $g\in E$, so $\Vp_k(X)$ gives maps of distortion at most a fixed
$C$ on every finite subset, and field (iv) applies by \cref{thm:families}(d).
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

The table gives the principal declarations and selected auxiliary declarations. It is an index to
the formal statements and proofs.

\Cref{thm:strict}, \cref{cor:chains}, \cref{lem:heis} and the numbered statements of
\cref{sec:tests,sec:profiles,sec:insert,sec:rank} rest on batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0197}{\texttt{B0197}} of
\cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, where
\cref{thm:strict} is the result \texttt{R0539}, and on the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0077/lean-heis}{\texttt{papers/P0077/lean-heis}}
of \cite{li2026math}, built on that batch. All other numbered statements rest on batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0206}{\texttt{B0206}} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, where
\cref{thm:universal,thm:endpoints,thm:reflexive,thm:forest} are the results \texttt{R0561},
\texttt{R0562}, \texttt{R0563} and \texttt{R0564}, and on the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0077/lean}{\texttt{papers/P0077/lean}} of
\cite{li2026math}, built on that batch. In \cref{sec:defs}, the declarations of \cref{def:heis}
for the groups $\Hs j$, their lattices and the predicates of \cref{thm:strict} belong to batch
\texttt{B0197}. A row may name declarations of both batches; the
path of each file says to which it belongs. Each verification theorem
\texttt{R0539}, \texttt{R0561}, \dots, \texttt{R0564} is in the file \path{Verify.lean} of its
batch, and each statement it verifies is in the file \path{Statements/Main.lean} of that batch.

A path such as \texttt{B0206/Statements/Main.lean} denotes the file
\path{batches/B0206/B0206/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, the commit of the tag \texttt{B0206}, and the names in it are
relative to the namespace \texttt{B0206}. A path such as \texttt{B0197/Statements/Main.lean}
denotes the file \path{batches/B0197/B0197/Statements/Main.lean} of \cite{clarelab2026math} at
commit \texttt{\StrLeft{\revB}{8}}, the commit of the tag \texttt{B0197}, and the names in it are
relative to the namespace \texttt{B0197}. A path such as \texttt{P0077/Theorems.lean} denotes the
file \path{papers/P0077/lean/P0077/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0077}. A path such as \texttt{P0077Heis/Theorems.lean}
denotes the file \path{papers/P0077/lean-heis/P0077Heis/Theorems.lean} of \cite{li2026math}, and
the names in it are relative to the namespace \texttt{P0077Heis}.

Batch \texttt{B0206} contains, in its directory \path{batches/B0206/B0197}, unchanged copies of the
four files \path{Statements/Main.lean}, \path{Heis/Basic.lean}, \path{Heis/Metric.lean} and
\path{Heis/Lattice.lean} of batch \texttt{B0197}, which the files of batch \texttt{B0206} import
directly or indirectly; they agree byte for byte with the files of the same names at commit
\texttt{\StrLeft{\revB}{8}}. A declaration of these four files used by batch \texttt{B0206} is
therefore listed under its path \texttt{B0197/\dots} in the table. These copies do not contain the
proof of \texttt{R0539}.

The declarations of other Lean libraries named with the fields in the
paragraphs \enquote{Optimality hypotheses} and \enquote{Finite determination and word metrics} of
\cref{sec:targets} are in these files. In the directory
\path{lean/OAI/Analysis/MarkovType}, namespace \path{OAI.MarkovSuperreflexivity}:
\path{hasEquivalentUCNorm_iff_reflexive_finitelyRepresentable} in \path{ClassicalRenorming.lean},
line~11, of \cite{openai2026a}; \path{finiteTriangularObstruction_of_hasEquivalentUCNorm} and
\path{finiteLowerL2_of_obstruction} in \path{StructuralL2Estimates.lean}, lines~36 and~22, and
\path{finiteLowerL2_extrapolate_dyadic} in \path{FiniteLowerL2Cotype.lean}, line~12, of
\cite{openai2026b}; \path{DyadicConvex.equivalentNorm} and \path{DyadicConvex.seminorm_symmetric}
in \path{DyadicConvexPotential.lean}, lines~204 and~224, of \cite{openai2026a}.
\path{OAI.PolycyclicRecognition.properHom_coarse_lower} is in
\path{lean/OAI/GroupTheory/PolycyclicRecognition/Analysis/ProperCocompactMetric.lean}, line~58,
of \cite{openai2026b}, and \path{Metric.GeodesicSpace.svarc_milnor} in
\path{GGT/GroupAction/ProperSvarcMilnor.lean}, line~63, of \cite{ggt2026}.

\input{leanmap}

\end{document}